\documentclass[11pt,oneside]{amsart}
\usepackage[letterpaper,textwidth=6.28in,textheight=9.11in]{geometry}
\usepackage{amsmath,amssymb,txfonts}
\usepackage{enumitem}
\usepackage{xcolor,tikz}
\definecolor{bandink}{HTML}{18576B}
\definecolor{bandfill}{HTML}{DCEEF1}
\definecolor{seamink}{HTML}{994322}
\tikzset{rim/.style={draw=black!90,line width=.68pt},
         band/.style={draw=bandink,fill=bandfill,line width=.58pt},
         cutline/.style={draw=seamink,densely dashed,thick},
         smalllabel/.style={font=\footnotesize,inner sep=1pt}}
\usepackage[colorlinks=true]{hyperref}

\theoremstyle{plain}
\newtheorem{MainThm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\CL}{\mathrm{CL}}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\X}{\mathcal X}
\newcommand{\U}{\mathcal U}
\newcommand{\rr}{\overline r}
\newcommand{\bd}{\partial}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\dir}{\longrightarrow}
\definecolor{inklink}{HTML}{25476B}
\hypersetup{linkcolor=inklink,citecolor=inklink,urlcolor=inklink,pdfstartview=FitH,bookmarksdepth=2,bookmarksopen=false,
pdftitle={The conjugacy problem for one-relator groups},pdfauthor={Conan Gillis}}
\newcommand{\Cdata}{\mathcal C}
\newcommand{\Mdata}{\mathcal M}
\newcommand{\Dtree}{\mathcal D}
\newcommand{\Sol}{\operatorname{Sol}}
\newcommand{\topic}[1]{\par\smallskip\noindent\emph{#1}\enspace\ignorespaces}
\setlist[enumerate]{leftmargin=2.1em,topsep=4pt,itemsep=2pt,parsep=0pt}
\title[The conjugacy problem for one-relator groups]{The conjugacy problem for one-relator groups}
\author{Conan Gillis}
\date{December 2026 \quad$\cdot$\quad Research draft}
\begin{document}
\begin{abstract}
We propose a uniform algorithm for the conjugacy problem in finite one-relator presentations. For elements of infinite order the algorithm also decides whether some nonzero powers are conjugate. We cut annular diagrams along corridors of a Magnus splitting. For corridors joining the boundaries we solve a cyclic system of equations. For concentric rings we encode the possible powers by a finite labelled graph. Both calculations use an inequality for counts of finite paths in free groups. To repeat the construction we recover double cosets, intersections and conjugacy into Magnus subgroups by a finite search in rectangular diagrams.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:induction-plan}

Let $F(\Sigma)$ be the free group on a finite alphabet $\Sigma$. Given a word $w$ in this alphabet and its inverses, put $G=\gen{\Sigma\mid w}$. Write $u\sim_G v$ if $cuc^{-1}=v$ in $G$ for some $c\in G$. Magnus solved the word problem for these presentations \cite{Mag32}. The corresponding conjugacy problem is Problem~3.34 in the \emph{Kourovka Notebook} \cite{Kou}. For its history and the obstacles to an inductive solution see Linton and Nyberg-Brodda \cite[\S1.8.1]{LNB25}.

\begin{MainThm}[Uniform conjugacy]\label{main:all}
There is an algorithm which, given $\Sigma,w,u,v$, decides whether $u\sim_G v$ and produces a conjugator in the affirmative case. For elements of infinite order it also decides whether some nonzero powers are conjugate.
\end{MainThm}

In a Magnus splitting one adjoins a generator to a simpler group, the \emph{base}. Conjugation by this generator identifies two subgroups of the base. Already at the second step two elements can become conjugate after many passages between these subgroups. Even one passage requires deciding whether a given conjugacy class in the base meets a specified subgroup.

The induction therefore computes conjugacy and subgroup information together (Theorem~\ref{th:all-comparisons}). Proposition~\ref{prop:base-comparison} explains how to cross a single splitting. We choose the splitting using Louder and Wilton's theorem on two-generator subgroups \cite{LWneg} and the first coordinate of Linton's hierarchy complexity \cite[\S4.3]{LinHier}. The algorithm takes no hierarchy as input.

\tableofcontents

\subsection{Sources of the argument}
Adjoining a generator in this way gives an \emph{HNN extension}. The new generator is the \emph{stable letter}. We use the annular proof of Collins's lemma due to Miller and Schupp \cite{MillerSchupp}, as presented by Short \cite[Lemma 2.10 and Figure 2.14]{Short}. It gives the two pictures in Figure~\ref{fig:annuli}. In one, cutting the annulus open leaves a strip whose ends must agree. In the other, one must decide how many concentric rings are needed. The same calculation in a rectangle solves the local problem in both pictures. We use the free-group algorithms of Bogopolski, Martino, Maslakova and Ventura \cite{BMMV05} and Logan \cite{Log25} to handle the parts of the strip that can repeat indefinitely.

The geometric part of the proof adapts the finite segments, counting measures and return argument of \cite[\S\S3--7]{Gersten26}. Their combination theorem \cite[Theorem 3.1]{Gersten26} assumes that the ambient group contains no subgroup isomorphic to
\[
 \operatorname{BS}(m,n)=\gen{x,t\mid t x^m t^{-1}=x^n},\qquad mn\ne0.
\]
Here such subgroups are allowed. This changes what one can hope to bound. For example, adjoining a letter that acts by an automorphism of a free group leaves that whole free group available at every step. We isolate persistent free factors (subgroups generated by part of a free basis), bound the remaining letters, and solve equations inside the factors separately. A periodic word can lift through a stack of rings in several ways. Section~\ref{sec:periodic} counts the degrees of these lifts in both directions.

Kharlampovich and Miasnikov obtain uniform algorithms for simultaneous conjugacy and for all pairs of conjugate powers in torsion-free CSA one-relator groups \cite[Corollaries 22 and 23]{KMCSA}. Here CSA means that every maximal abelian subgroup is malnormal. Their subsequent paper \cite[Theorems A and B]{KMRelative} gives a universal relatively hyperbolic structure for every finitely generated torsion-free one-relator group and proves relative quasiconvexity of Magnus subgroups. The peripheral family may consist of the whole group, so this description alone gives no reduction to smaller conjugacy problems.

Two results of \cite{KMRelative} enter the algorithm. Theorem~4.1 controls the intersections in Section~\ref{th:free-mark}, and Corollary~6.2 gives stability for the particular splitting in Section~\ref{sec:lifted-rectangles}. We turn stability into a computable bound for strips with coefficients in a prescribed finite set. The auxiliary extensions used earlier need not be stable. Proposition~\ref{certificate} supplies the counting inequality for these extensions. Its proof is in Appendix~\ref{app:finite}.

\subsection{How the induction works}
Suppose that the next presentation has been chosen and that we have already solved the problems in its base. There are three distinct tasks.
\begin{enumerate}
\item For an annulus whose two boundaries contain stable letters, the order in which the corridors meet the boundaries is determined up to a cyclic shift. Their side labels are unknown. We must decide whether the labels can be chosen consistently all the way around the annulus.
\item For boundaries in the base we know neither the labels nor the number of rings. Moreover the next induction step will ask about powers of the same two words. We need one finite description that works for all exponents.
\item We must recover subgroup information for the original generating set. A conjugator between two elements of a subgroup can leave that subgroup. We have to decide when this happens and record the resulting intersections.
\end{enumerate}
Sections~\ref{sec:depthone}--\ref{sec:aux} handle the first two tasks in an auxiliary class of extensions. Section~\ref{sec:up} uses that class to handle a Magnus splitting with a general torsion-free one-relator base. Section~\ref{sec:magnus-reduction} constructs the smaller instance. Section~\ref{sec:recover} solves the third task using the conjugacy information just computed. In particular we never assume the subgroup algorithms for the group in which we are trying to construct them.

\section{The information carried by the induction}\label{sec:data}

We use $|g|$ for the word length of an element in the indicated generators. For a reduced free word $w$, $|w|$ counts letters and $\|w\|$ denotes cyclically reduced length. A word is \emph{cyclically reduced} if there is no cancellation, even across the ends. A nonidentity element is a \emph{proper power} if it has the form $z^d$ with $d\ge2$. A \emph{primitive} element of a free group belongs to a free basis. We say \emph{root-free} when an element is nontrivial and has no proper root.

\subsection{Power conjugacy and cyclic equations}\label{sec:cyclicdata}

A \emph{power graph} is a finite graph. Each oriented edge from $v$ to $w$ has two nonzero integer labels $(p,q)$ and permits the moves
\[
                    (v,pk)\ \longleftrightarrow\ (w,qk)
                        \qquad (0\ne k\in\Z).
\]
A \emph{state} is a pair $(v,m)$ with $m\ne0$. An edge labelled $(p,q)$ can be traversed from $(v,m)$ precisely when $p$ divides $m$. It then replaces $m$ by $mq/p$. Reversing an edge interchanges its labels. Thus the graph has finitely many vertices but generally infinitely many states. We distinguish connectivity by these moves, written $\leftrightsquigarrow$, from connectivity of the underlying graph.

\begin{defn}\label{def:C}
Write $\Cdata(V)$ for the following algorithms in a group $V$.
\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=3em]
\item Decide equality and conjugacy and determine orders, allowing $\infty$.
\item Given $u,v,x,y\in V$ with $x,y$ of infinite order, compute
\[
             \Sol_{x,y}(u,v)=\{(i,j)\in\Z^2\mid x^iuy^j=v\}.
\]
Return the empty set or a point and a basis of the subgroup of differences.
\item Given any finite list $x_1,\ldots,x_k$ of infinite-order elements, construct a power graph with designated vertices $v_i$ such that for $mn\ne0$
\[
             x_i^m\sim_V x_j^n
           \quad\Longleftrightarrow\quad
             (v_i,m)\leftrightsquigarrow(v_j,n).
\]
Auxiliary vertices are allowed. The equivalence is required only at designated vertices.
\end{enumerate}
\end{defn}

\topic{What the output of (C2) means.}
Suppose we have found one solution $(i_0,j_0)$. For any $r,s\in\Z$,
\[
 x^{i_0+r}u y^{j_0+s}=v
 \quad\Longleftrightarrow\quad x^ruy^s=u
 \quad\Longleftrightarrow\quad x^r=uy^{-s}u^{-1}.
\]
Thus all solutions are obtained by adding to $(i_0,j_0)$ an element of the subgroup $\Sol_{x,y}(u,u)$, which we call the homogeneous solution group. Each coordinate determines the other, since $x,y$ have infinite order. Projection onto the first coordinate embeds this group in $\Z$, so it is trivial or infinite cyclic.

If we find a nonzero homogeneous solution $(r,s)$, its generator must be $(r/d,s/d)$ up to sign for some positive common divisor $d$ of $r,s$. Take the largest such $d$ for which the displayed equality still holds. It is essential to test the equality, since taking roots need not be unique in $V$. We will often use (C2) with one more linear condition. For example, to decide whether $v\in\gen x$, take $u=1$, $y=x$ and require $j=0$. For a solution line $(i_0,j_0)+k(r,s)$ this amounts to solving $j_0+ks=0$ over $\Z$.

\begin{lemma}\label{powergraph}
Given two states of a power graph, one can decide whether the moves connect them. Given $\Cdata(V)$ and $x,y\in V$, one can also decide each of the following questions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Are $x^i$ and $y^j$ conjugate for some $i,j\ne0$?
\item Is $x$ conjugate to $y^j$ for some $j\ne0$?
\end{enumerate}
\end{lemma}
\begin{proof}
\topic{Both exponents prescribed.}
If the vertices are in different components, answer no. In their component put an infinite cyclic group $\gen{a_v}$ at each vertex $v$. For an edge from $v$ to $w$ labelled $(p,q)$, take an infinite cyclic edge group and send its generator to $a_v^p$ and $a_w^q$ at the two ends. In the resulting generalized Baumslag--Solitar group a crossing of this edge conjugates $a_v^{pk}$ to $a_w^{qk}$. Conversely, write a conjugator of vertex powers as a reduced path. By the path normal form \cite[I, \S5]{trees}, the innermost opposed edges must cancel first. This requires the intervening power to belong to the edge image. The intervening vertex coefficients commute with that power, so the cancellation is exactly one allowed move. Repeating proves that conjugacy of the two vertex powers is equivalent to connectivity of the specified states.

Apply Wei\ss's uniform algorithm \cite[Theorems 26 and 33]{Weiss} to this group. This encoding of divisibility is related to Anshel's work \cite{Ans76} on conjugacy and reachability, surveyed in \cite[\S1.8.1]{LNB25}.

For the remaining questions first use (C1). If just one element has finite order, no nonzero power of the other can be conjugate to a power of it. If both have finite order, enumerate one period of positive powers of each, including the identity. Henceforth both have infinite order. Use (C3) on the list $x,y$, and denote their vertices by $v_x,v_y$.

\topic{(i) Both exponents free.}
Check whether $v_x,v_y$ belong to the same component of the underlying graph, ignoring the labels. This is necessary for any sequence of moves. To see sufficiency, choose a path and read its labels in the direction of travel as
\[
                        (p_1,q_1),\ldots,(p_n,q_n).
\]
Start at $v_x$ with exponent $p_1\cdots p_n$. After $k$ edges the exponent is
\[
                      q_1\cdots q_k\,p_{k+1}\cdots p_n .
\]
In particular the next required divisor is present at each step. We reach $v_y$ with exponent $q_1\cdots q_n$. Both products are nonzero, with the empty product understood as one.

\topic{(ii) Only the target exponent free.}
Here the initial exponent is $1$, so the preceding choice is unavailable. Let $S$ be the finite set of primes dividing the absolute value of an original edge label. Every exponent reachable from $(v_x,1)$ has all its prime divisors in $S$, since a move only divides by one label and multiplies by another.

Add a new vertex $z$, an edge from $v_y$ to $z$ labelled $(1,1)$, a loop at $z$ labelled $(1,-1)$ and one loop there labelled $(1,p)$ for each $p\in S$. We claim that
\[
  (\exists j\ne0)\ x\sim_V y^j
     \quad\Longleftrightarrow\quad
  (v_x,1)\leftrightsquigarrow(z,1)
           \quad\text{in the enlarged graph}.
\]
Indeed, reach $(v_y,j)$ in the original graph and cross to $(z,j)$. Run the prime loops backwards to divide out all factors of $|j|$. If $-1$ remains, use the sign loop. Conversely stop a successful walk at its \emph{first} visit to $z$. It must have come from some $(v_y,j)$ using only original edges before that last step. Thus (C3) gives the required conjugacy. This reduces (ii) to the prescribed-state test. We use the enlarged graph only for this test, since its new loops can change connectivity among the old states.
\end{proof}

For example, the powers of $a$ in $\operatorname{BS}(1,2)$ use one vertex with a loop $(1,2)$. The conjugacy criterion gives precisely multiplication by two and division by two when possible. Thus $a^3$ and $a^{12}$ are conjugate, while $a^3$ and $a^5$ are not. A related use of Wei\ss's argument for generalized Baumslag--Solitar groups appears in \cite[Appendix]{GillisOriginal}.

For a small example distinguishing the two questions, take just one edge with labels $(2,3)$. The state $(v_x,2)$ reaches $(v_y,3)$, whereas $(v_x,1)$ cannot even leave $v_x$.

If $V$ is an explicitly given retract of $W$, an inclusion $\iota:V\to W$ and a homomorphism $r:W\to V$ are given with $r\iota=\mathrm{id}_V$. Any conjugator in $W$ between $\iota(x)$ and $\iota(y)$ maps under $r$ to a conjugator in $V$. A conjugator in $V$ goes the other way by $\iota$. Thus (C1) and (C3) restrict to $V$, including all powers. The equations in (C2) have the same integer solutions in either group by injectivity. We may therefore use $\Cdata(W)$ to compute $\Cdata(V)$.

\subsection{Magnus subgroups}\label{sec:mdata}
Let $D=\gen{\Sigma\mid w}$ with $w$ nonempty and cyclically reduced. A \emph{Magnus subgroup} is generated by a subset of $\Sigma$ omitting some letter occurring in $w$. Its displayed generators form a free basis by Magnus's Freiheitssatz \cite{Mag30}. For subgroups $A,B$ the \emph{double coset} $AgB$ consists of the products $agb$ with $a\in A$ and $b\in B$. Call it \emph{principal} if $g\in AB$. The equation
\[
                a g=g' b,\qquad a\in A,\quad b\in B,
\]
asks for a rectangle with fixed sides $g,g'$ and two sides with labels in the prescribed subgroups. It has a solution exactly when $AgB=Ag'B$. When $g'=g$ its solutions form a group under componentwise multiplication. Projection onto the first side identifies it with $A\cap gBg^{-1}$. We keep both coordinates.

More generally, suppose $a_0g=g'b_0$. Substituting $a=a_0z$ and $b=b_0w$ gives
\[
       ag=g'b \quad\Longleftrightarrow\quad zg=gw .
\]
Thus, knowing just one filling and all fillings with both rows equal to $g$ gives \emph{every} filling of the original rectangle. This observation will let us join two rectangles along a side whose label is still unknown.

\begin{defn}\label{def:M}
Write $\Mdata(D)$ for the following algorithms, for every ordered pair $A,B$ of Magnus subgroups, including $A=B$.
\begin{enumerate}[label=\textup{(M\arabic*)},leftmargin=3em]
\item Decide whether the rectangle can be filled and give one pair of side labels if it can. For $g'=g$ compute a free basis of the solution group in both coordinates.
\item Produce a finite list of nonidentity elements of $A$ such that, for every $g\notin AB$, every nonidentity element of $A\cap gBg^{-1}$ is conjugate \emph{in $A$} to a power of a listed element.
\item Decide whether a given $D$-conjugacy class meets $A$ and give a representative if it does.
\end{enumerate}
\end{defn}

We shall use Collins's theorem that an intersection in (M2) is at most cyclic \cite{Col08}, in the formulation of \cite[Theorem 2.8]{LinHier}. The two subgraphs here share the unique vertex of the presentation graph, so their intersection is connected. The list in (M2) need only cover the powers. It may include superfluous elements, and we never require a finite list of the double cosets themselves. Membership of $g$ in $A$ follows by comparing $AgA$ with $A$ in (M1). Throughout, successful existence tests also give witnesses by enumeration using the word problem.

\begin{MainThm}[Simultaneous computation]\label{th:all-comparisons}
For a finite presentation $D=\gen{\Sigma\mid w}$ with nonempty cyclically reduced relator that is not a proper power, $\Cdata(D)$ and $\Mdata(D)$ are uniformly computable.
\end{MainThm}

The distinction between (M2) and (M3) is important. In (M3) the input is one conjugacy class and the output may be a single element of $A$. In (M2) the input is just $A,B$. The one list must cover the intersections for \emph{all} $g\notin AB$, and the conjugations used for this coverage must take place inside $A$.

\subsection{Free group computations}\label{sec:free-alg}
A \emph{rose} is a graph with one vertex and one oriented loop for each member of a basis. Each edge may also be traversed in reverse with inverse label. An \emph{immersion} into the rose is a labelled graph with at most one outgoing edge of each label at each vertex. A reduced path has no immediate backtracking. An \emph{immersed circuit} is a nonempty closed path that is reduced even at the seam.

\topic{Folded graphs.}
To represent a finitely generated subgroup $A$ of a free group, attach loops spelling its generators at one basepoint, and fold together equally labelled edges with the same origin until the map is an immersion \cite{Stallings,KMfold}. A reduced word belongs to $A$ precisely when it can be read from the basepoint back to the basepoint. Choose a spanning tree. For each edge outside it go out along the tree, traverse that edge and return along the tree. These loops give a basis. To change back to the supplied generators, enumerate expressions for each basis element until equality holds. Removing the stem leading from the basepoint to the union of the immersed circuits leaves the \emph{unbased core}. For the trivial subgroup take the empty core.

\topic{Intersections.}
The product of two folded graphs has pairs of vertices as vertices. A letter can be read from a pair exactly when it can be read in both coordinates. The loops at the pair of basepoints therefore read the intersection. For conjugate intersections let paths to a pair of vertices have labels $u,v$ in the two graphs. If $z$ labels a loop at this pair, then
\[
        uzu^{-1}\in A,\qquad vzv^{-1}\in B,\qquad
        uzu^{-1}=(uv^{-1})(vzv^{-1})(uv^{-1})^{-1}.
\]
The components of the product of the unbased cores containing a circuit give exactly the double cosets with nontrivial intersection \cite{KMfold}. Retain the paths from the original basepoints to read generators in both coordinates. For two specified left cosets intersect the regular languages of their reduced words. A finite automaton for a fixed left translate is obtained by prefixing its word and allowing each possible cancellation with that fixed word. If a common word $h$ exists, the intersection of $gA$ and $g'B$ is $h(A\cap B)$, since both cosets can now be written with representative $h$.

\topic{The three algorithms.}
For (C1) use free reduction and compare cyclically reduced words up to cyclic permutation. Every nonidentity element has infinite order. For (C2) seek an element in
\[
       \gen x\ \cap\ v\gen y u^{-1}
       =\gen x\ \cap\ (vu^{-1})\gen{uyu^{-1}}.
\]
A common element $x^i=vy^{-j}u^{-1}$ supplies $(i,j)$. A generator of $\gen x\cap\gen{uyu^{-1}}$ supplies a homogeneous pair by expressing it as $x^r=uy^{-s}u^{-1}$. If this intersection is trivial there is just the one solution.

For (C3) cyclically reduce each listed element and take the shortest word of which the cyclic word is a positive power. Group these roots up to cyclic permutation and inversion. Choose one orientation $a$ per class. If $x_i$ is conjugate to $a^{d_i}$, using a negative exponent for the opposite orientation, join $v_i$ to the auxiliary vertex for $a$ by $(1,d_i)$. Indeed the cyclic words for $x_i^m$ and $x_j^n$ agree up to rotation exactly when they have the same root class and $md_i=nd_j$. We use here the free-group fact that every nonidentity element belongs to a unique maximal cyclic subgroup, which is its own normalizer. In the Cayley tree any normalizer must preserve its axis. No nonidentity element acts there by reflection, since the action is free and without edge inversions. The translations along the axis are generated by the shortest period.

\subsection{Two consequences for powers}
In the next two lemmas $D$ is torsion-free. We shall use them for bases in the recursive step.

\begin{lemma}[Entry of arbitrary powers]\label{lem:allpowers}
Suppose $\Mdata(D)$ is available. Given a Magnus subgroup $A$ and $1\ne x\in D$, one can list finitely many nonidentity $a\in A$ such that every conjugate of every $x^m$, $m\ne0$, that lies in $A$ is conjugate \emph{in $A$} to a power of a listed $a$.
\end{lemma}
\begin{proof}
\topic{Constructing the list.}
Take the list from (M2) for $(A,A)$. Use (M3) to ask whether the $D$-conjugacy class of $x$ meets $A$. If so, add one representative $z\in A$ of that class. This finishes the algorithm. It uses neither an exponent nor a conjugator as input.

\topic{Why it covers every power.}
Fix $m\ne0$ and $a\in A$ conjugate in $D$ to $x^m$. Choose $g\in D$ with $a=gx^mg^{-1}$ and put
\[
                     y=gxg^{-1}.
\]
Then $a=y^m$. The point is that $y^m$ belongs to $A$ even when $y$ itself lies outside $A$. Also $a\ne1$ since $D$ is torsion-free.

\emph{Case 1. $y\notin A$.}
The element $y$ commutes with $a=y^m$, so $a=yay^{-1}\in yAy^{-1}$. Hence
\[
                   a\in A\cap yAy^{-1},\qquad y\notin AA=A .
\]
This is exactly a nonprincipal self-intersection covered by (M2).

\emph{Case 2. $y\in A$.}
Now the test in (M3) must have succeeded. Both $y$ and the chosen $z$ are conjugate to $x$ in $D$, so choose $h\in D$ with $y=hzh^{-1}$. If $h\in A$ then $a=hz^mh^{-1}$ is covered by the added representative. If $h\notin A$, then $y\in A\cap hAh^{-1}$. Apply (M2) to $y$. It gives $y=c b^k c^{-1}$ for some listed $b$ and $c\in A$. Raising to the $m$-th power gives $a=c b^{km}c^{-1}$, as required.
\end{proof}

\topic{Why Case 1 is needed.}
Take $D=\gen{r,b\mid r^2=b^3}$, $A=\gen r$ and $x=b$. The relator has exponent vector $(2,-3)$, so it cannot be a proper power. Thus $D$ is torsion-free by \cite[Theorem 1]{KMS}. The homomorphism to $\Z$ sending $r$ to $3$ and $b$ to $2$ shows that no conjugate of $b$ belongs to $A$, since $2\notin3\Z$. Now set $m=3$, $g=1$. In the notation of the proof,
\[
               y=b\notin A,\qquad a=y^3=b^3=r^2\in A .
\]
The test in (M3) adds no representative, but $a\in A\cap bAb^{-1}$ is covered by (M2).

\begin{lemma}[Powers in a coset]\label{lem:cosetpower}
Suppose $\Cdata(D)$ and $\Mdata(D)$ are available. Let $F$ be a finitely generated subgroup of a Magnus subgroup $A$, specified in its free basis. For $x\ne1$ and $g\in D$ one can compute
\[
                       \{i\in\Z\mid x^i\in gF\}
\]
as the empty set, a point or a full arithmetic progression, with coordinates in $F$ on success.
\end{lemma}
\begin{proof}
\topic{First ask when $x^i\in gA$.}
If $x\in A$, the answer is all of $\Z$ when $g\in A$ and the empty set otherwise. Suppose $x\notin A$. Writing $x^i=ga$ with $a\in A$ and using $x^ix=xx^i$ gives
\[
             gax=xga,\qquad ax=x'a,\qquad x'=g^{-1}xg .
\]
We first solve the last equation for $a$ and then check the power condition.

Allow the two occurrences of $a$ to differ. Use (M1) to find $a_0,b_0\in A$ with $a_0x=x'b_0$, or stop if there is no solution. Since $x\notin A$, the intersection $A\cap xAx^{-1}$ is trivial or infinite cyclic. In the trivial case there is just the one pair, which we keep only if $a_0=b_0$. Otherwise (M1) gives a generator $p$ and its second coordinate $q=x^{-1}px$. All pairs satisfying $ax=x'b$ are
\[
                   (a,b)=(a_0p^k,b_0q^k),\qquad k\in\Z .
\]
Indeed cancellation of the known pair gives $(a_0^{-1}a)x=x(b_0^{-1}b)$. To require $a=b$ solve
\[
                   p^r q^{-s}=a_0^{-1}b_0
\]
by (C2) in the free group $A$ and impose $r=s=k$. If the possible $k$ form $k_0+d\Z$ with $d>0$, the possible $a$ form $a_*\gen{p^d}$ with $a_*=a_0p^{k_0}$. The other possibilities are no $a$ or one $a$.

\topic{Checking that $ga$ is a power.}
So far we only know that $ga$ commutes with $x$. The centralizer can be larger than $\gen x$. For a single candidate test $ga\in\gen x$. For the family just obtained solve
\[
         x^i=g a_*p^{dj}
         \quad\Longleftrightarrow\quad x^i(p^d)^{-j}=g a_*
\]
by (C2) in $D$. Project its solution set to the first coordinate. This gives exactly the desired $i$ for $A$.

\topic{Passing from $A$ to $F$.}
For a single $i$ test $g^{-1}x^i\in F$ by folding in $A$. For a progression $i=i_0+dk$, $d>0$, put $u=g^{-1}x^{i_0}$ and $v=x^d$. Both belong to $A$, since
\[
             v=(g^{-1}x^{i_0})^{-1}(g^{-1}x^{i_0+d}).
\]
Now $g^{-1}x^i=u v^k$. Find $\gen v\cap u^{-1}F$ in $A$ by Section~\ref{sec:free-alg}. If it contains $v^{k_0}$, the remaining solutions satisfy $v^{k-k_0}\in\gen v\cap F$. A trivial intersection gives just $k_0$. A generator $v^e$ with $e>0$ gives $k\in k_0+e\Z$, hence $i\in i_0+dk_0+de\Z$. Read $uv^{k_0}$ and, where applicable, $v^e$ in the basis of $F$ to recover all coordinates.
\end{proof}

\section{Annular diagrams and strips of corridors}\label{sec:depthone}

\subsection{Cutting an annulus}\label{sec:annuli}
In Sections~\ref{sec:depthone}--\ref{sec:aux} write
\begin{equation}\label{hnn}
       L=\gen{H,t\mid t\alpha(p)t^{-1}=\beta(p)\ (p\in P)},\qquad
       A=\alpha(P),\quad B=\beta(P),
\end{equation}
where the \emph{edge group} $P$ is free of finite rank $r_P$ and $\alpha,\beta$ are injections. An \emph{incidence} means one of the two embeddings, or its image with its specified coordinates. A \emph{Magnus splitting} here means that $H$ has a finite one-relator presentation with nonempty cyclically reduced relator and the two images are Magnus subgroups. The \emph{height} homomorphism $\eta:L\to\Z$ kills $H$ and sends $t$ to one.

For a sign $\epsilon=\pm1$ define two maps from $P$ to $H$ by
\[
 (\lambda_+,\rho_+)=(\beta,\alpha),\qquad
 (\lambda_-,\rho_-)=(\alpha,\beta).
 \qquad
 \lambda_\epsilon(x)t^\epsilon=t^\epsilon\rho_\epsilon(x).
\]
An expression $h_0t^{\epsilon_1}h_1\cdots t^{\epsilon_n}h_n$ with $h_i\in H$ is \emph{reduced} if it has no pinch $t^\epsilon h t^{-\epsilon}$ with $h\in\rho_\epsilon(P)$. Its $t$-length $|\,\cdot\,|_t$ is $n$, independent of the reduced expression by the HNN normal form theorem \cite[IV.2]{lyndon2001combinatorial}. Require this condition also across the seam for a \emph{cyclically reduced} expression. Membership in the two incidences and the word problem in $H$ suffice for both reductions. Coordinates in a known incidence can be found by enumeration.

For example, to remove $t^\epsilon h t^{-\epsilon}$, find $x$ with $\rho_\epsilon(x)=h$ and replace the three terms by $\lambda_\epsilon(x)$. Each replacement removes two stable letters. If the pinch crosses the seam, rotate the word first. Rotation replaces $uv$ by $vu=u^{-1}(uv)u$, so we can keep the conjugator throughout.

A van Kampen diagram fills a word by discs labelled by defining relators and their inverses, allowing free cancellation. An \emph{annular diagram} uses the same cells on an annulus. We read both boundary words in the same circular direction. Its existence is equivalent to conjugacy, by cutting along a path between the boundaries or identifying the two conjugator sides of a disc diagram. Use the relations in \eqref{hnn} on a basis of $P$. A \emph{$t$-corridor} is a maximal band of these cells joined along $t$-edges. The two long sides of a band read the same word $x$ in the two incidence alphabets. We allow a band with $x=1$ and no cells, accounting for a pair of identified $t$-edges. Equivalently one may thicken all such edges before drawing the bands. The regions left over are diagrams over $H$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,smalllabel]
\begin{scope}[shift={(-2.9,0)}]
\foreach \a in {8,72,126,189,254,313}{
 \path[band] (\a:0.73) -- (\a:1.52) arc (\a:\a+11:1.52) -- (\a+11:0.73) arc (\a+11:\a:0.73) -- cycle;
}
\draw[rim] (0,0) circle (1.52) (0,0) circle (.73);
\draw[cutline] (45:.73)--(45:1.8) node[above right,smalllabel,seamink]{cut};
\node at (0,0){$V$};
\node at (155:1.83){$U$};
\node[smalllabel] at (0,-1.94){Corridors joining the boundaries};
\end{scope}
\begin{scope}[shift={(2.9,0)}]
\foreach \r in {.72,1.04,1.36}{
 \path[band,even odd rule] (0,0) circle (\r) (0,0) circle (\r-.115);
}
\draw[rim] (0,0) circle (1.52) (0,0) circle (.43);
\draw[cutline] (45:.43)--(45:1.8) node[above right,smalllabel,seamink]{cut};
\node at (0,0){$v$};
\node at (155:1.83){$u$};
\node[smalllabel] at (0,-1.94){Concentric rings};
\end{scope}
\end{tikzpicture}
\caption{The two forms of a reduced annulus with corridors. The dashed path runs through a base region on the left and crosses every ring on the right.}\label{fig:annuli}
\end{figure}

Take cyclically reduced boundaries and minimize the number of closed bands, called \emph{rings}. A ring bounding a disc can be removed, since its outer label belongs to $H$ and represents $1$ in the extension, hence in $H$. A corridor returning to the same boundary cuts off a disc disjoint from the other boundary. Choose an innermost such disc. The segment of the boundary between its ends contains no further stable letter. It must read the label of the intervening side of the corridor in $H$. The end letters are opposite, so this is a cyclic pinch. A corridor joining the boundaries excludes every essential ring. This proves the dichotomy in Figure~\ref{fig:annuli}, the annular form of Collins's lemma \cite{MillerSchupp,Short}.

\topic{Corridors joining the boundaries.}
Suppose some boundary contains a stable letter. Each occurrence must be paired with one on the other boundary. Disjointness preserves cyclic order, and reading both boundaries in the same direction pairs equal signs.

Both words have the same positive $t$-length $p$. Their signs agree after one of $p$ cyclic alignments. Number the corridors modulo $p$ and write
\[
 U=\prod_{i=0}^{p-1}u_i t^{\epsilon_i},\qquad
 V=\prod_{i=0}^{p-1}v_i t^{\epsilon_i},\qquad
 \lambda_i=\lambda_{\epsilon_i},\quad \rho_i=\rho_{\epsilon_i}.
\]
Let $x_i\in P$ be the label of corridor $i$, read from the $V$ boundary to the $U$ boundary. The region between successive corridors gives
\begin{equation}\label{eq:annular}
       \rho_{i-1}(x_{i-1})\,u_i=v_i\,\lambda_i(x_i)
                         \qquad(i\bmod p).
\end{equation}
Conversely, fill these rectangles in $H$ and glue the prescribed bands. To see the conjugator directly, append $t^{\epsilon_i}$ to both sides of \eqref{eq:annular}. The result is
\[
       \rho_{i-1}(x_{i-1})\,u_i t^{\epsilon_i}
                 =v_i t^{\epsilon_i}\rho_i(x_i).
\]
Move the label past each successive factor of $U$. The final label is the initial one, so $cU=Vc$ with $c=\rho_{p-1}(x_{p-1})$. This is for the chosen rotations. If they were $r^{-1}U_0r$ and $s^{-1}V_0s$, then $scr^{-1}$ conjugates the original $U_0$ to $V_0$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,smalllabel]
\path[band] (0,0) rectangle (1.42,1.65);
\path[band] (6.5,0) rectangle (7.92,1.65);
\foreach \x in {.46,.94,6.96,7.44} {\draw[bandink!65] (\x,0)--(\x,1.65);}
\foreach \y in {0,1.65} {
 \draw[rim,->] (-.85,\y)--(0,\y);
 \draw[rim,->] (0,\y)--(1.42,\y);
 \draw[rim,->] (1.42,\y)--(6.5,\y);
 \draw[rim,->] (6.5,\y)--(7.92,\y);
 \draw[rim,->] (7.92,\y)--(8.77,\y);
}
\foreach \x/\l in {.71/{t^{\epsilon_{i-1}}},7.21/{t^{\epsilon_i}}}{
 \node[above] at (\x,1.65){$\l$};
 \node[below] at (\x,0){$\l$};}
\draw[->,bandink,thick] (1.42,1.65)--(1.42,0) node[pos=.5,right]{$\rho_{i-1}(x_{i-1})$};
\draw[->,bandink,thick] (6.5,1.65)--(6.5,0) node[pos=.5,left]{$\lambda_i(x_i)$};
\node[above] at (3.96,1.65){$v_i$};
\node[below] at (3.96,0){$u_i$};
\node at (3.96,.82){$H$};
\end{tikzpicture}
\caption{A base region of the cut annulus. The two paths from its upper left to its lower right give \eqref{eq:annular}.}\label{fig:region}
\end{figure}

\topic{Concentric rings.}
When the boundaries are in $H$, each ring changes $\lambda_\epsilon(x)$ to $\rho_\epsilon(x)$, and each intervening annulus over $H$ conjugates one side label to the next. Thus a radial cut reads a word $h_0t^{\epsilon_1}h_1\cdots t^{\epsilon_n}h_n$ conjugating the inner word to the outer one. In a minimal stack this word is reduced. A pinch would replace two rings and the region between them by a conjugacy in $H$. Conversely any such chain of base conjugacies and changes of incidence gives an annulus. Zero rings means conjugacy in $H$.

For instance, let the outer and inner labels be $a,b\in H$. For a single ring the conditions are
\[
       a=h_0\lambda_\epsilon(x)h_0^{-1},
       \qquad \rho_\epsilon(x)=h_1 b h_1^{-1}.
\]
They imply $a=(h_0t^\epsilon h_1)b(h_0t^\epsilon h_1)^{-1}$. With several rings the same calculation is repeated. It will matter that $x$ is one element of $P$ read on two sides. Two unrelated choices of elements of the incidences would not give a ring.

Write $\tau(x)$ for the $t$-length after cyclic reduction. The two pictures show that $\tau$ is conjugacy invariant. We call $x$ \emph{elliptic} when $\tau(x)=0$ and \emph{translating} otherwise. Powers of a cyclically reduced word of positive $t$-length concatenate without pinches, so $\tau(x^m)=|m|\tau(x)$. An elliptic element has the order of its representative in $H$.

\subsection{Windows of consecutive corridors}\label{sec:windows}
A \emph{window} $W$ of length $n\ge1$ records a reduced string
\[
                 t^{\epsilon_1} g_1 t^{\epsilon_2}\cdots g_{n-1}t^{\epsilon_n}.
\]
For $n=1$ this means a single stable letter. Only the intervening base coefficients are recorded. A window is \emph{positive} if every sign is positive. Two successive letters and the intervening coefficient form a \emph{turn}, a \emph{reversal} if their signs differ. With $C=\rho_i(P)$ and $E=\lambda_{i+1}(P)$, the turn is \emph{principal} if $g_i\in CE$. A reversal cannot be principal.

A \emph{strip} from $W$ to $W'$ with the same signs is a solution $(x_1,\ldots,x_n)\in P^n$ of the open version of \eqref{eq:annular},
\begin{equation}\label{eq:strip}
              \rho_i(x_i)g_i=g'_i\lambda_{i+1}(x_{i+1})
                               \qquad (1\le i<n).
\end{equation}
There is no equation joining the last corridor to the first. We remember a filling by its tuple of labels. Suppose $x$ fills the strip from $W$ to $W'$ and $y$ the one from $W'$ to $W''$. Stacking them gives the tuple $yx$, since
\[
  \rho_i(y_i x_i)g_i
   =\rho_i(y_i)g'_i\lambda_{i+1}(x_{i+1})
   =g''_i\lambda_{i+1}(y_{i+1}x_{i+1}).
\]
The all-identity tuple compares a window with itself. Turning a strip upside down inverts its tuple. Hence existence of a strip defines an equivalence relation on windows. Its classes, called \emph{types}, include the signs.

The strips from $W$ to itself form a group $G_W$. Projection to any one corridor is injective, since a single label determines all the others by \eqref{eq:strip}. Each turn group is $C\cap g_iEg_i^{-1}$ in its first side coordinates. All strips from $W$ to $W'$ have the form $d z$ with $d$ any one such strip and $z\in G_W$. Hence a change of representative identifies the groups by conjugation, uniquely up to an inner automorphism. For $n>1$, deleting the first or last corridor embeds this group in the shorter window group.

For example, with one corridor there is no intervening rectangle and $G_W=P$. For $W=t^{\epsilon_1}g t^{\epsilon_2}$ a first side $a=\rho_1(x_1)$ can be used precisely when $g^{-1}ag\in\lambda_2(P)$. If so, the second label is forced to be $\lambda_2^{-1}(g^{-1}ag)$. For a longer window one repeats this test. The inverse operation, starting with the second label, uses conjugation by $g$. This is why any one coordinate suffices.

A window can also be read along the radial cut through $n$ rings. An element of $G_W$ is precisely a choice of their labels for the prescribed intervening paths $g_i$. Indeed cutting each base annulus between rings gives \eqref{eq:strip} with $g'_i=g_i$. The outer and inner readings in $H$ are $\lambda_1(x_1)$ and $\rho_n(x_n)$, respectively. Thus an open strip and a stack of rings use the very same groups.

\topic{Ranks.}
For a finitely generated free group $F$ put $\rr(F)=\max(0,\rk F-1)$. A finitely generated subgroup $C$ of a free group $H$ is \emph{strongly inert} if for each finitely generated $F\le H$,
\[
         \sum_{CgF\in C\backslash H/F}\rr(C\cap gFg^{-1})\le\rr(F).
\]
The auxiliary theorem has a free base. The induction in Section~\ref{sec:up} also needs some of the strip calculations over a torsion-free one-relator base.

\begin{thm}[Auxiliary HNN extensions]\label{th:depth-leaves}
The algorithms $\Cdata(L)$ are uniform for \eqref{hnn} when $H$ is free of finite rank and $A,B$ are strongly inert in $H$. The free bases and embeddings are given. The algorithm does not have to recognize strong inertia.
\end{thm}

A window group here need never become cyclic. For example, rewrite $\gen{a,t\mid [t^2,a]}$ at $t$. The base is free on $a_0=a$ and $a_1=tat^{-1}$, and conjugation by $t$ interchanges these generators. Both incidences are the whole base. Every positive window with all coefficients equal to $1$ has the whole rank-two group in its first coordinate. The stability argument of Section~\ref{sec:lifted-rectangles} depends on the particular character used there.

To \emph{base a window at position $j$}, allow only comparisons by strips with $x_j=1$. Indeed if $d$ is a comparison with $d_j=1$, conjugating a tuple by $d$ does not change its $j$-th coordinate. Thus the two groups read at that corridor are equal as subgroups of $P$. Two based windows can have the same type and still admit different continuations at the chosen corridor. The proof of Theorem~\ref{th:depth-leaves} uses the following three properties. We establish (W1) and (W2) also for Magnus splittings. For those splittings we will use the calculation on specified strips in (W3), without requiring a list of all types.

\begin{enumerate}[leftmargin=3.3em]
\item[(W1)] Every window with noncyclic group has constant sign. Distinct positive windows based at the same position on the same index interval have groups with at most cyclic intersection there.
\item[(W2)] Given a positive window with noncyclic group $F$, extend it by one positive corridor at a specified end. The sum of $\rr(F')$ over the resulting types is at most $\rr(F)$, where $F'$ is the group of the extension.
\item[(W3)] At any fixed length one can list all types with nontrivial group and compute their bases and deletion maps. For a specified pair one can find a strip or certify that none exists.
\end{enumerate}

\topic{Why a disagreement costs rank.}
We give the strip version of \cite[Lemmas 3.2--3.4]{Gersten26}. In the free case of Theorem~\ref{th:depth-leaves} and in a Magnus splitting, an incidence $E$ satisfies
\[
                 h\notin E\quad\Longrightarrow\quad
                 E\cap hEh^{-1}\text{ is at most cyclic}.
\]
Indeed, for a strongly inert $E$ use $F=E$ in the defining sum. The identity term is already $\rr(E)$, so every other term has reduced rank zero. For a Magnus subgroup use Collins's theorem \cite[Theorem 2.8]{LinHier}. A reversal has precisely this form of intersection because its two incidences agree and its coefficient is outside them. The whole window group embeds in the turn group.

Now start a comparison of two distinct based windows with the identity at the prescribed corridor. Extend it in both directions. Since each next label is forced, a failure must occur somewhere. Read towards the first failure, reversing the windows if necessary. Let $g,g'$ be the two next coefficients, $a$ the comparison already determined on the incoming side and $E$ the next incidence. Failure means that the required label
\[
                           h=g'^{-1}ag
\]
does not lie in $E$. Let $b$ be a label belonging to both based groups, and let $u$ be its reading on the incoming side of the first window. In the second window it reads $aua^{-1}$, by conjugating with the partial comparison. Each of these self-comparisons extends across its own rectangle. Consequently
\[
                v=g^{-1}ug\in E,\qquad
                hvh^{-1}=g'^{-1}aua^{-1}g'\in E.
\]
The map $b\mapsto v$ is injective. Its image lies in $E\cap h^{-1}Eh$, proving (W1).

\topic{Summing over extensions.}
Read the shorter window group $F$ on its exposed side. A choice $g$ of the next coefficient gives the extended group $F\cap gEg^{-1}$. Two choices $g,g'$ give the same type if and only if there are $a\in F,b\in E$ with $ag=g'b$. Necessity follows by restricting a comparison to the shorter window. For sufficiency the label $a$ gives a self-comparison of the shorter window, and the displayed equation extends it.

Thus we sum once per $FgE$. For a free base invert the representatives to obtain the sum for strong inertia of $E$ against $F$. In a Magnus splitting use \cite[Theorem 2.11]{LinHier} with $F$ in the preceding incidence and the whole next incidence strongly inert in itself. The relevant intersections are finitely generated. In the principal case use the intersection of the two Magnus subgroups \cite{Col04}, computed by \cite[Theorem E]{HowMagnus} when the union covers the relator, and then intersect with the transported subgroup in free coordinates. In the other cases the intersection is at most cyclic. This proves (W2) at the chosen end. Reading from the other end gives the other sum.

Neither (W1) nor (W2) uses hyperbolicity of the Magnus base. At length one there is just one positive type, of group $P$. Summing (W2) over the shorter types bounds the total reduced rank at each new length by $\rr(P)$. An extension of a cyclic group contributes zero. Each noncyclic type contributes at least one, so there are only finitely many of them at each length.

\subsection{Base groups and the strip calculation}\label{sec:hyper}
A finitely generated group is \emph{word-hyperbolic} if for some finite generating set there is a constant $\delta$ such that each side of every geodesic triangle in the Cayley graph lies within $\delta$ of the union of the other two. A subgroup is \emph{quasiconvex} if geodesics between its elements stay in a uniformly bounded neighborhood of it in the Cayley graph. From a presentation known to be hyperbolic one obtains a hyperbolicity constant \cite{Pap95}. For subgroups known to be quasiconvex one can find constants and automata for their geodesic representatives \cite{KapQAlg,KMWqc}. A rational subset is the image of a regular language of words. A uniform family of quasigeodesics has a common linear bound for the length of any subpath in terms of the distance between its ends, allowing an additive constant. We use Dahmani and Guirardel's theorem \cite[Theorem 1]{DG10} to decide systems of equations and inequations with variables restricted to rational sets admitting regular languages of uniform quasigeodesics. This includes quasiconvex subgroups and their cosets, in particular cyclic subgroups.

\begin{lemma}\label{lem:hyp}
For a word-hyperbolic group $V$, possibly with torsion, $\Cdata(V)$ is computable uniformly.
\end{lemma}
\begin{proof}
\topic{Orders and equations.}
Every finite subgroup is conjugate into a ball of radius $4\delta+2$ for a hyperbolicity constant $\delta$ \cite[proof of III.$\Gamma$.3.2]{BH99}. Let $M$ be the number of words up to that length. Test $x^d=1$ for $1\le d\le M$. The first success gives the order, and no success gives infinite order. The constrained equation theorem decides equality and $cuc^{-1}=v$. For (C2) use $X u Y=v$ with $X\in\gen x$, $Y\in\gen y$. On success find one pair of integer exponents by enumeration. Test $X u Y=u$ with $X\ne1$ as well. By injectivity of the coordinate projections this finds whether a nonzero difference exists. Use the divisor test of Section~\ref{sec:cyclicdata}.

\topic{Finding the direction of a power relation.}
For each ordered pair $x,y$ on the list, including $x=y$, ask whether
\[
        cXc^{-1}=Y,\qquad
        X\in\gen x,\quad Y\in\gen y,\quad X\ne1,\quad Y\ne1.
\]
If there is no solution, omit this edge. On success enumerate a pair of exponents $i,j$ witnessing the conjugacy and set $(a,b)=(|i|,|j|)/\gcd(|i|,|j|)$. The stable length $\sigma(x)=\lim_{k\to\infty}|x^k|/k$ is positive for infinite-order $x$ by \cite[III.$\Gamma$.3.17]{BH99}. Conjugation changes $|x^k|$ by at most twice the conjugator length, so $\sigma$ is invariant under conjugacy. Also $\sigma(x^i)=|i|\sigma(x)$. Every solution therefore has $|i|\sigma(x)=|j|\sigma(y)$ and gives the same coprime pair. The algorithm never needs the numerical stable lengths.

\topic{Bounding the first multiple.}
Take an arbitrary witness, inverting both powers if necessary. It gives
\[
            U^m=W^m=z,\qquad
            U=x^a,\qquad W=c^{-1}y^{\epsilon b}c
\]
for $m>0$ and $\epsilon=\pm1$. We must know how many multiples of $(a,\epsilon b)$ to test. Both $U$ and $W$ belong to the centralizer $C$ of $z$, in which $\gen z$ is central of finite index \cite[III.$\Gamma$.3.10]{BH99}. We show that $C$ has a homomorphism to $\Z$ with kernel of size at most $M$.

Choose coset representatives $r_1,\ldots,r_f$ and write $g r_i=r_{\pi_g(i)}z^{n_i(g)}$ for $g\in C$. Multiplying two such formulas gives
\[
        n_i(gh)=n_{\pi_h(i)}(g)+n_i(h).
\]
Since $\pi_h$ permutes the indices, $\chi(g)=\sum_i n_i(g)$ is additive. Also $\chi(z)=f$, so the kernel meets each coset in at most one element. It is a finite subgroup, hence has order at most $M$.

From $m\chi(U)=m\chi(W)$ we obtain $\chi(U)=\chi(W)$. The $M+1$ terms $U^kW^{-k}$ for $0\le k\le M$ all lie in this kernel. Two agree, say for $k<l$. Multiplying on the left by $U^{-k}$ and on the right by $W^l$ gives $U^{l-k}=W^{l-k}$ without assuming $U$ and $W$ commute. The integers $d$ with $U^d=W^d$ form a subgroup of $\Z$ by subtraction. Its positive generator is therefore at most $M$ and divides $m$.

For each sign and $1\le d\le M$, test $x^{ad}\sim_V y^{\pm bd}$ and insert a corresponding signed edge on success. Every multiple of an inserted edge is valid. Conversely the generator just found gives an inserted edge whose multiple realizes the arbitrary witness. No representatives of centralizers need to be computed.
\end{proof}

\topic{Listing windows.}
For (W3) over the free base of Theorem~\ref{th:depth-leaves}, the product of folded cores lists the double cosets with nontrivial intersection and gives their bases in both coordinates. Start with the two one-corridor windows and extend them successively, allowing both signs and discarding pinches. Only finitely many types with nontrivial group remain at each step.

More explicitly, at a given length keep a representative and a basis in the last side coordinates for each surviving type. For a chosen next sign let $E$ be the next incidence. Use the preceding list for the pair consisting of the last side group and $E$. In the reversal case drop a coefficient $g$ exactly when $g\in E$. Keep each remaining coefficient with nontrivial intersection, recording a basis in both coordinates. Restriction gives the prefix map. For the suffix map compare the suffix with the stored representative of its type by the next calculation. A discarded trivial group cannot acquire a nontrivial subgroup on further extension.

\topic{Filling a specified strip.}\label{para:strip}
This calculation works even for a torsion-free Magnus base with just $\Mdata(H)$. Compare signs first. In Figure~\ref{fig:region} solve $a g=g'b$, $a\in C$, $b\in E$. By (M1), or the preceding subgroup algorithms, one can find a pair $(a_0,b_0)$ or reject. All pairs are
\[
              (a_0z,b_0g^{-1}zg),\qquad z\in C\cap gEg^{-1}.
\]
Here is one step of the calculation. Express $a_0,b_0$ and the two intersection bases in $P$ using the two incidence maps. Suppose the previous rectangles permit the label set $rK$ on the shared corridor. Write $a_0J$ for the possible first labels of the new rectangle in these coordinates, and $\theta:J\to J'$ for the isomorphism on the two intersection groups. Intersect $rK$ with $a_0J$ by folding. If it is empty, stop. Otherwise take one common element $u=a_0z_0$. The allowed pairs are now exactly
\[
       (u k,\ b_0\theta(z_0)\theta(k))\qquad(k\in K\cap J).
\]
Thus the next label set is again a known translate of a finitely generated subgroup. Start with all of $P$. By retaining each correspondence we can read any successful last label back to the first, and recover tuples for a basis when the boundaries agree. This proves (W3) in Theorem~\ref{th:depth-leaves}. The same calculation on specified strips works for general Magnus bases, even when one cannot list all types with cyclic group.

We shall also use the disc version. To solve $a w=w'b$ with $a,b$ in prescribed base subgroups and $w,w'$ reduced, all corridors must run from $w$ to $w'$. At the two ends use the rectangles between the prescribed groups and the first and last incidences. When $a,b$ range over all of $H$, only the intervening rectangles impose constraints. In particular, if two reduced words are equal, the products of the letters preceding their $i$-th stable letters differ on the right by an element of $\lambda_i(P)$. This follows by cutting the disc just before that corridor.

In detail, if $w=h_0t_1\cdots t_n h_n$ and $w'=h'_0 t_1\cdots t_n h'_n$ with $t_i=t^{\epsilon_i}$, the end conditions for $n>0$ are
\[
      a h_0=h'_0\lambda_1(x_1),\qquad
      \rho_n(x_n)h_n=h'_n b.
\]
If $a=b=1$, let $r_i,r'_i$ be the respective prefixes ending just before $t_i$. The first condition gives $(r'_1)^{-1}r_1=\lambda_1(x_1)$. Sliding this label past $t_1$ and applying the next rectangle gives the corresponding equation at $2$, and hence $(r'_i)^{-1}r_i\in\lambda_i(P)$ at every $i$.

\subsection{Closing a strip with one cyclic window}\label{sec:segment-tests}
Cyclically reduce the two translating inputs $U,V$. Compare the $t$-lengths and try the sign-preserving cyclic alignments of Section~\ref{sec:annuli}. Unroll each boundary periodically, so a window may cross the seam any number of times.

\begin{prop}\label{prop:depth-tests}
In the setting of Theorem~\ref{th:depth-leaves}, or over a torsion-free Magnus base with $\Mdata(H)$, conjugacy of translating inputs is decidable given a window with cyclic or trivial group on either periodic boundary.
\end{prop}
\begin{proof}
Take that boundary as the lower one. Cut out an interval of consecutive corridors containing the specified window and at least $p+1$ corridors, where $p$ is the common period length. Fill the strip, rejecting the alignment if this is impossible. Its lower window group embeds in the given cyclic or trivial group by restriction. Thus the possible labels at every position are simultaneously
\[
                      x_i=d_i b_i^k,\qquad k\in\Z,
\]
where $d$ is one filling and $b$ is a generating tuple, taken to be $1$ in the trivial case. To reglue, impose
\begin{equation}\label{eq:seam}
                    d_i b_i^k=d_{i+p} b_{i+p}^k
\end{equation}
for every $i$ for which both indices occur. If the group is trivial, simply compare the $d_i$. Otherwise every $b_i$ is nontrivial. For each $i$ solve
\[
              b_i^r b_{i+p}^{-s}=d_i^{-1}d_{i+p}
\]
by (C2) in $P$, and impose $r=s=k$. Each test gives the empty set, a point or a progression. Intersect these finitely many subsets of $\Z$ by ordinary congruences. It is essential to use the same $k$ at every cut. A successful $k$ makes the labels periodic, and an interval of $p+1$ corridors already contains every adjacent pair modulo $p$. Thus all equations in \eqref{eq:annular} hold. Conversely unrolling a genuine annulus gives one of the tested tuples. This works also for $p=1$, when the two ends of one rectangle must match. By (W1) any change of sign supplies a suitable two-corridor window.
\end{proof}

\subsection{Cyclic equations and translating powers}\label{sec:translate}
\begin{prop}\label{prop:power-equations}
Suppose either that the hypotheses of Theorem~\ref{th:depth-leaves} hold or that we have a torsion-free Magnus base with $\Cdata(H)$ and $\Mdata(H)$. If conjugacy in $L$ is decidable, we can compute \textup{(C2)} and the power graph for translating inputs in $L$.
\end{prop}
\begin{proof}
We first record a rank bound. We then solve the equation in (C2), distinguishing how many of its two powered elements have positive cyclic $t$-length. When both lengths are positive we will have to search over an unbounded sequence of candidate exponent pairs. Its termination argument will also bound the exponents that need to be tested for (C3).

\topic{A rank bound for nested strips.}
Read a nested sequence of windows in one common corridor. Their groups $F_i$ decrease inside $P$ and have rank at most $r_P$ by (W1)--(W2). Their intersection also has rank at most $r_P$. For $r_P=0$ this is immediate. Recall that an inclusion $B\le F$ of free groups is \emph{algebraic} if no proper free factor of $F$ contains $B$.
Let $F_\infty=\bigcap_i F_i$. If it had rank greater than $r_P$, choose $r_P+1$ members of a free basis of $F_\infty$ and let $B$ be the subgroup they generate. For each $i$ let $J_i$ be the smallest free factor of $F_i$ containing $B$. These factors exist and are algebraic extensions of $B$ \cite[Theorem 3.16]{MVWfree}. Now $J_i\cap F_{i+1}$ is a free factor of $F_{i+1}$ containing $B$, so
\[
             B\le J_{i+1}\le J_i\cap F_{i+1}\le J_i .
\]
There are only finitely many algebraic extensions of the finitely generated $B$ inside $P$ \cite[Proposition 3.7]{MVWfree}. Thus $J_i$ eventually equals a fixed $J\le F_\infty$. Since $B$ is a free factor of $F_\infty$, it is a free factor of $J$. This forces $\rk J\ge r_P+1$, whereas $J$ is a free factor of some $F_i$ of rank at most $r_P$. We use this contradiction only to bound the rank. We need no algorithm for computing $F_\infty$.

\topic{Equations with powers.}
Right multiplication by $u^{-1}$ changes $x^iuy^j=v$ into $x^i(uyu^{-1})^j=vu^{-1}$. Rename the second generator and target. Thus we must solve $x^iy^j=z$. By Section~\ref{sec:cyclicdata} it suffices to find one solution or decide emptiness, and to repeat with $z=1$ excluding $(0,0)$. For cyclic membership $a\in\gen x$ with $\tau(x)>0$, the only candidates have $|i|=\tau(a)/\tau(x)$. For $\tau(x)=0$ conjugate $x$ into $H$ and apply the same conjugation to $a$. Reject if the latter has positive reduced $t$-length, and otherwise use cyclic membership in $H$.

\topic{One positive length.}
Suppose $\tau(x)>0$ and $y=v b v^{-1}$ for $b\in H$. At a solution,
\[
        |i|\tau(x)=\tau(x^i)\le |x^i|_t
                   =|zv b^{-j}v^{-1}|_t\le |z|_t+2|v|_t .
\]
For each of these finitely many $i$ test $x^{-i}z\in\gen y$. If the roles are interchanged invert the equation to obtain $y^{-j}x^{-i}=z^{-1}$.

\topic{Both lengths zero.}

If $x=u a u^{-1}$ and $y=v b v^{-1}$ with $a,b\in H$, put $w=u^{-1}v$ and $w'=u^{-1}zv$. Fill the rectangle
\[
                         a^i w=w'b^{-j}.
\]
When $w,w'$ are both in $H$ use (C2) there. Otherwise unequal lengths or unequal signs give failure. For matching positive lengths first allow arbitrary side labels $a',b'\in H$ in $a'w=w'b'$. By Section~\ref{sec:hyper} the possible $a'$ form the empty set or a translate $d_0 F$. If $w$ begins with $h_0 t^{\epsilon_1}$, its self-comparison requires $a'h_0=h_0\lambda_1(x_1)$. Thus $h_0^{-1}Fh_0$ is a computable finitely generated subgroup of $\lambda_1(P)$.

Apply Lemma~\ref{lem:cosetpower} to $h_0^{-1}a h_0$ and the translate $(h_0^{-1}d_0h_0)(h_0^{-1}Fh_0)$, or use the folded coset calculation of Section~\ref{sec:free-alg} when $H$ is free. This gives exactly the $i$ which allow \emph{some} right side in $H$. It remains to require that side to be $b^{-j}$. A single $i$ leaves one cyclic membership test. For a progression $i=i_0+dk$, $d>0$, put $r_i=w^{-1}a^{-i}w'$. All these $r_i$ lie in $H$ by the preliminary test. Hence so does $r_{i_0}r_{i_0+d}^{-1}=w^{-1}a^d w$. Substitution gives the equation
\[
               (w^{-1}a^d w)^k b^j=w^{-1}a^{-i_0}w'
\]
in $H$. Its solutions $(k,j)$ give exactly the required pairs $(i_0+dk,j)$. For the homogeneous test discard the origin in this last pair of coordinates. If a full progression remains available one can always avoid one forbidden pair.

\topic{Two positive lengths.}
Invert the generators as necessary and try all four quadrants with $i,j\ge0$. Write $x=u x_0u^{-1}$, $y=v y_0v^{-1}$ with $x_0,y_0$ cyclically reduced. The equality $x^i=z y^{-j}$ gives $i\tau(x)\le |z|_t+j\tau(y)+2|v|_t$. The equality $y^j=x^{-i}z$ gives the reverse bound with $2|u|_t$. Thus
\[
        |i\tau(x)-j\tau(y)|\le |z|_t+2|u|_t+2|v|_t .
\]
For each integer $c$ in this bounded range solve $i\tau(x)-j\tau(y)=c$. Write $d=\gcd(\tau(x),\tau(y))$. There is a solution over $\Z$ if and only if $d$ divides $c$. In that case use the extended Euclidean algorithm to obtain one. The general solution differs from it by an integer multiple of the positive pair
\[
               (p,q)=(\tau(y)/d,\tau(x)/d).
\]
Take the first point $(i_0,j_0)$ with both coordinates nonnegative, moving one further step if the origin is forbidden. The candidates for this $c$ are $(i_0,j_0)+m(p,q)$ for $m\ge0$. Multiplying on the left by $x^{-i_0}$ and on the right by $y^{-j_0}$ gives
\[
             (x^p)^m(y^{-q})^{-m}=x^{-i_0}z y^{-j_0}.
\]
Conjugate by $u^{-1}$ and put
\[
 U=x_0^p,\quad V=y_0^{-q},\quad b=u^{-1}v,\quad
 Y=bVb^{-1},\quad Z=u^{-1}x^{-i_0}z y^{-j_0}u.
\]
We now seek $m\ge0$ with $U^mY^{-m}=Z$. The two cyclically reduced words $U,V$ have the same positive $t$-length $l=p\tau(x)=q\tau(y)$.

\topic{The cancellation test.}
Put $D=|b|_t$ and $A_m=U^m b V^{-m}$. We seek $A_m=Zb$. If $|A_m|_t>D$ for even one $m$, then
\begin{equation}\label{eq:escape}
                |A_{m+k}|_t=|A_m|_t+2kl\qquad(k\ge0).
\end{equation}
Indeed, in a reduction of the three blocks, no two stable letters of the same block can cancel with one another. The intervening subword would already have admitted a pinch. If all $ml$ stable letters of an outside block disappeared they would consume $ml$ partners, leaving at most $D$ stable letters. Thus some of each outside block survives. Cancellations remove only a suffix of the first and a prefix of the last. Both outer ends are intact, so adjoining the next copies introduces no pinch. This proves \eqref{eq:escape} and gives a stopping rule by comparison with $|Zb|_t$.

More precisely, once such an $m$ occurs, test the remaining indices only up to the first one with $|A_{m+k}|_t>|Zb|_t$. Beyond it equality is impossible. This does not tell us when to stop if the length never exceeds $D$. We use a second search in that case.

We next show that if $|A_m|_t\le D$ for every $m$, there is a finitely generated free group $K$ of rank at most $r_P$ inside a specified conjugate of an incidence such that
\begin{equation}\label{eq:capture}
                    h=UY^{-1}\in K,\qquad UKU^{-1}\le K.
\end{equation}
Read the repeated words $U^{-1}U^{-1}\cdots$ and $V^{-1}V^{-1}\cdots$. Write $u_i,v_j$ for the prefixes just before stable letters $i,j$, starting at $1$. In $bV^{-m}$ the number $s$ of letters cancelled from $b$ is constant once $ml>D$, since some of $V^{-m}$ survives. Put $\delta=D-2s$. Compare the reduced sides of
\[
                           U^{-m}A_m=bV^{-m}.
\]
Fix $i>D$ and choose $ml\ge i+l+D$. Reduction on the left can remove at most $D$ stable letters from the end of $U^{-m}$. In particular its letters at $i$ and $i+l$ survive. On the right, $D-s$ stable letters of $b$ survive and the first $s$ stable letters of $V^{-m}$ disappear. Thus original letter $j$ of $V^{-m}$ now has position $(D-s)+(j-s)=j+\delta$. The match for $i$ has $j=i-\delta$. Applying the prefix calculation from Section~\ref{sec:hyper} to the two reduced sides gives
\[
                   u_i^{-1} b v_j\in\lambda_{\epsilon_i}(P),
\]
where $\epsilon_i$ is the common sign. Cancellations preceding the matched letter leave its prefix unchanged as a group element. The same comparison one period later, using $u_{i+l}=U^{-1}u_i$ and $v_{j+l}=V^{-1}v_j$, gives
\[
 u_i^{-1}h u_i=(u_{i+l}^{-1} b v_{j+l})(u_i^{-1}b v_j)^{-1}
                          \in\lambda_{\epsilon_i}(P).
\]
Indeed the product in the middle is $u_i^{-1}U b V^{-1}v_j v_j^{-1} b^{-1}u_i=u_i^{-1}UY^{-1}u_i$. Set
\[
        Q_i=u_i\lambda_{\epsilon_i}(P)u_i^{-1},
                   \qquad K=\bigcap_{i>D} Q_i .
\]
We have just proved $h\in Q_i$ for each $i>D$. Since $UQ_{i+l}U^{-1}=Q_i$, any $k\in K$ has $UkU^{-1}\in Q_i$ for every $i>D$. This proves \eqref{eq:capture}.

To bound the rank, consider $\bigcap_{i=D+1}^n Q_i$. For a member $g$, write $u_i^{-1}g u_i=\lambda_{\epsilon_i}(x_i)$. If $u_{i+1}=u_i t^{\epsilon_i}g_i$, the next condition says
\[
      \lambda_{\epsilon_{i+1}}(x_{i+1})
               =g_i^{-1}\rho_{\epsilon_i}(x_i)g_i .
\]
This is exactly \eqref{eq:strip} with equal rows. Conversely a tuple solving these equations determines $g$ by its first coordinate. The finite intersections are therefore nested window groups in a single copy of $P$. The rank bound proved above applies to their intersection $K$.

\topic{The two searches.}
Run the following procedures in parallel, alternating finite steps so neither can block the other.
\begin{enumerate}
\item Compute $A_0,A_1,\ldots$, testing equality to $Zb$ at each step. If $|A_m|_t>D$, use \eqref{eq:escape} to finish this search in finite time.
\item Enumerate finite tuples in $Q_{D+1}$, including the empty tuple. For their generated subgroup $K'$ test $h\in K'$ and $UgU^{-1}\in K'$ for each listed generator $g$. To test membership first conjugate back into incidence coordinates, test membership in the incidence, then fold in $P$.
\end{enumerate}
If the first procedure does not finish, the bounded case proves that some finite tuple in the second search works. Any successful subgroup, even a smaller one than the intersection above, suffices. For the remainder of the calculation of (C2) denote this successful subgroup by $K$. Its rank need not satisfy the bound on the original intersection. Put $D_m=U^mY^{-m}$. Then
\[
           D_0=1,\qquad D_{m+1}=U D_m U^{-1}h .
\]
Thus $D_m\in K$ for all $m$. Reject the progression if $Z\notin K$. Otherwise introduce a fresh free generator $s$ and define an endomorphism of $K*\gen s$ by
\[
          \psi(g)=UgU^{-1}\quad(g\in K),\qquad \psi(s)=hs .
\]
It is injective, being the composition of the embedding on $K$ fixing $s$ with the automorphism fixing $K$ and sending $s$ to $hs$. If $\psi^m(s)=D_ms$ then $\psi^{m+1}(s)=U D_m U^{-1}hs=D_{m+1}s$. Consequently
\[
            U^mY^{-m}=Z\quad\Longleftrightarrow\quad \psi^m(s)=Zs .
\]
Apply Logan's orbit algorithm \cite[Theorem 5.5]{Log25}. The kernel term there is trivial by injectivity. This decides the progression. An affirmative test also permits us to recover $m$ by direct enumeration. We have now completed (C2).

\topic{Power graphs for translating elements.}
For each pair $x,y$, including self-pairs, compute the same coprime $p,q$ from their positive cyclic lengths. If some powers are conjugate, their cyclic lengths agree. After possibly inverting both, their exponents must therefore be $(mp,\epsilon mq)$ for $m>0$ and $\epsilon=\pm1$. We explain why only boundedly many $m$ need be tested.

Choose a cyclic reduction $U$ of $x^p$ and a conjugate $Y=bVb^{-1}$ of $y^{\epsilon q}$, with $V$ cyclically reduced, for which $U^m=Y^m$. This choice is for the proof of the bound only. Then
\[
            A_{n+m}=U^n(U^m b V^{-m})V^{-n}=U^n b V^{-n}=A_n .
\]
Hence \eqref{eq:escape} is impossible and we can use the actual intersection in the bounded case, of rank at most $r_P$. Here we do not use the subgroup returned by the second search. The equality of powers gives $\psi^m(s)=s$. If $d$ is the first positive return time, division of $m$ by $d$ shows that $d\mid m$. By \cite[Corollary 5.2]{CarvalhoPeriods} this $d$ is bounded by a computable constant depending only on the rank of $K*\gen s$. Take the maximum over ranks $1$ through $r_P+1$, using two for rank one.

Test $x^{dp}\sim_L y^{\epsilon dq}$ for both signs and every $d$ up to this bound, inserting $(dp,\epsilon dq)$ on success. Each inserted relation holds at every multiple. Conversely the return time associated to any witness is among the tested integers and divides its multiplier. This proves (C3) on translating inputs without supplying a conjugator or an infinite intersection to the algorithm.
\end{proof}

\section{An inequality for finite path counts}\label{sec:counts}
\subsection{Cyclic and linear counts}\label{sec:calculus}
A ring has a cyclic side label. A corridor joining the boundaries has a label with two specified ends. We need the same count in these two settings. We pass from cyclic inequalities to linear ones by controlling the error at the two ends. The counts are taken in folded graphs for the window groups, so a letter need not correspond to a single cell of the diagram.
Use a finite connected core graph for each free group of positive rank, with a chosen identification of its fundamental group. Write $[z]$ for the immersed circuit representing the conjugacy class of $z\ne1$, retaining the number of traversals for a proper power. A \emph{local function} is a rational linear combination of counts of finitely many nonempty oriented reduced paths. Occurrences may overlap. On a circuit, count starting positions in one period, continuing periodically as needed. On a based reduced path count only occurrences wholly contained in the path. Write $L([z])$ for the cyclic evaluation and $L^*(z)$ for the latter evaluation on a tightened based loop. Tightening means cancelling all backtracking.

For example, in the rose on $a,b$, the subword $ba$ occurs once on the circuit $[ab]$ and zero times in the linear word $ab$. The word $[abab]$ contributes two occurrences. In particular taking a power multiplies a cyclic count by the degree of the covering of the circuit.

We record the effective versions of the count operations used below. They are the graph versions of the frequency coordinates of Kapovich \cite[\S\S3--5]{KapFreq} and the induction and capping of \cite[Lemmas 3.8--3.9]{Gersten26}. We include the algorithmic details because our searches have to verify an inequality on \emph{all} circuits.

\begin{lemma}\label{lem:counts}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Under an injection of finite-rank free groups the pullback of a local function on circuits is an effectively computable local function.
\item For a finite list of local functions the cone of nonnegative real combinations of their simultaneous circuit values is effectively rational polyhedral.
\item A homogeneous linear inequality between cyclic counts for the images of every nontrivial $z$ under finitely many injections holds for the corresponding linear counts up to an effective additive error independent of $z$.
\end{enumerate}
\end{lemma}

\begin{proof}
\topic{(a) Pulling a count back.}
Let $f$ represent the injection by a map between finite graphs, taking edges to finite edge paths. Lift to the two universal covering trees, with edges of length one. There are effective constants $K\ge1$, $C\ge0$ such that
\[
       K^{-1}d(x,y)-C\le d(fx,fy)\le Kd(x,y)+C .
\]
Here and below the lift is also called $f$. To obtain the constants, choose a based graph map for the injection by first mapping to the folded \emph{based} graph of the image. Keep the stem from the basepoint to the unbased core. For instance $a\mapsto bab^{-1}$ requires the stem labelled $b$. The immersion of this folded graph lifts to an isometric embedding into the target tree. The map to the folded graph is an isomorphism on fundamental groups. Find an inverse graph map up to homotopy by reading inverse basis images and matching basepoints. Subdivide if necessary. The maximum edge lengths for the two maps bound their Lipschitz constants. The lifted composite moves each vertex by a bounded distance, computed on representatives of the finitely many vertex orbits with compatible lifts. Applying the inverse to $fx,fy$ now gives the lower bound. Increase the constants to cover edge interiors. If a different representative of the same based map was chosen initially, the corresponding equivariant lifts differ by a computably bounded amount on a finite fundamental domain and hence everywhere.

There is consequently a computable bound $D$ on the distance from the image of a point of a geodesic segment to the tightened image segment. Indeed, an excursion in a tree returns to its attachment point. The two preimages of that point are at distance at most $KC$, so the length of the intervening image path is bounded by the Lipschitz constant times $KC$. The same bound works for lines by taking longer segments. In particular, at a cut of a reduced word, the cancelled part on either side is bounded by $D$. This is the \emph{bounded cancellation} estimate used below.

Fix a target test path of length $r$. On a periodically repeated source circuit let $v_i$ be the successive lifted vertices and let $p_i$ be the projection of $f(v_i)$ onto the tightened oriented image line. Count starts of the test path on $[p_i,p_{i+1})$ if the projections go forward. If they go backwards, subtract the number of starts on $[p_{i+1},p_i)$. In both cases read the test in the orientation of the image line. A stationary projection contributes zero.

For a source period of length $n$, $p_n$ is the translate of $p_0$ by the image of the circuit element. Subdivision and reversal of intervals make the signed counts telescope to the count on $[p_0,p_n)$. This interval covers the image circuit with its full multiplicity, even for a proper power.

To compute a single contribution it suffices to inspect a bounded source interval around $[v_i,v_{i+1}]$. Here is one way to choose its size. Let $M$ bound the image length of an edge. Projections of consecutive vertices are at distance at most $M$, and projections of vertices $k$ apart are at distance at least $k/K-C-2D$. Choose $k$ so the latter exceeds $r+2M+2D+2$. All vertices at least $k$ ahead project beyond the required interval in the positive direction. Indeed they go to the positive end and, by the two bounds, cannot jump from one side of that interval to the other. The analogous assertion holds behind. The geodesic joining the images of the two distant endpoints therefore contains the required interval and its $r$-edge continuation. Projection onto that finite geodesic gives the same $p_i,p_{i+1}$. Tabulate this signed contribution for every source path of the chosen length. Summing the table against source path counts proves (a).

\topic{(b) Reducing infinitely many circuits to a finite test.}
Choose $k\ge2$ at least as large as every test length. Form a directed graph with reduced paths of length $k-1$ as vertices. Each reduced $k$-path gives an arrow from its prefix to its suffix. The $k$-path counts of a circuit are a \emph{circulation}, meaning that the weights are nonnegative and at every vertex the total incoming weight equals the total outgoing weight. A shorter test is recovered by summing the weights of the $k$-paths beginning with that test.

Conversely, follow positive-weight arrows until a vertex repeats. Subtract the smallest weight on the resulting simple directed cycle all the way around it. This preserves balance and removes at least one positive arrow. Repeating writes every circulation as a nonnegative sum of simple cycles. Each cycle spells a periodic reduced path, since consecutive words overlap in $k-1$ edges even at the last join. Thus the finitely many simple cycles generate the required cone after taking the indicated linear combinations of counts. An inequality on every circuit can be checked on this finite list.

\topic{(c) Controlling the two ends.}
An element $z$ gives a reduced based loop which may cancel across its seam. Closing it by direct cyclic reduction can lose an arbitrarily long conjugating path. Instead append a connector of bounded length so that the result is cyclically reduced. In rank one no connector is needed. In a core of rank at least two the graph of nonbacktracking transitions is strongly connected. To reverse a directed edge, make a detour to a circuit on its far side after deleting that edge, traverse the circuit and return. Both sides of a bridge contain circuits since the core has no leaves. Deleting a nonbridge leaves a connected graph of positive rank. Such detours remove any required immediate reversal in a connecting walk. We can therefore tabulate a connector for each pair of possible last and first edges.

Apply the cyclic inequality to this \emph{same} extended loop for all injections. In a target tree project the two ends of the original lifted path onto the line of the extended circuit. They move by at most $D$. The signed count between the projections differs from the linear count by a bounded error, since only the two end portions and starts within $r$ of them can differ. If the projections occur in reverse order, bounded cancellation for the extended path bounds that backwards excursion as well. The projected connector contributes at most its bounded image length. Multiply these errors by the absolute coefficients of the tests and sum. This gives the claimed effective error. The empty loop has all linear counts zero.
\end{proof}

We will also multiply a reduced based loop $z$ on the left by $a$ and on the right by $c$. Tightening $azc$ deletes at most $|a|+|c|$ letters of $z$, all at its ends. A length-$r$ test loses or gains starts only there, in the inserted letters or within $r$ of a join. Thus each fixed linear count changes by at most $C(1+|a|+|c|)$ for an effective $C$. Lengths here can be taken in a chosen free basis by increasing $C$ using the lengths of its representing loops.

\subsection{The graph of positive windows}\label{sec:certificate}

Assume (W1)--(W3). For $\ell\ge1$ form a finite directed graph with vertices the noncyclic positive $\ell$-window types, and arrows the noncyclic positive $(\ell+1)$-window types, from prefix to suffix. Use the corresponding free groups and write the two maps for an arrow $b$ from $v$ to $w$ as
\[
              F_v\xleftarrow{\,i_b\,} E_b
                          \xrightarrow{\,j_b\,} F_w .
\]
Here $i_b$ drops the last corridor and $j_b$ the first, followed by comparison with the chosen representatives. Such a comparison is determined up to a self-strip. Hence these maps are determined up to conjugation in the endpoint groups, which does not change cyclic counts.

\topic{Why only cycles remain.}
Let $R_\ell$ be the sum of the reduced ranks at length $\ell$, and $n_\ell$ the number of noncyclic types there. We have $n_\ell\le R_\ell\le\rr(P)$. Summing (W2) over extensions on the right gives $R_{\ell+1}\le R_\ell$. Once this nonnegative integer stops decreasing, there is equality at every vertex. Otherwise a strict inequality at one vertex would survive in the sum. Each vertex has positive reduced rank, so each has an outgoing arrow. Applying the same argument on the left gives an incoming arrow at each vertex.

There are $n_{\ell+1}$ arrows. Thus $n_{\ell+1}\ge n_\ell$ from now on, and this bounded sequence of integers also stabilizes. Once $n_{\ell+1}=n_\ell$, every vertex has exactly one incoming and one outgoing arrow. Hence the graph is a disjoint union of directed cycles. A unique outgoing \emph{type} does not imply that its inclusion $i_b$ is surjective. This is why we will keep track of the individual lifts of powers.

Choose the core of each window group in the coordinates of an interior corridor, as near the center as possible. In a core a \emph{mark} is a connected core subgraph of positive rank. At each vertex and arrow take marks that are pairwise disjoint, even at vertices. Their fundamental groups are simultaneous free factors, as one sees by extending the union of their spanning trees to a spanning tree. Write $q_v$ and $q_b$ for the numbers of edge traversals outside the marks in the vertex and arrow cores, respectively.

In this basis the generators from a mark are the edges of that mark outside its spanning tree. Disjoint marks use disjoint sets of basis elements. The other basis elements will be called \emph{complementary}. For a circuit $[z]$, the value $q_v([z])$ is zero precisely when the entire circuit lies in a single mark. To go from one mark to another the circuit must traverse an outside edge.

\begin{prop}[Finite inequalities for window groups]\label{certificate}
At some length $\ell$ for which the graph is a union of cycles there are marks at its vertices and arrows and local functions $L_v$ with the following properties.
\begin{enumerate}
\item Each incidence induces a bijection from the marks of its arrow to those of its endpoint, mapping each corresponding pair of fundamental groups isomorphically up to conjugacy. The functions $L_v$ vanish on circuits contained in a mark.
\item For every arrow $b:v\to w$ and every $1\ne z\in E_b$,
\begin{equation}\label{ineq}
 q_b([z])+q_v([i_b z])+q_w([j_b z])\ \le\
                  L_w([j_b z])-L_v([i_b z]).
\end{equation}
\end{enumerate}
Such data can be found by search.
\end{prop}

\topic{How the inequality will be used.}
If a circuit is carried from vertex to vertex through successive arrows, the negative term at one step cancels the positive term at the preceding step. Each visit outside the marks costs at least one in the left side. This bounds the number of such visits by the difference of the two endpoint values. On a closed walk of circuits the total difference is zero. With based paths we incur a bounded error at each join and must also account for the fixed coefficients of the rectangles. Section~\ref{sec:pos} carries out this calculation.

We may replace $L_v([z])$ by $\tfrac12(L_v([z])+L_v([z^{-1}]))$, since the outside counts are unchanged by inversion. Reading an arrow backwards interchanges its two ends, so the reverse inequality uses $-L$. The proof in Appendix~\ref{app:finite} includes the search for these data. It never requires deciding when the ranks have stabilized.

\section{Conjugacy in the auxiliary extension}\label{sec:aux}
We prove Theorem~\ref{th:depth-leaves}. Fix the length $\ell$ and the data of Proposition~\ref{certificate}. For $r_P\le1$ take $\ell=1$ and the empty noncyclic graph.

\subsection{Closing a directed period}\label{sec:pos}
Take two boundary words of common positive $t$-length $p$ and fix a cyclic alignment as in Section~\ref{sec:annuli}. If either periodic boundary contains a window of length at most $\ell+1$ with cyclic or trivial group, use Proposition~\ref{prop:depth-tests}. Only $p$ starting positions for each length need be checked. Otherwise (W1) makes both periods directed. Invert both if needed.

Unroll the annulus. At each position $i$ take the next $\ell+1$ corridors. Fill this strip between the two given boundaries, rejecting the alignment on failure. Write its labels as
\[
                     d_i\,\eta_i(z_i),\qquad z_i\in E_{b_i},
\]
where $d_i$ is one filling, $b_i$ the type of the lower window and $\eta_i$ an identification of its representative group with that lower window group. Choose the same data at $i+p$. The suffix of strip $i$ and the prefix of strip $i+1$ have $\ell$ corridors in common. Write $+$ for restriction to that suffix and $-$ for restriction to that prefix. The condition for gluing is
\[
       \eta_i(z_i)^+=(d_i^+)^{-1}d_{i+1}^-\,\eta_{i+1}(z_{i+1})^-.
\]
To check this formula, the shared labels must satisfy $d_i^+\eta_i(z_i)^+=d_{i+1}^-\eta_{i+1}(z_{i+1})^-$. The two fixed tuples $d_i^+,d_{i+1}^-$ compare the same lower and upper overlaps. Their quotient $D_i=(d_i^+)^{-1}d_{i+1}^-$ is therefore a self-strip of the lower overlap. Read everything in the representative group of that overlap. There the two restrictions have the form
\[
            r_i j_{b_i}(z_i)r_i^{-1},\qquad
            s_i i_{b_{i+1}}(z_{i+1})s_i^{-1}.
\]
The conjugating elements come from the two choices of comparison with the representative. They are found by composing one comparison with the inverse of the other. The gluing equation now has the form \eqref{match} below with $a_i=r_i^{-1}D_i s_i$ and $c_i=s_i^{-1}r_i$.

Impose $z_{i+p}=z_i$. If all overlaps agree, every corridor in the unrolled strip has a single label and the labels repeat after $p$ steps. The quotient is the required annulus. Conversely cutting any such annulus supplies the equations. This works even when $\ell>p$, since the overlaps were taken before identifying repeated positions. It remains to solve the following equations, in which the list of arrows may traverse its cycle many times.

\begin{prop}\label{close}
On a directed cyclic list of arrows $b_0,\ldots,b_{p-1}$ in the finite graph and for given coefficients $a_i,c_i$ in the shared vertex groups, one can decide the solvability of
\begin{equation}\label{match}
             j_{b_i}(z_i)=a_i i_{b_{i+1}}(z_{i+1})c_i
                   \quad (i\bmod p),\qquad z_i\in E_{b_i}.
\end{equation}
\end{prop}

\begin{proof}
By Lemma~\ref{lem:counts}(c), dropping two nonnegative terms in the linear form of \eqref{ineq} gives
\[
       q_b^*(z)\le L_w^*(j_b z)-L_v^*(i_b z)+C_0.
\]
Let $v_i$ be the initial vertex of $b_i$, so its terminal vertex is $v_{i+1}$. Use \eqref{match} to replace the positive term $L_{v_{i+1}}^*(j_{b_i}z_i)$ by $L_{v_{i+1}}^*(i_{b_{i+1}}z_{i+1})$. The error is at most $C(1+|a_i|+|c_i|)$ by the end estimate of Section~\ref{sec:calculus}. The replacement cancels exactly the negative term at $i+1$, including the last-to-first join. Summing gives, for a computable $C_1$,
\begin{equation}\label{bound}
       \sum_i q_{b_i}^*(z_i)
               \le C_1\left(p+\sum_i(|a_i|+|c_i|)\right).
\end{equation}

\emph{Decomposing the unknowns.}
Put $N=1+p+\sum_i(|a_i|+|c_i|)$.

Extend spanning trees of the disjoint marks to a spanning tree of each core. In the resulting bases, a loop of outside count $q$ uses at most $q$ complementary letters and $q+1$ marked blocks. Indeed each visit to a mark contributes at most one block after deleting tree letters and reducing. By \eqref{bound} enumerate patterns for the reduced $z_i$ with at most $C_2 N$ complementary letters and maximal marked blocks in total, for a computable $C_2$. Each block has its own variable in one factor, occurring once at each incidence.

For instance in a basis split into two marked alphabets and a complementary alphabet, a possible pattern is $x\,e\,y\,x'$, where $e$ is a specified complementary letter, $x,x'$ belong to the first factor and $y$ to the second. Even if $x$ and $x'$ happen to have equal values they are separate unknowns. What is shared is the value of $x$ in the images of this word under its \emph{two} incidence maps. The sum of the block bounds is at most $\sum_i q_{b_i}^*(z_i)+p$. Thus the number of patterns is finite although the values of their blocks need not be bounded.

At an incidence $\iota$ the block $x$ in a factor $A$ maps to $d\alpha(x)d^{-1}$, where $\alpha:A\to B$ is an isomorphism of marked factors and $d$ is fixed for this incidence and mark. Choose an effective $C$ so that if $|x|>CN$, a central part of $\alpha(x)$ survives at both occurrences in a genuine reduced solution. Indeed, the bounded cancellation estimate in Lemma~\ref{lem:counts} applies at each cut of a reduced source word. Cutting on either side of $x$ therefore loses a bounded number of letters at each end of its tightened image. More explicitly let $B_0$ bound cancellation at a cut, let $b$ bound $|d|$, and let $L$ bound the Lipschitz constants of the inverse factor maps. Since $|x|\le L|\alpha(x)|$, the hypothesis gives $|\alpha(x)|>(2B_0+2b+1)N$. At most $2B_0+2b+N$ letters of $\alpha(x)$ are lost, including the exterior coefficients. Thus $C=L(2B_0+2b+1)$ suffices.

For every block branch into two cases. In the short case enumerate all words of length at most $CN$ in its factor and substitute the chosen value at both occurrences. In the long case leave the variable unspecified. After substitution tighten each intervening constant. If two consecutive remaining blocks have the same target factor $B$, the constant between them must be outside $B$. Indeed the bijection of marks makes their source factors equal, say $A$. In a genuine solution the intervening reduced source subword $u$ contains a letter outside $A$, by maximality of the blocks. If $d^{-1}\iota(u)d$ belonged to $B$, surjectivity of $\alpha:A\to B$ would give $a\in A$ with $\iota(a)=\iota(u)$. Injectivity would force $u=a$. Discard the branch if this test fails.

\topic{Matching syllables.}
A syllable in a free product is a maximal nonempty block from one factor. Regard the complementary free group as a further factor. Absorb into each remaining variable the maximal pieces of the neighboring constants in its target alphabet. Two absorptions never compete for a letter. For distinct target alphabets this follows from disjointness. For the same alphabet an intervening letter outside it separates the absorptions.

In a genuine long-block solution each resulting expression $u\alpha(x)v$ is nontrivial by the survival estimate. We now know both lists of syllable factors in every equation. Reject different lists or unequal facing constants. If $u\alpha(x)v$ faces a constant $w$, record the prescribed value $\alpha^{-1}(u^{-1}wv^{-1})$ for $x$. If it faces $u'\beta(y)v'$, write the equation as
\[
     y=\beta^{-1}(u'^{-1}u)\,(\beta^{-1}\alpha)(x)\,
                                \beta^{-1}(v v'^{-1}) .
\]
All words inside $\beta^{-1}$ lie in the common target factor. Thus each such equation determines either variable from the other by an isomorphism and two fixed multipliers.

Make a vertex for each remaining variable. Join two vertices for each pairing of their occurrences, and attach a prescribed value for a pairing with a constant. Each variable has two occurrences, so a component is a path with prescribed ends or a cycle. Include a single vertex with two prescriptions and a loop pairing a variable with itself.

The long-block condition was used to make sure that a genuine solution occurs among these branches. We can now drop it. Any solution of the paired equalities makes the original products equal term by term, even if the new values cause additional cancellation. Thus solving the new equations with unrestricted values introduces no false positive.

\emph{Closing the equations.}
Propagate the prescribed value along each path and check the other end. Around a cycle, propagation gives $x=u\gamma(x)v$ for an automorphism $\gamma$ of the initial free factor. Equivalently,
\[
                    x^{-1}u\gamma(x)=v^{-1}.
\]
This is the twisted conjugacy problem for a free group automorphism, decidable by \cite[Theorem 1.5]{BMMV05}. This decides every branch of the finite search.
\end{proof}

\subsection{Powers on the two sides of a stack of rings}\label{sec:ell}
Here we must construct (C3) simultaneously for a finite list, since the same diagram may admit large powers on both sides. Conjugate the nonidentity elliptic inputs into $H$. For conjugate powers take an annulus with the fewest rings. A radial cut through any consecutive stack of rings records a reduced window, and the ring labels give an element of its group. Conversely such an element builds the stack, by \eqref{eq:strip}. Its two exposed sides need only be conjugate in $H$ to the prescribed powers, since base annuli can be attached at either end.

\topic{Endpoint lists.}
For zero rings use the power graph of $H$. For each window type with nontrivial group and length from $1$ through $\ell$, choose a representative. Write $S$ for its group read on a specified exposed side. For each input $a$ list all double cosets $\gen a g S$ with $\gen a\cap gSg^{-1}\ne1$ by the algorithms in Section~\ref{sec:hyper}. If this intersection is generated by $a^d$, $d>0$, record
\begin{equation}\label{eq:entry}
                   a^{dk}\longleftrightarrow b^{ek},
             \qquad g^{-1}a^d g=b^e\ \text{ in } S,
             \qquad k\ne0 ,
\end{equation}
where $b$ generates a maximal cyclic subgroup of $S$. To compute $d$, express a generator of the intersection in $\gen a$ and take the absolute exponent. To compute $e$, write the other coordinate in the free group $S$ and take its maximal root there. If $g$ is replaced by $a^j g u$, $u\in S$, the other coordinate becomes
\[
                  u^{-1}g^{-1}a^{-j}a^da^jg u=u^{-1}b^e u .
\]
So we have lost only a conjugation \emph{inside} $S$. Conversely, if $g^{-1}a^m g\in S$ for $m\ne0$, this intersection is nontrivial and $d$ divides $m$. Taking $k=m/d$ in \eqref{eq:entry} accounts for that entry.

At every free group under consideration choose one generator for each conjugacy class of maximal cyclic subgroups, called a \emph{root class}. We use signed exponents relative to that choice. The normalizer property in Section~\ref{sec:free-alg} makes this unambiguous. For each window of length less than $\ell$ identify matching root classes in the two lists, using the \emph{same window group coordinates} at both ends. Adjust signs in \eqref{eq:entry} accordingly.

For example, let the two lists for the same window give $a^{2k}\leftrightarrow b^{3k}$ and $c^{5j}\leftrightarrow b^{-2j}$, with $b$ read in the common group. We can join the two entries exactly when $3k=-2j$. Thus $k=2r,j=-3r$ gives $a^{4r}\sim_L c^{-15r}$ for all $r\ne0$. In the graph it suffices to attach the two edges to the same vertex for $b$. Using two independent exponents without matching them would accept too many pairs.

\topic{Longer stacks.}
Take each ordered $\ell$-window type with nontrivial group as a vertex and each such $(\ell+1)$-window type as an arrow from prefix to suffix. Include both traversal directions and cyclic groups. Insert the entry lists at their vertices. Moving a window one ring at a time across the stack gives a walk using the two deletion maps and conjugacies in the window groups. Conversely each step gives a conjugacy in $L$, since it reads the same rings from the two cuts. Composing the conjugacies is valid even if the newly chosen radial paths do not match the old ones.

In more detail, a stack of $n\ge\ell$ rings gives $n-\ell+1$ successive windows. Each consecutive pair is the prefix and suffix of a stack of $\ell+1$ rings. Reading that stack gives one element $z$ in its group and two readings $i_b(z)$ and $j_b(z)$. They are the two labels to identify in the walk. When $n=\ell$ there is just one vertex, so we only need the two endpoint lists. For larger $n$ a finite graph of window types alone does not solve the problem, since any one vertex group may contain infinitely many conjugacy classes. We next reduce to finitely many classes of roots.

The noncyclic arrows are the directed cycles of Section~\ref{sec:certificate} and a second copy with the traversal orders reversed. On this copy use the negative functions. Each remaining arrow has cyclic group. We now compress the walk test to a finite power graph.

\topic{Lifts of roots.}

Fix an arrow and its inclusion $i:E\to F$ at the starting end. A \emph{lift} of a root class $a$ of $F$ is a conjugacy class of maximal cyclic subgroups of $E$ with a generator $z$ for which $i(z)$ is conjugate in $F$ to $a^r$, $r\ne0$. Choose $z$ so that $r>0$. The integer $r$ is its \emph{degree} at this end.

Fold $i(E)$ in a basis of $F$ and write $a$ as a cyclically reduced word. From each state of the core try to read this entire word once. This is a partial injection on states. Reading the inverse word undoes every successful reading. A state returns after a positive number of repetitions precisely when it lies in a cycle of this partial injection. A cycle of length $r$ gives a closed path reading $a^r$, and two starting states on the same cycle give conjugate readings in $E$. Include each cycle once.

The lifted circuit is root-free in $E$. A shorter period of that circuit would project to a period of the repeated word for $a$. Because $a$ is root-free, the shorter period would be an integral number of copies of $a$, contradicting the first return time $r$. Conversely a lift gives a circuit of this form after moving its starting point to match the first letter of $a$. Thus the calculation finds all lifts. Carry its generator $z$ through the other inclusion and write the resulting class as $b^s$ with $s$ signed relative to the chosen orientation of $b$. This contributes exactly
\begin{equation}\label{powers}
                       a^{rk}\longleftrightarrow b^{sk},
                   \qquad 0\ne k\in\Z .
\end{equation}
Here $r>0$ and $s$ is signed. Minimality at the second end follows from root-freeness in the arrow group. The correspondence on lifts is reversible.

For instance, if the two embeddings of a cyclic arrow group send its generator to $a^2$ and $b^{-3}$, then exactly the even powers of $a$ cross at this lift, with $a^{2k}$ passing to $b^{-3k}$. Knowing only the image root $b$ would discard this divisibility condition.

\topic{Which classes have to be remembered?}

The following finiteness argument comes from \cite[Lemma 4.2]{Gersten26}. At a noncyclic incidence only finitely many root classes have multiple lifts or lift degree greater than one. Indeed the group of a longer window intersects its distinct conjugates by the shorter window group in at most a cyclic group. To see this, read the windows positively and apply (W1) to the two extensions based at the same retained corridor. Changing its label by an element of the shorter group gives the same based extension exactly when that element lies in the longer group, by uniqueness in \eqref{eq:strip}. In the product of the incidence core with itself discard the diagonal, where both coordinates agree. A component off the diagonal compares two different readings in the core, hence corresponds to an intersection $J\cap gJg^{-1}$ with $g\notin J$ for the incidence image $J$. By the preceding observation every such component containing a circuit has cyclic fundamental group. Two different lifts, or two phases of a higher-degree lift, give a circuit in this product by reading a common multiple of their periods. Taking roots of the projected circuits therefore finds every exception. This gives a computable finite list containing all exceptions.

Distinguish the following finite collection of root classes at the vertices.
\begin{enumerate}
\item Include all entry classes, the generators at cyclic vertices and the roots of the images of all cyclic arrows.
\item Include the exceptional lists at the noncyclic incidences on both sides.
\end{enumerate}
Take one vertex of the power graph per distinguished class. A cyclic arrow gives a relation of form \eqref{powers} between the corresponding groups, by simply reading its two exponents. We explain how to add finitely many more such relations capturing the noncyclic arrows.

\topic{Removing reversals.}
Cut a witnessing walk whenever it reaches a distinguished class. A cyclic arrow is already a whole piece because both of its ends are distinguished. Now take a piece consisting of noncyclic arrows. At an interior vertex the class is undistinguished. If the next step retraces the last arrow, there is only one lift at that incidence and the inverse transfer therefore restores exactly the signed power before the two steps. Delete both. A piece reduced to length zero needs no new relation.

The remaining arrows lie on the disjoint cycles of Section~\ref{sec:certificate}. At a vertex the only way to change direction is to retrace the preceding arrow, so this piece follows a single cycle in one direction. Each interior passage has degree one on both incidences at that vertex. The degrees at the two distinguished endpoints may be larger.

\topic{Pieces that pass through a mark.}
Call a root class \emph{marked} if it is conjugate into the subgroup of a mark. In a basis adapted to the marks, cyclically reduce its word and check whether all letters are in the same marked alphabet. This also proves uniqueness of that mark and shows that root extraction and conjugacy within it agree with the ambient free group tests.

At a marked class both neighboring noncyclic arrows have a lift through the matched marked factor. These are isomorphisms on factors, so this lift has degree one at both ends. At an undistinguished marked class it is the only lift. Thus, if even one interior class is marked, both adjacent steps use these isomorphisms and the neighboring classes are marked too. Repeating up to the endpoints shows that the entire piece consists of such transfers.

Follow the marked factors themselves. Because the matching on each arrow is a bijection they form finite cycles. Fix a direction, a distinguished starting root $a$ and a distinguished target root $b$ on the same factor cycle. Transport $a$ to the first occurrence of the target factor, obtaining $a'$. One further circuit gives an automorphism $\gamma$ of that factor. The possible arrival classes are exactly the conjugacy classes of $\gamma^n(a')$, $n\ge0$. Changes of the conjugating paths only change representatives. Use \cite[Lemma 4.1]{Log25} to test whether such an iterate is conjugate to $b$ or to $b^{-1}$. Insert $(1,1)$ or $(1,-1)$ respectively on success. Repeat in the reverse direction. A successful transfer is valid even if it passes other distinguished classes.

\topic{Pieces with no marked interior class.}
Fix the direction and the first lift out of the distinguished class $a$, of degree $r$. The starting exponent must be $rk$ for some nonzero $k$. We can search with $k=1$. To see why, suppose the first step ends at an interior class. The output degree there is one, so the actual exponent is $\pm k$. The next input degree is one as well. By induction the magnitude of every interior exponent stays $|k|$, and the last step gives $sk$ where $|s|$ is a lift degree of the target $b$ at its final incidence. Dividing all exponents by $k$ therefore leaves a valid walk with the same classes. A piece of just one arrow has the same property by \eqref{powers}.

For the normalized walk, let $c_i$ be the actual signed power at vertex $v_i$, $0\le i\le h$. Thus $c_0=a^r$ and $c_h=b^s$. Apply \eqref{ineq} to each passage, using the negative functions in the reverse direction. Inversion invariance lets us choose the root orientations freely. Every interior circuit crosses at least one outside edge. Dropping all but one outside count per interior vertex gives
\[
    h-1\ \le\ \sum_{i=1}^{h-1} q_{v_i}([c_i])
      \ \le\ \sum_{i=1}^{h}
          \bigl(L_{v_i}([c_i])-L_{v_{i-1}}([c_{i-1}])\bigr)
      = L_{v_h}([b^s])-L_{v_0}([a^r]).
\]
Thus the number of interior vertices is bounded by
\[
                         |L_{\rm start}([a^r])|
                       + |L_{\rm end}([b^s])| .
\]
This is a bound available \emph{before} we know any interior class. Indeed $a,b$ run through finite lists, and $r,|s|$ come from the finite lift calculations at those endpoints. We may take the maximum over these choices and both signs.

For each choice start with $a^r$, enumerate the possible lifts for at most one more step than the bound, and stop a branch at a distinguished class or a failed lift. Record every successful passage to $b^s$ by an edge $(r,s)$. Finite branching and the step bound give termination. Every edge records a genuine conjugacy, hence all of its multiples are valid. The preceding decomposition recovers every walk by concatenating these edges, the marked transfers and the cyclic arrows.

\begin{proof}[Conclusion of Theorem~\ref{th:depth-leaves}]
For the elliptic inputs start with the graph for conjugacy in $H$. Attach the entry edges, the short-stack identifications and the finite graph just constructed. A walk beginning and ending at designated inputs is sound because each piece between attachments realizes a conjugacy. For completeness take a minimal stack. Zero rings use the base graph, fewer than $\ell$ use the direct endpoint comparison, and at least $\ell$ give the walk analyzed above.

For clarity, the computations occur in the following order. Normal form decides the word problem and gives orders. We have just constructed (C3) on elliptic inputs without assuming conjugacy in $L$. Test their ordinary conjugacy at exponents $(1,1)$ by Lemma~\ref{powergraph}. The joining-corridor calculation gives ordinary conjugacy on translating inputs. A mixed pair cannot be conjugate even after nonzero powering because of $\tau$. Only now do we apply Proposition~\ref{prop:power-equations}, which assumes ordinary conjugacy, to obtain (C2) and (C3) on the remaining inputs. Take the disjoint union of the elliptic and translating graphs for a mixed list.
\end{proof}

\section{One Magnus step}\label{sec:up}
Now take a Magnus splitting \eqref{hnn} with base $D$ in place of $H$ and denote the extension by $T$. We make no hyperbolicity assumption on $D$. At a principal turn a whole noncyclic group of labels may pass from one corridor to the next. To account for it, put $S=A\cap B$ and form the auxiliary HNN extension
\[
       K_0=\gen{P,s\mid s\,\beta^{-1}(z)s^{-1}=\alpha^{-1}(z)
                                          \ (z\in S)}.
\]
The element $z\in S$ has two coordinates in $P$, one on each side of a ring. The new stable letter $s$ passes between these coordinates. This is the partial isomorphism used in \cite[\S3]{Gersten26}. There is a homomorphism $\Phi:K_0\to T$ sending $p$ to $\beta(p)$ and $s$ to $t$. Indeed the left side of the defining relation maps to $tzt^{-1}$, and $z=\alpha(\alpha^{-1}(z))$ shows this equals $\beta(\alpha^{-1}(z))$, the image of the right side. We will explicitly construct a conjugacy in $K_0$ when it is needed. There is no assumption that $\Phi$ is injective or that it reflects conjugacy.

For example, take $D=\gen{a,b,c\mid a^2=b^3}$, $A=\gen{a,c}$ and $B=\gen{b,c}$. The cyclic amalgam $\gen a*_{\gen{a^2}=\gen{b^3}}\gen b$ has $\gen a\cap\gen b=\gen{a^2}$. Taking its free product with $\gen c$ and comparing reduced syllables gives $S=\gen{a^2,c}=\gen{b^3,c}$. Both images of $S$ are proper subgroups of rank two in a free group of rank two. Neither can be a free factor. This explains why we need the generality of Theorem~\ref{th:depth-leaves}.

\begin{prop}[One Magnus step]\label{prop:base-comparison}
Suppose the torsion-free one-relator base $D$ has $\Cdata(D)$ and $\Mdata(D)$. Then one can compute $\Cdata(T)$. For this assertion the Magnus comparisons are needed only for the two incidences in both orders and for the two self-pairs.
\end{prop}
\begin{proof}
Compute $S$ in both coordinates by (M1). In a presentation rose the two Magnus subgraphs have connected intersection, so \cite[Lemma 2.10]{LinHier} gives strong inertia of $S$ in both of them. Theorem~\ref{th:depth-leaves} gives $\Cdata(K_0)$ regardless of the rank of $S$. If $P$ is trivial then $K_0=\gen s$ and every window group is trivial.

\emph{Corridors joining the boundaries.}
Use (M1) for cyclic reduction and test the cyclic alignments. If either boundary has a nonprincipal turn, its group is at most cyclic by Collins's intersection theorem \cite[Theorem 2.8]{LinHier}. Proposition~\ref{prop:depth-tests} then closes the strip.

If all turns are principal, reducedness rules out reversals. Invert both words if necessary. Between two positive stable letters the coefficient $g_i$ lies in $AB$. Use (M1) to write $g_i=\alpha(p_i)\beta(q_i)$. The local slide is
\[
        t\,\alpha(p_i)\beta(q_i)\,t
                 =\beta(p_i)t\,\beta(q_i)t .
\]
Do this at every coefficient, including the seam. The $\beta(q_i)$ remaining before the next $t$ combines with the $\beta(p_{i+1})$ slid back over that $t$. For example the coefficient immediately before this next $t$ is now $\beta(q_i p_{i+1})$. Number the new coefficients in cyclic order, calling their preimages $u_i$ on one boundary and $v_i$ on the other. The boundary words now have the forms
\[
                 \prod_i\bigl(\beta(u_i)t\bigr),\qquad \prod_i\bigl(\beta(v_i)t\bigr) .
\]
We claim that their conjugacy is equivalent to that of $\prod_i(u_i s)$ and $\prod_i(v_i s)$ in $K_0$. Indeed, read a joining annulus at its alignment. The rectangle between corridors $i-1$ and $i$ says
\[
              \alpha(x_{i-1})\beta(u_i)=\beta(v_i)\beta(x_i).
\]
It follows that $\alpha(x_{i-1})=\beta(v_i x_i u_i^{-1})$ lies in both $A$ and $B$. Define $h_i=v_i x_i u_i^{-1}$, so $\alpha(x_{i-1})=\beta(h_i)$. The two sides of corridor $i$ now give
\[
             x_i=v_i^{-1}h_i u_i,\qquad
             \alpha(x_i)=\beta(h_{i+1})\in S .
\]
Use the relation of $K_0$ at $z=\alpha(x_i)=\beta(h_{i+1})$. It reads $s h_{i+1}s^{-1}=x_i$, so $h_i u_i s=v_i s h_{i+1}$. Multiplying around the period gives
\[
                 h_0\prod_i(u_i s)=\left(\prod_i(v_i s)\right)h_0 .
\]
This proves necessity at the chosen rotations. Conversely a conjugacy in $K_0$ maps under $\Phi$ to one between the corresponding boundary words. This argument includes the case of a single corridor.

\emph{Concentric rings for all input powers.} Move a given finite tuple of nonidentity elliptic inputs into $D$. At each incidence $C$ form a list $\mathcal L_C$ by taking the words in (M2) for $(C,E)$, $E=A,B$, and the additional representatives of Lemma~\ref{lem:allpowers} for each input. Form two power graphs.
\begin{enumerate}[label=(\roman*)]
\item In $D$ designate the inputs and every listed word, remembering its incidence.
\item In $K_0$ designate the corresponding preimages in $P$.
\end{enumerate}
For each listed occurrence $z\in C$ join the two designated vertices by an edge $(1,1)$. If $C=B$ the second vertex represents $\beta^{-1}(z)$ and its image under $\Phi$ is $z$ itself. If $C=A$, its image is $\beta(\alpha^{-1}(z))=tzt^{-1}$. In either case equal powers at the two vertices are conjugate in $T$. Retain repeated occurrences separately if convenient. Only designated vertices of the two graphs are joined, since auxiliary vertices need not represent elements of the input groups.

Every walk between designated vertices realizes a conjugacy in $T$, by inclusion of the base, by $\Phi$, and by the single ring identifying $\alpha(p)$ with $\beta(p)$. Conversely take a minimal stack for a conjugacy of powers. A ring keeps its $P$-label. In a base annulus between rings let the two labels be $x\in C$ and $y\in E$, so that the radial path $g$ satisfies $xg=gy$. If $g=ce$ with $c\in C$, $e\in E$, slide the cut along the two sides to read
\[
                       c^{-1}xc=eye^{-1}\in C\cap E.
\]
For opposite incidences the two preimages of this element in $P$ are conjugate by $s^{\pm1}$ in $K_0$. At the same incidence the conjugacy is internal to $P$. Thus each uninterrupted stack with principal comparisons is accounted for in $K_0$.

At a remaining base annulus $g\notin CE$. We have
\[
            x\in C\cap gEg^{-1},\qquad y\in E\cap g^{-1}Cg.
\]
Apply (M2) to $(C,E)$ and $(E,C)$, respectively. This writes $x$ and $y$, up to conjugations internal to their incidences, as powers of listed words. The internal conjugations can be included in the adjacent $K_0$ comparisons, and the two powers are conjugate in $D$. Cut here and use the graph for $D$ between the listed powers. At either boundary a conjugate of a power of an original input lies in the first or last incidence. Lemma~\ref{lem:allpowers} places it, up to internal conjugacy, on the corresponding list even if no conjugate of the unpowered input enters that incidence. Thus every minimal stack is represented. When there are no rings the base graph alone suffices.

Test ordinary elliptic conjugacy at exponents one. Mixed pairs cannot be conjugate. Proposition~\ref{prop:power-equations} now supplies the cyclic equations and the power graph on translating elements. Orders and word equality follow by normal form.
\end{proof}
\begin{cor}[Hyperbolic Magnus bases]\label{cor:hypbase}
For a torsion-free word-hyperbolic one-relator base $D$, both $\Cdata(D)$ and $\Mdata(D)$ are uniformly computable. Consequently $\Cdata(T)$ is uniformly computable for every Magnus splitting over such a base.
\end{cor}
\begin{proof}
Lemma~\ref{lem:hyp} gives $\Cdata(D)$. The Magnus subgroups are quasiconvex by \cite[Theorem 4.8]{LinPEG}. Compute quasiconvexity constants as in Section~\ref{sec:hyper}. For (M1) solve $ag=g'b$ with $a\in A$, $b\in B$ by constrained equations. For a self-comparison compute generators of $A\cap gBg^{-1}$ by the quasiconvex subgroup algorithms \cite[\S6]{KMWqc}. Express them in $A$ and their conjugates by $g^{-1}$ in $B$ by enumeration. Fold in the first free basis and carry the changes of generators to the second.

For (M2) let $k$ bound both quasiconvexity constants. Every double coset with infinite intersection has a representative of length at most $2(k+2\delta)$ \cite[Propositions 6.7 and 6.9]{KMWqc}. Torsion-freeness makes this sufficient for every nontrivial intersection. Discard representatives in $AB$ by (M1). For each remaining nontrivial intersection take a generator, using Collins's theorem \cite[Theorem 2.8]{LinHier}. Replacing $g$ by $agb$ conjugates the intersection by $a\in A$. For (M3) solve $hxh^{-1}=a$ with $a\in A$ by constrained equations and find a witness by enumeration on success. Proposition~\ref{prop:base-comparison} now applies.
\end{proof}
\topic{What remains to iterate.}
Proposition~\ref{prop:base-comparison} concludes with cyclic data only. To use it again we need the subgroup algorithms for a new relator and for arbitrary subsets of its alphabet. We establish these by a separate comparison, which can use the cyclic data just obtained.

\section{Choosing the recursive presentation}\label{sec:magnus-reduction}
We prove Theorem~\ref{th:all-comparisons} in this section and the next. In particular, we must recover (M1)--(M3) in the original alphabet, even when the most useful splitting comes from a different basis.

\subsection{A rank-two subgroup of the ambient free group}\label{sec:all-comparisons}
Fix $D=\gen{\Sigma\mid w}$ as in Theorem~\ref{th:all-comparisons}. The torsion theorem of Karrass, Magnus and Solitar \cite[Theorem 1]{KMS} makes $D$ torsion-free. An element of a free group is \emph{primitive} if it belongs to some free basis. This depends on the ambient group. At this stage we are working in the free group \emph{before} imposing $w=1$. Call a subgroup $K\le F(\Sigma)$ a \emph{witness} if it has rank two, contains $w$, and $w$ is not primitive in $K$.

\begin{prop}[Louder--Wilton]\label{prop:marked-core}
The witnesses form a finite computable list. If the list is empty, every two-generator subgroup of $D$ is free. Otherwise there is a unique maximal witness $K$. The natural map
\[
                J=K/\langle\!\langle w\rangle\!\rangle_K\ \longrightarrow\ D
\]
is injective and every nonfree two-generator subgroup of $D$ is conjugate into its image. The denominator denotes the normal closure in $K$.
\end{prop}
\begin{proof}
An inclusion $L\le K$ of free groups is \emph{algebraic} if no proper free factor of $K$ contains $L$. For a witness $K$, any proper free factor containing $w$ would have rank one. Write it as $\gen t$. If $w=t^d$, then $|d|=1$ since $w$ is nontrivial and has no proper root in $F(\Sigma)$. But then $w$ would be primitive in $K$. Thus $\gen w\le K$ is algebraic. List the algebraic extensions \cite[Proposition 3.9]{MVWfree}, retain those of rank two, and test primitivity in each of their own bases by Whitehead's algorithm \cite[II.5]{lyndon2001combinatorial}. Inclusion between entries is tested by reading generators in folded graphs.

If $w$ is primitive in $F(\Sigma)$ then $D$ is free. The free factor $\gen w$ is also a free factor of every subgroup containing it, by Kurosh's subgroup theorem \cite[I, \S5.5]{trees}, so there are no witnesses. Otherwise the least rank of a subgroup containing $w$ nonprimitively is its \emph{primitivity rank}. The same calculation with $t^d$ shows that this rank is at least two.

When the rank is two, the maximal witnesses are exactly the $w$-subgroups of \cite{LWneg}. Indeed a rank-two overgroup $K'$ of a witness $K$ is itself a witness: were $w$ primitive in $K'$, the free factor $\gen w$ of $K'$ would again be a free factor of $K$ by Kurosh's subgroup theorem, making $w$ primitive in $K$. A proper overgroup of $K$ has rank at least two, so every proper overgroup of a maximal witness has rank greater than two. This is the remaining condition in the definition of a $w$-subgroup. Uniqueness and injectivity follow from \cite[Proposition 6.19 and Theorem 6.17]{LWneg}. Now apply \cite[Lemma 6.16]{LWneg} to the inclusion of a subgroup generated by two elements. A factorization of that inclusion through a free group embeds the subgroup in the free group, so the subgroup is free. For a nonfree subgroup the remaining alternative requires primitivity rank two and places the subgroup in a conjugate of the image of $J$.
\end{proof}

\topic{Existence of the list in (M2).}
Let $A,B$ be Magnus subgroups. When the primitivity rank is two, \cite[Theorem 4.1]{KMRelative} already implies existence of a covering list. Indeed $D$ is hyperbolic relative to $J$, and $A,B$ are relatively quasiconvex. Only finitely many $AgB$ give intersections containing a loxodromic element \cite[Lemma 27.3]{KMRelative}. Outside $AB$ take a generator for each such intersection by Collins's theorem. Changing representatives only conjugates it in $A$. Every remaining nonidentity element to be covered is parabolic, so it lies in some $A\cap hJh^{-1}$. These intersections are cyclic or trivial and have finitely many $A$-conjugacy classes by \cite[Theorem 4.1 and \S4.1]{KMRelative}. Their generators complete the list. Section~\ref{sec:recover} supplies a uniform algorithm to produce a covering list.

\subsection{The support of the relator}
We keep an auxiliary finite connected graph $\Gamma$ in which $w$ reads a closed immersed path using every edge. Distinct geometric edges have distinct names in $\Sigma$, and we choose their orientations accordingly. Start with the rose on the letters occurring in $w$, keeping any unused generators in the presentation. The induction parameter is
\[
                       \kappa(w,\Gamma)=|w|-|V\Gamma|\ge0 .
\]
Here $V\Gamma$ is the vertex set. Record the vertex immediately before each of the $|w|$ letters of the cyclic word. Every vertex occurs at least once in this record, which proves the inequality. This is the nonpower case of the first coordinate of \cite[\S4.3]{LinHier}. Compare also the support calculation in \cite[Lemma 8.3, Case 1]{Gersten26}. A \emph{character} here is a homomorphism to $\Z$. We choose it on the support itself and adjoin a free generator so that the lift can be written in the original letter coordinates.

\topic{The free case.}
If $w$ is primitive, take a basis beginning with $w$ and delete $w$ in the quotient. Express the generators of each original Magnus subgroup in the resulting free basis of $D$. Section~\ref{sec:free-alg} gives $\Cdata(D)$. For (M1) observe that
\[
       ag=g'b\quad\Longleftrightarrow\quad
       a\in A\cap g'Bg^{-1},\qquad b=(g')^{-1}ag .
\]
Here $g'Bg^{-1}=g'g^{-1}(gBg^{-1})$ is a left coset. The coset test gives one solution if there is one. When $g'=g$ the intersection is a subgroup and the product graph gives its basis.

For (M2) take the components with circuits in the product of the two unbased cores. Discard the component for $AB$, if present, by the test just given. For each remaining component retain a generator of its cyclic intersection in the first coordinate. Replacing the representative $g$ by $agb$, with $a\in A$ and $b\in B$, conjugates the intersection by $a$. This is exactly the freedom allowed in (M2). For (M3) cyclically reduce the given word and try to read it around a circuit starting at each vertex of the core of $A$. A path from the basepoint to a successful starting vertex and its reverse turn that circuit into a based representative. Conversely cyclic reduction of a based loop removes its initial and terminal tails and leaves such a circuit, up to a change of starting vertex. The identity is handled separately.
\topic{The case without a witness.}
If $w$ is nonprimitive and there is no witness, its primitivity rank is greater than two. The presentation complex has negative immersions by \cite[Theorem 1.3]{LWneg}, so $D$ is hyperbolic by \cite[Theorem 7.2]{LinHier}. Corollary~\ref{cor:hypbase} gives both sets of algorithms. From now on $w$ is nonprimitive and the maximal witness $K$ exists.
\topic{Why the support matters.}
Base $\Gamma$ at the initial point of $w$. Choose a spanning tree and write $t_v$ for the label of its path to $v$. Each nontree edge $x\colon u\to v$ gives the basis loop $t_u x t_v^{-1}$ of $\pi_1\Gamma$. The replacement $x\mapsto t_u x t_v^{-1}$ is invertible on $F(\Sigma)$, since it fixes all tree letters and unused letters. Thus $\pi_1\Gamma$ is a free factor. In rank one, $w$ must generate this factor, hence is primitive. In particular $\kappa=0$ is already settled. Indeed, in that case the recorded vertices are all distinct and the path is a circle using the entire graph.

The intersection $K\cap\pi_1\Gamma$ is a free factor of $K$ by Kurosh's subgroup theorem and contains $w$, so it equals $K$ by algebraicity. Thus $K\le\pi_1\Gamma$. In rank two $\pi_1\Gamma$ itself is a witness, so $K=\pi_1\Gamma$.

\subsection{A lift with more vertices}\label{sec:lift}
Choose a character $\chi$ of $F(\Sigma)$ nonzero on $\pi_1\Gamma$ and killing $w$. If $K$ is not a free factor of $F(\Sigma)$, require also $\chi(K)=0$. To find $\chi$, introduce one integer unknown for each basis loop of the support. The value of $\chi$ on a word is the dot product of its exponent sums with these unknowns. In the latter case $\pi_1\Gamma$ has rank at least three and the extra requirement gives at most two independent equations, already implying $\chi(w)=0$. In the free factor case its rank is at least two and one equation suffices. In each case choose a nonzero rational solution, clear denominators and extend by zero on the complementary basis of tree and unused letters. Free factor recognition is effective \cite[proof of Proposition 3.9]{MVWfree}, and a complementary basis can be found by enumeration.

Adjoin a free generator $s$ and extend $\chi$ to a height $\eta$ with $\eta(s)=1$. Put $b_x=xs^{-\chi(x)}$ and use the indexed letters
\[
                         x_i=s^i b_xs^{-i}
                \qquad (x\in\Sigma,\ i\in\Z).
\]
Start at height $0$. If the prefix already read has height $h$, move its trailing $s^h$ past the next letter using
\[
 s^h x=x_h s^{h+\chi(x)},\qquad
 s^h x^{-1}=x_{h-\chi(x)}^{-1}s^{h-\chi(x)} .
\]
For instance, when $\chi(x)=2$ the subword $x^{-1}$ read from height $5$ ends at height $3$ and contributes $x_3^{-1}$. Thus the index is the height at the initial vertex of the \emph{positively oriented} edge, irrespective of traversal direction. The trailing power after the last letter is $s^{\chi(w)}=1$. Denote the word in indexed letters that remains by $\widehat w$. For each $x$ use every integer in the interval $[m_x,M_x]$ between its extreme indices, or just $0$ for an unused letter. Call $M_x-m_x$ its width. With $H$ presented by these indexed letters and $\widehat w$, we have
\begin{equation}\label{eq:lift}
     D^+=D*\gen{s}=
     \gen{H,s\mid s x_i s^{-1}=x_{i+1}\quad(m_x\le i<M_x)} .
\end{equation}
To see the equality, first send $x_i$ to $s^ixs^{-i-\chi(x)}$ and fix $s$. The two identities above show that $\widehat w$ maps to $w$. In the other direction send
\[
             x\longmapsto s^{-m_x}x_{m_x}s^{m_x+\chi(x)} .
\]
The shift relations make the same formula valid with $m_x$ replaced by any $i$ in the interval. Hence $w$ maps to $\widehat w$ and the maps are inverse on every generator. This also explains why the interval need not contain zero. This is Magnus rewriting \cite[IV.5]{lyndon2001combinatorial}. Here $s$ is a new free generator, independent of the auxiliary presentation in Section~\ref{sec:up}.

In the cyclic cover of $\Gamma$ for the restriction of $\chi$, lift the closed path from height zero and let $\widehat\Gamma$ be its support. A vertex of the lift is a pair $(v,h)$. A positive edge $x\colon u\to v$ goes from $(u,h)$ to $(v,h+\chi(x))$ and reads $x_h$. Each oriented edge has at most one lift at a given initial height, so the indexed names are distinct on distinct geometric edges. The lift projects onto $\Gamma$. If it contained just one height over each vertex then $\chi(x)$ on every edge would be a difference of the two vertex heights, so summing along any closed path would give zero by telescoping. This contradicts the choice of $\chi$. Hence
\[
       |V\widehat\Gamma|>|V\Gamma|,\qquad
       |\widehat w|=|w|,\qquad
       \kappa(\widehat w,\widehat\Gamma)<\kappa(w,\Gamma).
\]
Forgetting the indices sends $\widehat w$ letter by letter to $w$. A cancellation in the cyclic lift would therefore give a cancellation in $w$. The same map of free groups would send any equation $\widehat w=z^d$ with $|d|>1$ to a proper power expression for the nontrivial word $w$. Thus the smaller instance satisfies both hypotheses of the induction.

\subsection{The order of the computations}
Apply the induction hypothesis to $(H,\widehat\Gamma)$. When all widths are zero, $H$ is $D$ with letters renamed, so both assertions follow immediately. The progress in this case is the increase in the number of support vertices.

If some width is positive, the two incidences in \eqref{eq:lift} omit the upper and the lower extremes, respectively, of each interval. More explicitly the domain has basis all $x_i$ with $m_x\le i<M_x$, and the image has basis all $x_i$ with $m_x<i\le M_x$. For a letter of positive width both extremes actually occur in $\widehat w$, so each subgroup omits an occurring letter. The Freiheitssatz makes them free and \eqref{eq:lift} a Magnus splitting, with the shift identifying the two bases.

Thus we have the implications
\[
     \Cdata(H),\Mdata(H)
       \ \overset{\text{Proposition~\ref{prop:base-comparison}}}{\Longrightarrow}\
     \Cdata(D^+)
       \ \overset{s\mapsto1}{\Longrightarrow}\
     \Cdata(D).
\]
In the retraction we fix the original letters $x$. In indexed coordinates this sends $x_i$ to $x$. Conjugators project and equations restrict as in Section~\ref{sec:cyclicdata}. In particular the power tests in $D^+$ are already available. No comparison of Magnus subgroups of $D$ has entered this step.

\section{Recovering the subgroup algorithms}\label{sec:recover}
It remains to compute $\Mdata(D)$ when some width is positive. If $K$ is a free factor, we work with an ordinary free product. Otherwise the chosen height controls the comparisons in the lifted presentation.

\subsection{Rectangles with restricted sides}\label{sec:rectangles}
For (M1) we prescribe the bottom and top words $g,g'$ and seek two paths $a,b$ down the sides such that
\begin{equation}\label{eq:bigrect}
                         a g=g'b .
\end{equation}
The path labels on the left and right must lie in specified subgroups. In one application they use restricted HNN presentations and in the other they run in finite labelled graphs. We give the common argument first.

We use two labelled graphs, one for each side. In each graph every vertex has a subgroup of the base group, called its \emph{local group}. A path may insert a member of the local group at any visit to a vertex. Each oriented edge reads one stable letter with specified base coefficients on either side, and the reverse edge reads the inverse. We allow several stable letters, including free letters whose two incidences are trivial. We require that every path can be replaced, without changing endpoints or group element, by a path whose displayed word is reduced in the ambient group. The loops at a chosen vertex read the subgroup in question. Write $(v,g,w)$ for a horizontal path with left and right endpoints $v,w$ in the two graphs. In \eqref{eq:bigrect} the side paths run from the endpoints of $g'$ down to those of $g$. Initially both pairs are the chosen vertices. A horizontal path with its endpoints is called a \emph{row}. We always reduce its word before measuring its stable-letter length.

\begin{lemma}[Removing end corridors]\label{lem:shorten}
Shorten a reduced row whenever a permitted side path with one stable letter cancels its first or last stable letter. Continue until neither end can be shortened, recording the two side paths and new endpoints. For two resulting rows the following rules hold.
\begin{enumerate}
\item If one has positive stable-letter length and the two can be joined, their lengths agree and both joining paths have labels in their local groups.
\item For two rows in the base, each pair of joining labels can be realized by a rectangle split into base rectangles and single corridors between the two sides.
\end{enumerate}
\end{lemma}
\begin{proof}
Shortening terminates and can be reversed by attaching the same rectangles in reverse order. If $g$ has positive length and neither end can be shortened, write $g'=a g b^{-1}$ with reduced side paths. A pinch at the left join would remove the first stable letter of $g$ using just the last edge of $a$ and its adjacent coefficient. A pinch at the right join would do the same at the other end. Thus, if $\ell$ counts stable letters,
\[
 \ell(g')=\ell(a)+\ell(g)+\ell(b).
\]
In particular $g'$ also has positive length. If $g'$ is also shortened, use $g=a^{-1}g'b$ to obtain the opposite equality. Adding the two equalities gives $\ell(a)=\ell(b)=0$. A reduced side with no edge stays at one vertex and its label lies in that vertex's local group.

If $g,g'$ are in the base, replace both side paths by ambient-reduced paths with the same endpoints representing the same group elements. Remove rings bounding discs as in Section~\ref{sec:annuli}. A returning corridor on either reduced vertical side would give an innermost pinch. All corridors therefore join the two sides. Cutting along them gives the second assertion, including the case of no corridors.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,smalllabel]
\begin{scope}[shift={(-3.35,0)}]
\draw[rim] (-2,0) rectangle (2,2.18);
\foreach \x in {-1.42,-.28,1.18}{\path[band] (\x,0) rectangle (\x+.25,2.18);}
\draw[->,rim] (-2,1.7)--(-2,.73);
\draw[->,rim] (2,1.7)--(2,.73);
\node[left] at (-2,1.09){$a$};
\node[right] at (2,1.09){$b$};
\node[above] at (0,2.18){$g'$};
\node[below] at (0,0){$g$};
\node[smalllabel] at (0,-.78){Positive length after shortening};
\end{scope}
\begin{scope}[shift={(3.35,0)}]
\draw[rim] (-2,0) rectangle (2,2.18);
\foreach \y in {.28,1.02,1.78}{\path[band] (-2,\y) rectangle (2,\y+.2);}
\draw[->,rim] (-2,1.7)--(-2,.73);
\draw[->,rim] (2,1.7)--(2,.73);
\draw[cutline] (-2,.74)--(2,.74);
\node[left] at (-2,1.09){$a$};
\node[right] at (2,1.09){$b$};
\node[above] at (0,2.18){$g'$};
\node[below] at (0,0){$g$};
\node[smalllabel] at (0,-.78){Both rows in the base};
\end{scope}
\end{tikzpicture}
\caption{The two possibilities for a shortened rectangle. Cutting horizontally on the right records a sequence of rows.}\label{fig:rows}
\end{figure}

\topic{The graph of rows.}
At fixed endpoints identify base rows joined by a base rectangle, that is, $c g=g'd$ with $c,d$ in the local groups. These classes are the vertices of a graph. Each allowed single corridor gives an edge, with a choice of side labels, as in the right-hand picture of Figure~\ref{fig:rows}. We will specify representatives explicitly. By Lemma~\ref{lem:shorten}, joining base rows is equivalent to connectivity. This is the counterpart for rectangles of the product of folded graphs \cite{Stallings,KMfold}.

For intersections take $g'=g$ at the initial vertices. The pairs of side labels form a group, projecting isomorphically to the required intersection on the left. More precisely, if the recorded shortening gives $g_0=a_0 g b_0^{-1}$, then
\[
 xg=gy\quad\Longleftrightarrow\quad
 (a_0xa_0^{-1})g_0=g_0(b_0yb_0^{-1}).
\]
Thus we can work at the shortened row and conjugate back at the end.

\topic{Reading the generators of the intersection.} For each base row representative keep the group of its base rectangles to itself. Choose one rectangle for every oriented edge between representatives and its inverse for the reverse edge. In both constructions below the edge data are chosen so that all other fillings of that edge are obtained by attaching base rectangles at the ends. To see how the labels compose, stack $ag=g'b$ below $a'g'=g''b'$. The outside rectangle reads $(a'a)g=g''(b'b)$. In particular loops multiply coordinate by coordinate. It follows that all loops are generated by the local groups of rectangles and the loops given by the edges outside a spanning tree, carried back to the starting row along the tree. Indeed, cut at every corridor and insert the chosen paths to the starting row and their inverses between consecutive pieces. This generation argument uses only finite walks, even in an infinite graph.

For example, if a tree path from the starting row to a row $h$ has side labels $(u,v)$ and $ch=hd$, the loop obtained by going out, using this rectangle, and coming back reads $(ucu^{-1},vdv^{-1})$. Taking a nontree edge out and returning along tree paths is the same calculation with two different endpoint paths.
\subsection{When the witness is a free factor}\label{th:free-mark}
Suppose $K$ is a free factor. Write $D=J*F_f$, where $F_f$ is free of rank $f=|\Sigma|-2$. Killing the free letters of $F_f$ is a retraction onto $J$, so we already have $\Cdata(J)$. We must still deal with the original Magnus subgroups. Their generators can alternate many times between the two free factors.

\topic{The local groups are cyclic or trivial.}
The primitivity rank of $w$ in $F(\Sigma)$ is two, and $J$ is its $w$-subgroup by Proposition~\ref{prop:marked-core}. Apply Kharlampovich and Miasnikov \cite[Theorem 4.1]{KMRelative} to the rose on $\Sigma$ with the immersed circuit labelled by $w$. For every Magnus subgroup $A$ of this presentation and every $r\in D$, the group $A\cap rJr^{-1}$ is cyclic or trivial. Conjugating by $r^{-1}$ gives exactly the assertion needed for the local group $r^{-1}Ar\cap J$.
\topic{A finite graph for a subgroup.}
Use the free basis of $F_f$ as stable letters with trivial incidences. For a Magnus subgroup $A$ take a finite connected based graph as above, with cyclic or trivial local groups $C_v\le J$. An oriented edge $e$ reads $p_e t_e p_{\bar e}^{-1}$, where $p_e\in J$ and $t_{\bar e}=t_e^{-1}$ is an oriented free letter. Require $C_vp_e$ and $C_vp_f$ disjoint for distinct edges out of $v$ with the same letter. For consecutive edges $e,e'$ with opposite free letters the intervening coefficient is $p_{\bar e}^{-1}c p_{e'}$, where $c\in C_v$. Cancellation requires $p_{\bar e}=c p_{e'}$. The two exits $\bar e,e'$ at $v$ then have the same letter and overlapping cosets. They must agree, and now $c=1$. Deleting these two edges realizes the cancellation within the graph.

\topic{Why such a graph exists.}
Write the given generators of $A$ in free product normal form. In each word mark the empty prefix and the prefix ending immediately after each free letter. Two marked prefixes give the same vertex if they give the same double coset $ArJ$. Choose one representative $r_v$ per vertex, with $1$ at the basepoint, and put $C_v=r_v^{-1}Ar_v\cap J$. These groups are cyclic or trivial by the preceding argument. Write each marked prefix at $v$ as $a r_v j$ with $a\in A,j\in J$.

Suppose the next marked prefix is $a r_v j k t=a' r_w j'$, where $k\in J$ and $t$ is a free letter. Add the edge $v\to w$ with $p_e=jk$, $t_e=t$, $p_{\bar e}=j'$. The relation
\[
              r_v(p_e t_e p_{\bar e}^{-1})r_w^{-1}=a^{-1}a'\in A
\]
telescopes along paths. Hence every based loop reads an element of $A$. Conversely, while following a generator, the final $(j')^{-1}$ of this edge cancels the initial $j'$ of the next. The last marked prefix lies in $AJ$ because only a suffix in $J$ remains. Thus we end at the basepoint, where the last $J$-part times that suffix belongs to $A\cap J$. Insert it as the final local label. This reads the whole generator, including the case of a generator in $J$.

Finally suppose two exits $e,f$ at $v$ have common free letter $t$ and $p_e=c p_f$ for $c\in C_v$. The terminal classes are $Ar_vp_e tJ=Ar_vp_f tJ$, so the terminal vertex $w$ is the same. Write $\ell_e,\ell_f$ for their labels. Then
\[
     \ell_f^{-1}c^{-1}\ell_e=p_{\bar f}p_{\bar e}^{-1}\in r_w^{-1}Ar_w\cap J=C_w
\]
by the displayed path relation. Hence $\ell_e$ can be read using $f$ and local labels at its two ends. Delete $e$ and its reverse and repeat. This gives the disjointness condition after finitely many deletions.

\topic{How to find the graph without already knowing (M1).}
We used the classes $ArJ$ only for existence. Enumerate finite connected based graphs with the indicated labels and a proposed generator, possibly trivial, at each vertex. For $C_v=\gen z$ two initial cosets meet precisely when $p_e p_f^{-1}\in\gen z$. Use (C2) in $J$ for $z\ne1$ and equality for $z=1$. Compare the images of the local and nontree generators, carried to the basepoint along a spanning tree, with the generators of $A$ by searching for expressions both ways in parallel. Give each candidate successively more search time. A candidate passes only if the subgroup read by its loops equals $A$, and the existence argument guarantees that some candidate passes. Do the same for $B$.

\topic{Filling the rectangles.}
At the left end, to cancel the first free letter of a row beginning $g_0t_1$, try each side edge with final free letter $t_1^{-1}$ ending at that endpoint. The required intervening coefficient is $p_{\bar e}^{-1}c g_0=1$. Test $p_{\bar e}g_0^{-1}$ in the local group. The right end is the same test on the inverse row.

For shortened rows of positive length Lemma~\ref{lem:shorten} leaves only local multipliers. Write $g=g_0t_1g_1\cdots t_n g_n$ and likewise for $g'$, with coefficients in $J$. For $cg=g'd$ the free letters and all interior coefficients must agree. The only possible values are
\[
               c=g'_0g_0^{-1},\qquad d=(g'_n)^{-1}g_n .
\]
Test them in the two local groups. For a row compared to itself both are trivial.

For base rows take one edge for each pair $e,f$ of oriented edges with $t_e=t_f$, identifying $(\bar e,\bar f)$ with its reverse. Its bottom and top rows are respectively
\[
             p_{\bar e}p_{\bar f}^{-1},\qquad p_e p_f^{-1}
\]
at the corresponding endpoints. Indeed $(p_e t_e p_{\bar e}^{-1})p_{\bar e}p_{\bar f}^{-1}=
p_e p_f^{-1}(p_f t_f p_{\bar f}^{-1})$, and a free letter permits no other corridor label. Local factors are absorbed by the neighboring base rectangles. Thus there are finitely many edges. Identify their endpoints by (C2) in $J$, including the given rows even if isolated. For clarity, with local groups $\gen z,\gen w$ the base equation is $z^i h w^{-j}=h'$, exactly (C2). When one group is trivial this becomes cyclic membership, and when both are trivial it is equality. Taking $h'=h$ gives the local rectangle group. This computes (M1) by the generation argument of Section~\ref{sec:rectangles}. Convert finite generating sets to bases by expressing generators in the Magnus alphabets and folding, retaining the paired expressions.

For (M2) add each nontrivial $C_v$ generator carried to the basepoint of the graph for $A$. These cover the isolated rows. For each nonprincipal component containing an edge add a generator if the corresponding intersection is nontrivial. This intersection is at most cyclic by \cite[Theorem 2.8]{LinHier}. To return an arbitrary representative row to the original endpoints use fixed paths from the two basepoints. Two such choices change the first coordinate by conjugation in $A$. The principal component is the one containing the identity row at the basepoints.

\topic{Conjugacy into the subgroup.}
For (M3) first cyclically reduce the input in $J*F_f$. To describe the possible targets, cyclically reduce a loop in the graph by removing inverse ends with trivial intervening label. A loop with no remaining free letters gives a conjugate of a local element. This case requires the reduced input to lie in $J$. Two nonidentity elements of $J$ are conjugate in $J*F_f$ only if they are conjugate in $J$, by the retraction. Test for conjugacy to a power of a local generator by Lemma~\ref{powergraph} in $J$. Handle the identity separately. If the reduced input contains free letters, the free letters on the two boundaries of a conjugacy annulus match in cyclic order. Try the finitely many matching circuits. Between successive edges $e,e'$ the given coefficient must lie in $p_{\bar e}^{-1}C_v p_{e'}$, including across the seam. For a coefficient $h$ this is the single membership test $p_{\bar e}h p_{e'}^{-1}\in C_v$. These tests suffice since every free-letter corridor has empty side label. Carry a successful circuit to the basepoint to obtain the representative in $A$.

\subsection{Rectangles in the lifted presentation}\label{sec:lifted-rectangles}
It remains to consider a maximal witness $K$ which is not a free factor. Recall that $D^+=D*\gen s$ and that $\eta$ kills $H$ in \eqref{eq:lift}. Let $P$ be free on the pairs $(x,i)$ with $m_x\le i<M_x$. Its two embeddings in $H$ are given by
\[
      \alpha(x,i)=x_i,\qquad \beta(x,i)=x_{i+1},\qquad
      s\alpha(p)=\beta(p)s\quad (p\in P).
\]
We first prove the finiteness assertion needed for the rectangular search.

\topic{The character on the enlarged alphabet.}
Before rewriting, $D^+=F^+/\langle\!\langle w\rangle\!\rangle$ with $F^+=F(\Sigma)*\gen s$. The retraction onto $F(\Sigma)$ shows that $w$ is still a nonpower. If $L\le F^+$ is a witness, then $L\cap F(\Sigma)$ is a free factor of $L$ containing $w$. By the algebraicity argument of Proposition~\ref{prop:marked-core} it is all of $L$. Thus the witnesses have not changed. In particular $K$ is still maximal, $w$ is nonprimitive in $F^+$, and the epimorphism $F^+\to\Z$ defined by $\chi$ on $F(\Sigma)$ and $s\mapsto 1$ vanishes on every witness. It induces $\eta$ since each indexed generator $s^ixs^{-i-\chi(x)}$ has height zero.

\topic{Why a power cannot return at nonzero height.}
We claim that in $D^+$
\begin{equation}\label{eq:noreturn}
 h x^a h^{-1}=x^b,\qquad 1\ne x\in H,\quad ab\ne0
                         \quad\Longrightarrow\quad \eta(h)=0 .
\end{equation}
Suppose $\eta(h)\ne0$. If $T=\gen{h,x}$ were cyclic, the nonzero map $\eta|_T$ to $\Z$ would be injective, whereas $1\ne x\in\ker\eta$. Hence $T$ has rank two. If it were free, its generating pair would be a basis, contrary to the displayed relation. Apply Proposition~\ref{prop:marked-core} to $D^+$ in the enlarged alphabet. It puts $T$ in a conjugate of the image of $K$. Since $\eta$ vanishes on every such conjugate, this is impossible.

\begin{lemma}[Finite coefficient sets]\label{lem:cutoff}
Given a finite set $S\subset H$, one can compute $N\ge 1$ such that every positive $N$-window of \eqref{eq:lift} with intervening coefficients in $S$ has trivial group.
\end{lemma}
\begin{proof}
We first check the hypotheses of \cite[Corollary 6.2]{KMRelative}. The character condition (6.1) there holds by the preceding argument. The base $H$ is finitely generated and torsion-free. Put $A_0=\alpha(P)$, $B_0=\beta(P)$ and $I=A_0\cap B_0$. Condition (i) of \cite[\S5]{KMRelative} is Collins's theorem for the ordered pairs of incidences, including the self-pairs. For (ii), $I$ is finitely generated and strongly inert in each incidence by \cite[Lemma 2.10]{LinHier}. Transporting the assertion in $B_0$ by $z\mapsto s^{-1}zs$ gives strong inertia of $s^{-1}Is$ in $A_0$, as required.

Thus some $n\ge1$ makes every $n$-edge segment stabilizer cyclic or trivial. To see this in strip coordinates, the edge from $H$ to $sH$ in the convention of \cite[\S5]{KMRelative} is $sA_0$, with stabilizer $B_0$. For a positive window take $h_1=1$, $h_{i+1}=h_i s g_i$. Its consecutive edges $h_i sA_0$ form a segment since height strictly increases. An element fixing them all has the form $h_i\beta(x_i)h_i^{-1}$ at each edge. Equality at consecutive edges is exactly
\[
                  \alpha(x_i)g_i=g_i\beta(x_{i+1}).
\]
Hence the segment stabilizer is the window group in first coordinates, via $\beta$. This proves that every positive $n$-window has cyclic or trivial group.

Enlarge $S$ to contain $1$. Suppose there is a nonidentity self-strip $(x_1,\ldots,x_m)$ on a positive window with coefficients in $S$. Every $x_i$ is nonidentity by injectivity of coordinate projection. Consider the strings of $n-1$ coefficients of the consecutive $n$-windows. If two strings beginning at $i<j$ agree, the corresponding groups in their first $P$-coordinates are the same nontrivial cyclic subgroup $\gen a$. Thus $x_i=a^u$, $x_j=a^v$ for some $uv\ne0$. Set $h=\prod_{k=i}^{j-1}(s g_k)$, in increasing order of $k$. Multiplying the relations $\beta(x_k)s g_k=s g_k\beta(x_{k+1})$ gives
\[
                h\beta(a)^v h^{-1}=\beta(a)^u,\qquad \eta(h)=j-i>0 ,
\]
contrary to \eqref{eq:noreturn}. For $m=n+|S|^{n-1}$ there are $m-n+1=|S|^{n-1}+1$ starting positions and only $|S|^{n-1}$ possible strings. A repetition is forced, so such a self-strip cannot exist.

The algorithm need not know $n$. For $N=1,2,\ldots$ test every string in $S^{N-1}$ by the specified-strip calculation of Section~\ref{sec:hyper}, using (M1) in $H$. Stop at the first $N$ for which all these groups are trivial. The preceding bound proves termination.
\end{proof}
\topic{Restricted splittings.}
Fix the two original Magnus subgroups $A,B$. In $D^+$ write $A^+=A*\gen s$ and $B^+=B*\gen s$. In $H$ let $C$ and $E$ be generated by all indexed copies of the letters retained in $A$ and $B$, respectively. Write $O_A,O_B\subset\Sigma$ for their original omitted sets. For either incidence $P_0$ in $H$, the union of the alphabets of $C$ and $P_0$ still omits an extreme copy of an occurring letter of $O_A$. It therefore freely generates a Magnus subgroup. The same holds with $E,O_B$.

For example, when $P_0=\alpha(P)$ and $x\in O_A$ occurs in $w$, the copy $x_{M_x}$ occurs in $\widehat w$, is missing from $P_0$ and is missing from $C$ along with all the other copies of $x$. For $\beta(P)$ use $x_{m_x}$. Inside the free group on the union, the same reduced word must be used to read an element in either subgroup. In particular $C\cap P_0$ is generated by the common alphabet, and likewise for $E$.

Restrict the splitting \eqref{eq:lift} to the retained letters and $s$. By the intersection observation every ambient pinch of a restricted word can be removed within the restriction. Indeed, in a pinch $s u s^{-1}$ with $u\in C\cap\alpha(P)$ the reduced word for $u$ uses only retained letters, all with an available upward shift. Shifting each by one gives a word in $C$. For $s^{-1}u s$ shift down. The same holds across a cyclic seam and with $E$ in place of $C$. These are one-vertex graphs for $A^+$ and $B^+$ with local groups $C,E$ and one loop reading $s$, since $s$ shifts all copies.

\topic{Shortening.}
At the first stable letter of a reduced row $h_0s^{\epsilon_1}\cdots s^{\epsilon_n}h_n$, a shortening exists precisely when $h_0\in C\lambda_{\epsilon_1}(P)$. For if $h_0=c\lambda_{\epsilon_1}(x)$, multiply on the left by $s^{-\epsilon_1}c^{-1}$ and cancel. At the last letter the test is $h_n\in\rho_{\epsilon_n}(P)E$. If $h_n=\rho_{\epsilon_n}(x)e$ multiply on the right by $e^{-1}s^{-\epsilon_n}$. Conversely any end pinch gives one of these factorizations by reading its coefficient. For the left test compare $Ch_0\lambda_{\epsilon_1}(P)$ with $C\lambda_{\epsilon_1}(P)$ by (M1) in $H$, and similarly on the right.

\topic{The graph $\Delta$ of base rows.}
Its vertices are rows $h\in H$ up to $ch=h'd$ with $c\in C,d\in E$. We write $ChE$ for this vertex. Each $p\in P$ supplies one corridor, oriented positively from the top row to the bottom row
\[
                    C\beta(p)E\ \longrightarrow\ C\alpha(p)E,
                     \qquad s\alpha(p)=\beta(p)s .
\]
Let $P_C,P_E$ be generated by the indexed letters retained on the respective sides of the rectangle, in $P$ coordinates. Both embeddings take these subgroups into $C,E$, respectively. Remove the longest initial subword of the reduced $p$ in the $P_C$ alphabet and then the longest terminal subword in the $P_E$ alphabet. Call the remainder \emph{trimmed}. If $p=x p_0 y$ with $x\in P_C$, $y\in P_E$, replacing $p$ by $p_0$ simply pushes $x,y$ out of the corridor into the two neighboring rectangles. This preserves the complete side labels, since $s\alpha(x)=\beta(x)s$ and likewise for $y$.

For instance the equality for the full corridor is just
\[
 s\alpha(x)\alpha(p_0)\alpha(y)
       =\beta(x)\beta(p_0)\beta(y)s .
\]
Move $\alpha(x)$ past the left $s$ and $\beta(y)$ past the right $s$. Cancelling the common initial $\beta(x)\in C$ and final $\alpha(y)\in E$ leaves $s\alpha(p_0)=\beta(p_0)s$. Store the cancelled factors on the adjacent base rectangles. Reversing these steps restores the original filling.

A nonempty trimmed word starts with an indexed letter from $O_A$ and ends with one from $O_B$, allowing inverses. Multiplication on the left by $P_C$ and on the right by $P_E$ cannot cancel either exposed end. Consequently trimming any representative of $P_CpP_E$ gives the same remainder. For the empty remainder the whole word is a product in $P_CP_E$, and trimming removes it all. Keep one edge per trimmed word, including the empty word, and allow traversal in reverse. Distinct trimmed words may give parallel edges. The component of the empty edge is principal. A nonempty trimmed $p$ satisfies $x p=p y$ with $x\in P_C,y\in P_E$ only if $x=y=1$, by comparing first letters.

\subsection{Bounds between successive corridors}\label{sec:cut}
Write $P_0,P_1$ for the sides of consecutive corridors that face each other. In a positive passage $P_0=\alpha(P)$ and $P_1=\beta(P)$. At a reversal both are the same incidence, remembering which embedding is used. Use $p,q$ for the words in abstract edge coordinates and also for their readings in the indicated incidences. The intervening rectangle can be filled precisely when one can solve
\begin{equation}\label{eq:cut}
                     c p=q d,\qquad c\in C,\quad d\in E .
\end{equation}
Here $c,d$ read from the row labelled $q$ to the row labelled $p$ in the convention of \eqref{eq:bigrect}. In the two-sided problem $p,q$ are trimmed. In $cp$ the first letter of a nonempty $p$ is missing from $C$. In $qd$ the last letter of a nonempty $q$ is missing from $E$. Thus both products are reduced in their respective free union alphabets. For (M3) we also need the version with $d\in H$ prescribed and $p,q$ only \emph{left trimmed}, so each nonempty word starts with an indexed letter from $O_A$ or its inverse. In this version require $d\notin P_0$ at a reversal.

\begin{lemma}[Bounds at a passage]\label{lem:pass}
For \eqref{eq:cut}, and for its prescribed version with a finite list of possible $d$, one can compute an integer $b_*\ge 1$ and a finite set of pairs $\mathcal F\subset H^2$ with the following properties.
\begin{enumerate}
\item At opposite incidences either $|p|,|q|\le b_*$ or $(c,d)\in\mathcal F$.
\item At a reversal $|p|,|q|\le b_*$, except possibly for the identical edge in the two-sided problem. Even for that edge the bound holds if $c\notin P_0$.
\end{enumerate}
Lengths are taken in abstract edge coordinates.
\end{lemma}
\begin{proof}
\emph{Reading the two words.} Choose an occurring letter from $O_A$ and let $U$ omit just its extreme missing from $P_0$. For \eqref{eq:cut} let $V$ omit the corresponding extreme for $P_1$ of an occurring letter of $O_B$. Thus $cp$ is in $U$ and $qd$ in $V$. In the prescribed version take $V$ omitting the extreme for $P_1$ of the same letter of $O_A$, and compare $cp$ in $U$ to $q$ in $V$.

We can read these two reduced words from the left, advancing one letter on one side at a time so that the differences of corresponding prefixes belong to a computable finite subset of $H$. To see this, put $u_0=v_0=1$ for \eqref{eq:cut}. For prescribed $d$ solve $u_0=v_0d$ in $U,V$ by (M1), rejecting failure. If $u=vd$ as well, then $u u_0^{-1}=v v_0^{-1}$ lies in both subgroups. Conversely left multiplication by a common element preserves $u_0=v_0d$. Thus all pairs to be read are
\[
                       (z u_0,z v_0),\qquad z\in U\cap V.
\]
Use the basis of this intersection from (M1). At each prefix of a reduced basis word for $z$, the two images of the prefix represent the same element of $H$. By bounded cancellation they are within bounded distance in $U,V$ of the respective final reduced paths, including the two fixed suffixes. These paths can be followed in order. In each target take the length of the longest common prefix of the current image and the final word, then replace that length by its running maximum. From any earlier image at most the cancellation bound plus the fixed suffix length can be lost. Consecutive positions therefore advance by a bounded amount, since generator images have bounded length. Interpolate one letter at a time and finish the two bounded suffixes. More explicitly, at any such pair of prefix positions there is one common element $z'$ (the image of a basis prefix) and words $u',v'$ of bounded length in the two bases with $x=z'u'$, $y=z'v'$ in $H$. At every stage $x^{-1}y$ for the two prefixes belongs to a fixed finite set of products of bounded words. In the first version the suffixes $r,s'$ satisfy $r(s')^{-1}=x^{-1}y$ since $xr=ys'$.

\emph{The two cuts.}
In \eqref{eq:cut} stop the reading twice, when the left reader has just finished $c$ and when the right reader has just finished $q$. At the earlier stop the prefixes $x,y$ read so far belong to $C,P_1$, respectively. If both are nonempty their first letters differ, because $q$ is left trimmed. Thus there is no cancellation at the seam of $x^{-1}y$ in the free group on the union alphabet. For each of the finitely many possible differences use (M1) to test membership in this Magnus subgroup and to read the reduced spelling there. The maximum of the resulting lengths bounds $|x|+|y|$.

At the later stop the unread suffixes $r,s'$ belong to $P_0,E$. If both are nonempty they have different last letters because $p$ is right trimmed. The same calculation for $r(s')^{-1}=x^{-1}y$ in this second union alphabet bounds $|r|+|s'|$. Now note \emph{which entire words} are among the bounded pieces.
\begin{itemize}
\item If $q$ finishes first, the earlier prefix on the right is all of $q$ and the later suffix on the left is all of $p$.
\item If $c$ finishes first, the earlier prefix on the left is all of $c$ and the later suffix on the right is all of $d$.
\end{itemize}
For coincident cuts either conclusion applies.

In the prescribed version one reads only $q$ on the right. At the cut after $c$, comparison with the prefix of $q$ suffices to bound $c$. The second cut is unnecessary because $d$ is already given. In both versions, balls in the free bases for $C,E$ are finite and computable. Thus the two cuts give a bound for the short pairs $p,q$ and a finite list of coefficient pairs $c,d$ covering all the other solutions. In the prescribed case use the given list for $d$.

\emph{Fixed coefficients.} For each remaining fixed $c,d$ use (M1) of $\Mdata(H)$ to solve $c p=q d$ with $p\in P_0,q\in P_1$, temporarily dropping the trimming condition. Indeed $q^{-1}c=dp^{-1}$ is precisely the test $P_1 c P_0=P_1 d P_0$. If $(p_*,q_*)$ is one solution, the other pairs are
\[
        (p p_*^{-1},q q_*^{-1})=(z,czc^{-1}),\qquad
                          z\in P_0\cap c^{-1}P_1 c .
\]
To check the parametrization, eliminate $d$ between the two solutions to get $q q_*^{-1}=c p p_*^{-1} c^{-1}$. Conversely, $p=z p_*$ and $q=(czc^{-1})q_*$ solve the equation for every displayed $z$. The intersection and its two coordinate maps come from (M1).

At a reversal, $P_0$ is a free factor in the free union of $C,P_0$. It is malnormal there, meaning that $P_0\cap c^{-1}P_0c=1$ whenever $c\notin P_0$ in this union. Indeed a reduced free product expression for $c$ involving a letter outside $P_0$ leaves such a letter in the conjugate of every nonidentity element of $P_0$. Thus for $c\notin P_0$ only the particular pair can occur. If $c\in P_0$ then $d=q^{-1}cp\in P_0$. This is excluded in the prescribed version, and in the first version $c\in C\cap P_0$ and $d\in E\cap P_0$. Hence $p,q$ represent the same trimmed double coset and give the identical edge. In particular, outside the identical-edge case there are only finitely many pairs at a reversal. Even when $p=q$, every solution with $c\notin P_0$ has bounded $|p|$ and $|q|$.

Take $b_*$ large enough for the bounded pairs at the two cuts and for the finitely many particular solutions at reversals with $c\notin P_0$. Take the union of the coefficient lists for the two orientations, including $(c^{-1},d^{-1})$ for every pair $(c,d)$ on the list. Indeed reversing $cp=qd$ gives $c^{-1}q=pd^{-1}$.
\end{proof}

\subsection{Finite searches in the graph}\label{sec:finite-search}
\topic{Bounding a directed run.}
Fix $b_*$ and $\mathcal F$ from Lemma~\ref{lem:pass}. A run is a sequence of consecutive corridors with the same direction. Read a negative run backwards, inverting the coefficient pairs. Consider first a run in which all intervening pairs belong to $\mathcal F$. In abstract edge coordinates the successive equations are
\begin{equation}\label{eq:run}
 c_i\alpha(p_i)=\beta(p_{i+1})d_i
       \quad\Longleftrightarrow\quad
 \alpha(p_i)d_i^{-1}=c_i^{-1}\beta(p_{i+1}).
\end{equation}
The right-hand equations compare two positive windows as in \eqref{eq:strip}. The lower coefficients are $d_i^{-1}$ and the upper ones are $c_i^{-1}$. Use Lemma~\ref{lem:cutoff} with $S=\{d^{-1}\mid(c,d)\in\mathcal F\}$.

For a block of $N$ corridors there are only $N-1$ intervening pairs. For each choice in $\mathcal F^{N-1}$ use Section~\ref{sec:hyper} to find a filling or reject it. Any two fillings differ by a self-strip of the lower window, so there is at most one. Let $M$ be the maximum length of a coordinate among the fillings found, taking $M=0$ if none exist. Each position in a run of length at least $N$ lies in such a block, so all its words have length at most $M$. We may ignore trimming in computing this upper bound.

For a run of fewer than $N$ corridors, suppose one end word has length at most $T$. Enumerate every such word and all lists of fewer than $N$ pairs from $\mathcal F$. In the forward direction compute
\[
               \beta(p_{i+1})=c_i\alpha(p_i)d_i^{-1}.
\]
Test membership by (M1) in $H$ and read the unique word in $P$ on success. In the other direction use $\alpha(p_i)=c_i^{-1}\beta(p_{i+1})d_i$. Let $J_*(T)$ be the maximum length encountered in these finite searches in both directions, including the initial words. This is a computable nondecreasing function with $J_*(T)\ge T$.

\topic{Paths and circuits.}
Choose witnesses for the intervening equations of a path without immediate backtracking. Cut between corridors at each reversal and at every other passage with $(c,d)\notin\mathcal F$. Both words adjacent to each cut have length at most $b_*$ by Lemma~\ref{lem:pass}. At a reversal the identical edge would be immediate backtracking in $\Delta$. In the prescribed version $d\notin P_0$ gives the bound even for identical words.

Every remaining run on an open path has an end at a cut or at an original endpoint. Hence if the initial and final edge lengths are at most $T$, all edge lengths are at most
\[
              F(T)=\max\{M,J_*(\max\{T,b_*\})\}.
\]
On a cyclically reduced circuit with a cut use the same calculation starting there. With no cut, unroll the circuit periodically until every position is in an $N$-block. Thus every edge of every such circuit has length at most $R=F(b_*)$. The circuit argument applies also to cyclic lists of prescribed equations satisfying the reversal condition. Call an edge of $\Delta$ \emph{short} if its word has length at most $R$, and \emph{long} otherwise.
\topic{Finding incident edges.}

The bound uses the lengths of the first and last edges of a path. To start the search we therefore need a procedure that finds \emph{all} edges on a given side of a specified vertex $ChE$. Fix the incidence $P_0$ for that side. A trimmed $p$ in $P_0$ is incident there precisely when
\[
         CpE=ChE\quad\Longleftrightarrow\quad
         cp\in hE\text{ for some }c\in C .
\]
The left hand product $cp$ belongs to the free union subgroup $U$ of Lemma~\ref{lem:pass}. Find $z_0\in U\cap hE$ by (M1) in $H$ or conclude there is no such edge. On success,
\[
                 U\cap hE=(U\cap hEh^{-1})z_0 .
\]
Indeed any other $z$ in the intersection satisfies $zz_0^{-1}\in U\cap hEh^{-1}$, and the converse follows by multiplication. Compute the subgroup in this expression by (M1) as well.

In the free basis of $U$ the reduced words in this right coset form a regular language, by inversion and the left coset construction of Section~\ref{sec:free-alg}. Intersect it with the regular language of words $cp$ above. To recognize the latter, read a word in $C$, then a reduced word in the incidence alphabet whose first and last letters satisfy the two trimming tests. Allow also an empty second word. There is no cancellation between these parts. An accepting path gives an incident edge, and emptiness means there is none.

If we find a long edge, it is the only edge on this side. Indeed any two distinct edges here would give a reversal, so both would be short. If we find a short edge, list and test every trimmed word of length at most $R$. Do this on both sides of the vertex. In particular we can recognize isolated vertices.

To compare two vertices, test equality first. For distinct vertices take $R'$ to be the maximum of $R$ and the lengths in both lists of incident edges. If there is a path, there is one with no immediate backtracking. Every edge on that path has length at most $F(R')$. Enumerate all trimmed words up to that bound, identify endpoints by (M1) in $H$ and test connectivity in this finite graph. Keeping a successful path gives the joining rectangles. Comparing with the identity row detects the principal component.

\subsection{Completing the rectangle and computing its loops}\label{sec:complete}
For (M1) shorten the two rows for $A^+,B^+$ in $D^+$. If one has positive length, Lemma~\ref{lem:shorten} forces equal lengths and both multipliers to lie in $C,E$. Fill the strip of Section~\ref{sec:hyper} between the horizontal rows, imposing these groups at the two ends. The endpoint conditions say that the first and last base rectangles have their exposed vertical sides in $C$ and $E$. Comparing a row to itself gives its intersection in both coordinates. Undo the shortenings as in Section~\ref{sec:rectangles}.

For two base rows use connectivity in $\Delta$. Stack the edge rectangles of a successful path and the intervening base rectangles to find one solution. For a row compared with itself, first suppose it lies in the principal component. A path to the identity row gives $g=ab^{-1}$ with $a\in A^+$ and $b\in B^+$. Then
\[
     xg=gy\quad\Longleftrightarrow\quad a^{-1}xa=b^{-1}yb,
\]
so the required pairs are $(aza^{-1},bzb^{-1})$ for $z\in A^+\cap B^+$. If the union of the original alphabets with $s$ omits an occurring letter, it freely generates. Otherwise first omit any unused generators outside the union, which split off freely. Each exclusive alphabet contains an occurring letter, so Howie's algorithm \cite[Theorem E]{HowMagnus} computes the intersection basis in both coordinates, including the possible extra generator besides the common letters.

\topic{Nonprincipal components.}
By \cite[Theorem 2.8]{LinHier} applied in $D^+$ to the original alphabets with $s$ adjoined, the group of pairs of side labels at the given row is at most cyclic. We need generators even if the component is infinite. We show first that only finitely many vertices can contribute local generators. At a vertex incident to a long edge the local rectangle group is trivial. Indeed choose the corresponding side $p$ of the corridor as representative. By the reversal calculation in Lemma~\ref{lem:pass}, $cp=pd$ forces $c\in P_0$. Then $d\in P_0$ and the nonempty trimmed word forces $c=d=1$.

Use (M1) in $H$ at the endpoints of the finitely many short edges and at the starting vertex if isolated. Keep those in the given component. By Section~\ref{sec:finite-search} every simple cycle, including loops and parallel-edge cycles, uses only short edges. List those cycles in the component and multiply their side labels, filling the intervening base rectangles by (M1). This is a finite enumeration because a simple cycle visits no vertex twice before returning to its initial vertex. Bring each cycle and each local generator to the starting row by any connecting path. Such paths can be found by the same bounded searches.

These finitely many pairs generate the intersection. Indeed the argument of Section~\ref{sec:rectangles} gives generators using paths in a spanning tree and the simple cycles obtained by adjoining one edge. A different path conjugates the resulting pair by a loop at the starting row, which has no effect in a cyclic group. Thus we need no spanning tree of the infinite component. Reverse the recorded shortenings and fold in the two free alphabets, retaining the paired coordinates.
\topic{A finite covering list.}
This completes (M1) for $A^+,B^+$ in $D^+$. For (M2) we must cover powers up to conjugation in $A^+$. Undoing a shortening conjugates the first coordinate by an element of $A^+$, so we can work at the shortened row.

If it has positive length, its initial coefficient satisfies $h_0\notin C\lambda_{\epsilon_1}(P)$. The first base rectangle of any loop puts the left label in $C\cap h_0\lambda_{\epsilon_1}(P)h_0^{-1}$. Include both lists from (M2) in $H$ for $C$ and the two possible first incidences. These lists are independent of $h_0$.

For each short edge in a nonprincipal component of $\Delta$, choose one endpoint row $h$. Use the just-proved (M1) in $D^+$ to compute a basis of the whole intersection $A^+\cap hB^+h^{-1}$. It is at most cyclic, so add its generator if nontrivial. Along any path to another row of this component the first coordinate changes by conjugation in $A^+$. Thus the entry covers every row of the component. Taking a basis here matters, since $z^2$ and $z^3$ may generate $\gen z$ without either one covering $z$ by powers.

A component with edges but no short edge has trivial local groups and no simple cycle. The generation argument of Section~\ref{sec:rectangles} gives trivial intersection there. Finally an isolated nonprincipal row $h$ has $h\notin CE$, and only local loops occur. Include the list from (M2) in $H$ for $(C,E)$. This finite union proves (M2) for $A^+,B^+$ in $D^+$.
\subsection{Conjugacy into a Magnus subgroup}\label{sec:conjinto}

\topic{An input conjugate into the base.}
Put the input in $H$. If it has a conjugate in $A^+$, cyclically reduce that conjugate within the restricted splitting. The result stays cyclically reduced in the ambient splitting, so by the annular dichotomy it has no stable letters. It therefore lies in $C$. Conversely $C\le A^+$, so we need only decide whether some conjugate belongs to $C$.

First test for such a conjugate in $H$ by (M3) there. This covers the annuli without rings. If that test fails but a conjugate exists, choose an annulus ending in $C$ with the fewest rings. It has at least one. Let $u$ be the label on the last ring facing $C$, and $P_0$ its incidence. The last base annulus gives
\[
                         v=huh^{-1}\in C,\qquad u\in P_0 .
\]
If $h=cp$ with $c\in C,p\in P_0$, then $pup^{-1}=c^{-1}vc\in C\cap P_0$. This word uses just the common alphabet. Slide the cut of the last ring by $p$ as in Section~\ref{sec:up}. Its other side now reads the shifted word on the same retained letters, hence also belongs to $C$. We can end the annulus there with one fewer ring, a contradiction.

Thus $h\notin CP_0$. By (M2) in $H$ for $(C,P_0)$, $v$ is conjugate in $C$ to a power of a listed word. For each of the two incidences test the input in $D^+$ for conjugacy to some nonzero power of each listed word, by Lemma~\ref{powergraph} and the already computed $\Cdata(D^+)$. The preceding argument proves necessity. Sufficiency holds because each such power is itself in $C$. Obtain a representative on success by enumeration.

\topic{An input with stable letters after cyclic reduction.}
Put the given word on the upper boundary and a word in the restricted generators on the lower. The latter may be cyclically reduced there. Try the cyclic alignments. In the notation of Figure~\ref{fig:region}, write $d_i$ for the given coefficients and $c_i\in C$ for the unknown ones. Write $p_i$ for the left side of corridor $i$ and $q_i$ for the right side of corridor $i-1$, read now \emph{upwards}. Thus \eqref{eq:annular} is equivalently
\[
                c_i p_i=q_i d_i,\qquad
                p_i=\lambda_i(y_i),\quad q_i=\rho_{i-1}(y_{i-1})
                \quad(y_i=x_i^{-1}).
\]
Write $y_i=a_i\widetilde y_i$, where $a_i$ is its maximal initial word on retained letters. Put $\widetilde p_i=\lambda_i(\widetilde y_i)$ and $\widetilde q_i=\rho_{i-1}(\widetilde y_{i-1})$. Substitution gives
\[
 c_i\lambda_i(a_i)\widetilde p_i
     =\rho_{i-1}(a_{i-1})\widetilde q_i d_i .
\]
Both images of a retained prefix lie in $C$. Moving the one on the right to the left therefore replaces $c_i$ by another allowable coefficient
\[
           \widetilde c_i=\rho_{i-1}(a_{i-1})^{-1}c_i\lambda_i(a_i)\in C .
\]
This works simultaneously around the seam. Each prefix is removed from both sides of the same corridor. Thus we may assume every $y_i$ is left trimmed.

At a reversal cyclic reduction puts $d_i$ outside the common incidence. Read the rectangles backwards around the annulus, from $p_i$ to $q_i$. Lemma~\ref{lem:pass} applies in its prescribed version. Compute $b_*$ and $\mathcal F$ for the given list of $d_i$, allowing their inverses for the reverse orientation. Use this $\mathcal F$ to compute a fresh cutoff $N$ and hence the circuit bound $R$ of Section~\ref{sec:finite-search}. Enumerate all tuples of $y_i$ of individual length at most $R$, with one label per corridor, including the seam. For each tuple the only possible lower coefficients are $c_i=q_i d_i p_i^{-1}$. Test each for membership in $C$ by (M1) in $H$. Conversely, if all tests succeed, fill the rectangles and glue them along their matching corridor sides. The lower boundary $\prod_i c_i s^{\epsilon_i}$ is the desired representative. The argument with the trimmed labels shows that failure for all tuples and alignments rules out every representative. This proves (M3) in $D^+$.

\begin{proof}[Conclusion of Theorem~\ref{th:all-comparisons}]
In the free factor case the proof was completed in Section~\ref{th:free-mark}. Otherwise retract $D^+$ onto $D$ by killing $s$ in the original coordinates. The images of $A^+,B^+$ are $A,B$. For original inputs, double coset equality and class entry pass in both directions by inclusion and retraction. For $g\in D$ the intersection $A^+\cap gB^+g^{-1}$ maps onto $A\cap gBg^{-1}$ since the latter is contained in the former. Project generators and fold. For (M2), if $g\notin AB$ then $g\notin A^+B^+$, since otherwise projecting a factorization gives one in $AB$. For any $1\ne x\in A\cap gBg^{-1}$ the larger list gives $x=u z^k u^{-1}$ with $u\in A^+$. Under the retraction $r$ this becomes $x=r(u)r(z)^kr(u)^{-1}$ with $r(u)\in A$. In particular $r(z)\ne1$, so dropping trivial projected entries loses nothing. This finishes the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:all}]
Cyclically reduce the relator. For the empty word use free group algorithms. To detect a proper power, check whether the cyclically reduced word is a repetition of a shorter block, trying the proper divisors of its length. For a proper power, Newman's spelling theorem (announced in \cite{New68}, proved also in \cite{MS73}) gives a linear isoperimetric inequality and hence hyperbolicity. Apply Lemma~\ref{lem:hyp}. In all other cases apply Theorem~\ref{th:all-comparisons}. Now use (C1) and Lemma~\ref{powergraph}. Enumerate words for a conjugator once conjugacy has been decided affirmatively.
\end{proof}

\topic{Exact conjugator lengths.}
For any specified finite generating set the algorithm computes each value of
\[
 \CL_G(n)=\max_{\substack{u\sim_G v\\|u|+|v|\le n}}\
                      \min_{cuc^{-1}=v}|c|.
\]
Enumerate pairs of words of total written length at most $n$, retain the conjugate ones and search for a conjugator of each in order of increasing length. The first success is minimal. Every pair in the maximum has a representative among the words enumerated.

\subsection{An example with two Magnus steps}\label{sec:example}
Put $a_i=t^iat^{-i}$ and write $[U,V]=UVU^{-1}V^{-1}$. Consider
\[
          \gen{a,t\mid[U,V]},\qquad
             U=a_0a_1a_2,\qquad V=a_2^2a_0^2 .
\]
Rewriting at $t$ gives the base $\gen{a_0,a_1,a_2\mid[U,V]}$. Replace $a_1$ by $U$ in the free basis, using $a_1=a_0^{-1}Ua_2^{-1}$. Now rewrite at $a_0$, counting $a_0$ with height one and $U,a_2$ with height zero. The first $U$ is read at height zero. The intervening $V=a_2^2a_0^2$ raises the height by two, so $U^{-1}$ is read at height two. These are the only occurrences of $U^{\pm1}$. Hence the indexed copy at height zero occurs just once and can be eliminated together with the relator. This gives a specified two-step splitting ending at a free group.

\topic{The two annuli in this example.}
The outer splitting has $t a_i t^{-1}=a_{i+1}$ for $i=0,1$. The words $a_2$ and $a_0$ bound two rings with common label $a_1$. Two are necessary. The abelianization of the three-letter base is free abelian on $a_0,a_1,a_2$. A base annulus preserves these coordinates and a single ring shifts the support by just one index. For a joining corridor take the boundaries $Ut$ and $a_0 U a_1^{-1}t$. The single rectangle reads
\[
                 a_0 U=(a_0 U a_1^{-1})a_1 .
\]
The two side labels belong to one corridor because $t a_0=a_1 t$. Gluing it gives $a_0(Ut)=(a_0 U a_1^{-1}t)a_0$, so the conjugator is $a_0$.

\topic{The recursive lift.}
In the ambient free group $F(a_0,a_1,a_2)$ the subgroup $\gen{U,V}$ is a witness since $U,V$ freely generate their subgroup and the nontrivial commutator has zero abelianization there. A basis element would have nonzero abelianization. In $\gen U*F(a_0,a_2)$ any rank-two overgroup of this witness uses its entire rank on its intersections with the two factors, by Kurosh. The first intersection contains $U$ and is all of $\gen U$. The second contains $V$ and must be cyclic. The cyclic word $a_2^2a_0^2$ is neither a square nor a fourth power, so $V$ is root-free and the second intersection is $\gen V$. Hence $\gen{U,V}$ is maximal. It is not a free factor, since the image of $V$ in abelianization is divisible by two. For the recursive procedure choose the character with heights $(1,0,-1)$ on $(a_0,a_1,a_2)$, which kills both $U$ and $V$. This is a different character from the exponent sum in the preceding basis. With subscripts $a_{i,h}$ denoting the copy of $a_i$ at height $h$, the successive vertex heights are
\[
 \begin{aligned}
 U\colon\ &0\xrightarrow{a_0}1\xrightarrow{a_1}1\xrightarrow{a_2}0,\\
 V\colon\ &0\xrightarrow{a_2} -1\xrightarrow{a_2} -2
                       \xrightarrow{a_0} -1\xrightarrow{a_0}0 .
 \end{aligned}
\]
Read the height \emph{before} each letter, since every occurrence here is positive. This gives
\[
         U'=a_{0,0}a_{1,1}a_{2,1},\qquad
         V'=a_{2,0}a_{2,-1}a_{0,-2}a_{0,-1}.
\]
Both paths return to zero, so the lifted relator is $[U',V']$. Their alphabets are disjoint. Replace $a_{1,1}$ by $U'$ and $a_{2,0}$ by $V'$ in the indexed basis. Each replaced letter occurs once in its own word and never in the other, so both replacements are invertible. Thus $\gen{U',V'}$ is a rank-two free factor containing the relator nonprimitively. It is already maximal among witnesses, since a rank-two overgroup would contain this free factor as a free factor of the same rank. The lift has reached the case of Section~\ref{th:free-mark}.

\appendix
\section{Invariant measures and the counting inequality}\label{app:finite}

We prove Proposition~\ref{certificate}. The idea, from \cite[\S\S3--7]{Gersten26}, is that failure of the finite inequalities produces a measure on lines which does not change as the distinguished edge moves. We must allow an invariant measure carried by a subgroup fixing an entire path. Sections~\ref{sec:space}--\ref{sec:periodic} identify this possibility and rule out mass elsewhere. Section~\ref{sec:finite} normalizes by the count outside the resulting marks.

Compare the inverse limit, returns and displacement estimates of \cite[Lemmas 24.1--24.3 and 26.2]{KMRelative}. The cyclic annulus estimate of \cite[Theorem 28.1]{KMRelative} uses stable lengths relative to a family of subgroups. Here we need actual disjoint core subgraphs, isomorphisms of their groups under the incidence maps, and rational local functions which we can test on all circuits. We give the details for the window groups of Theorem~\ref{th:depth-leaves}.

\topic{What the two coordinates record.}
There are two different directions in a stack of rings. Moving \emph{across} rings changes the corridor at which we read the stack. Moving \emph{along} one side of a ring reads a word in the edge group $P$. In the limiting space the first coordinate will be a doubly infinite sequence of lifted corridors. The second will be a doubly infinite reduced path in the Cayley tree of $P$. We keep the actual lifts because two cuts with the same finite window type may have different continuations.

\subsection{Lines and their windows}\label{sec:space}
\topic{Lifting the radial cut.}
For the limiting argument we need to distinguish individual lifts of a radial cut through positive rings. In the Cayley graph of $L$, identify two positive $t$-edges if a corridor joins them, allowing a corridor with no cells. Denote the class of the edge from $1$ to $t$ by $e$, and that of the edge from $h$ to $ht$ by $he$. Thus
\[
                  he=h'e\quad\Longleftrightarrow\quad
                         h^{-1}h'\in\beta(P).
\]
Indeed the side of a corridor between the initial vertices reads $\beta(p)$, and a word for any such $p$ builds that corridor. In discussing lifted cuts we call such a class an \emph{edge} and identify $P$ with $\beta(P)$ when it acts on edges. The height of $he$ is $\eta(h)$. An \emph{actual window} is the sequence of edges met on a lifted cut. In coordinates it is
\[
                 e_i=h_i e,\qquad h_{i+1}=h_i t g_i ,
\]
where $g_i$ labels the intervening base path. A positive path, finite or infinite, is a sequence obeying this rule on every finite interval.

\topic{Slides and strips.}
Two such lifts differ by one left translation $k$ precisely when their windows admit a strip. Indeed $k h_i=h'_i\beta(x_i)$ at the first edge. Moving to the next edge gives
\[
 k h_{i+1}=h'_i\beta(x_i)t g_i=h'_i t\alpha(x_i)g_i,\qquad
 h'_{i+1}\beta(x_{i+1})=h'_i t g'_i\beta(x_{i+1}).
\]
Cancelling the common prefix gives exactly the strip equation $\alpha(x_i)g_i=g'_i\beta(x_{i+1})$. Conversely any filling determines $k=h'_i\beta(x_i)h_i^{-1}$, independent of $i$. Thus types are translation orbits, and $G_W$ identifies with the pointwise stabilizer. If $e_0=e$, choose $h_0=1$ by sliding the representative and adjusting the neighboring base paths. Equality of actual windows then amounts to comparison by a strip with $x_0=1$, precisely the based convention of Section~\ref{sec:windows}.

Thus there are three levels of information. The words $g_i$ specify representatives of the edges on the cut. Sliding the representatives without changing the edges preserves the actual window. Translating the whole actual window preserves its type. Once the edge at index zero is $e$, the translations still available are exactly the elements of $P$.

We shall repeatedly use the fact that the first and last edges determine every intervening edge. Choose the same initial representative for both cuts. Their prefixes up to the last edge differ on the right by an element of $\beta(P)$. Fill the resulting disc. Since all signs are positive, every intervening corridor joins the two cuts in order. The corresponding edges therefore agree. In particular any translation fixing the extreme edges fixes the whole window.

\topic{Lines on a corridor side.}
Let $\Dtree$ be the Cayley tree of $P$ in its chosen basis. An end is a ray modulo eventual agreement. Write $\bd\Dtree$ for the set of ends. Two distinct ends in order determine an oriented line. A \emph{cylinder} of lines prescribes a finite oriented subpath. These compact open sets define the topology. A line is \emph{periodic} if it is the axis of a nonidentity element of $P$. An end is \emph{rational} if it is an endpoint of such an axis, and irrational otherwise. Each rational end determines just one periodic axis. For example in the tree of $F(a,b)$ join the negative end of the $b$-axis to the positive end of the $a$-axis through $1$. Each end is rational but the line is nonperiodic. This distinction matters in Section~\ref{sec:mass}.

The limit set of $K\le P$ consists of boundary accumulation points of an orbit. Its hull $\Dtree(K)$ is the subtree spanned by the lines joining distinct points of that set. We put $\Dtree(1)=\varnothing$.

For nontrivial finitely generated $K$ this is the universal cover of its unbased core $K\backslash \Dtree(K)$. We use two consequences of folding \cite{KMfold}. If $\xi\in\bd \Dtree(K)$ is rational, then $\Dtree(K)$ contains the whole periodic axis with endpoint $\xi$. Indeed, the periodic tail of a ray to $\xi$ lifts to a periodic path in the finite core, so $K$ contains a nonzero power of the corresponding conjugate of the root. Also $\bd \Dtree(K)\cap\bd \Dtree(J)=\bd \Dtree(K\cap J)$ for finitely generated subgroups. One can see the latter by tracking a common ray in the product of the cores, with the basepoint paths retained.

Fix the index interval and the position of $e$. For each irrational end there is at most one actual positive window on that interval whose group hull has that end. Indeed two different windows would give a common end in the boundary of their intersection by the preceding formula. By (W1) this intersection is trivial or cyclic. Its boundary is empty or consists of two rational ends.

\topic{The finite levels and the limit.}
Index the edges of a positive path by consecutive integers and require $e_0=e$. Write $T[I]$ for restriction to an interval $I$, abbreviating $T[[-m,m]]$ to $T[-m,m]$. For a finite interval $I$ containing zero, a point of $\X_I$ is a pair $(W,\lambda)$ with
\begin{itemize}
\item $W$ an actual positive window on $I$, with $G_W$ noncyclic in the coordinates of edge zero,
\item $\lambda$ an oriented geodesic line in $\Dtree(G_W)$.
\end{itemize}
A basic open set fixes the window and a finite oriented subpath of the line. Restriction to a smaller interval containing zero keeps the line. This is possible because forgetting edges enlarges the stabilizer and hence enlarges its hull.

For fixed $I$ only finitely many actual $W$ have hull meeting a given finite ball of $\Dtree$ \cite[Lemma 4.9]{Gersten26}. Here is the count. By (W2) there are finitely many types. For a representative $W$ of one type, a translate $uW$ has hull through $1$ precisely when $u^{-1}\in\Dtree(G_W)$. Two such choices $u,v$ give the same actual window precisely when $v^{-1}u\in G_W$, that is, when $u^{-1},v^{-1}$ have the same image in the finite core $G_W\backslash\Dtree(G_W)$. We call such a core vertex a \emph{state} of the lift. Translate this count to each vertex of the ball.

Lines meeting the ball therefore form a compact set of decorated lines at this level. A sequence has a subsequence with fixed window and fixed vertex of intersection, after which local finiteness gives a limit by successively fixing longer segments on either side. In particular restriction maps are proper, since lines over a compact set must meet a common finite ball. Define $\X$ as the inverse limit as the intervals exhaust $\Z$. Equivalently choose a compatible window at each radius and the same line at every radius. The same subsequence argument, now diagonal over the radii, proves compactness for pairs whose line meets a given ball. The resulting space is locally compact, metrizable and second countable, with a basis of compact open cylinders.

A point of $\X$ is a pair $(T,\lambda)$, where $T$ is an actual bilateral positive path with every finite window noncyclic and $\lambda$ is a line in the subtree
\[
                K_T=\bigcap_{m\ge1} \Dtree(G_{T[-m,m]}).
\]
We call $T$ the trajectory of the pair. We use only paths for which this intersection has a line. Define $S_T=\bigcap_m G_{T[-m,m]}$. This \emph{full stabilizer} is the subgroup of $P$ preserving $T$, since its action preserves height. We call $\Dtree(S_T)$ its full hull. The subtree $K_T$ has no terminal vertices, by local finiteness and nesting.

Always $\Dtree(S_T)\subseteq K_T$. The definitions give no reverse inclusion. A line in $K_T$ can lie in the hull of each finite window group while the elements witnessing this change with the radius. For a vertex of $K_T$ at least two incident edges occur in every finite hull. These sets of incident edges are finite and nested, proving the assertion about terminal vertices.

\topic{Moving the distinguished edge.}
There is a $P$-action by translation of both coordinates. If $e_d=h e$ is the edge of index $d$ in $T$, shift indices by $d$ and translate by $h^{-1}$, so the new path has $i$-th edge $h^{-1}e_{i+d}$ and again starts at $e$ at index zero. On lines this is the boundary map of the isomorphism
\[
 \theta_h\colon P\cap hPh^{-1}\dir P\cap h^{-1}Ph,\qquad
                       x\mapsto h^{-1}xh .
\]
The domain group consists of translations fixing $e$ and $he$. By uniqueness of the intervening edges this is the whole segment stabilizer, hence finitely generated. The given line lies in its hull because the segment is a finite window of $T$. An isomorphism of finitely generated free groups induces a homeomorphism of ends by lifting a change of basis to their trees. A line maps to the line joining the two image ends. A \emph{chart} here is the open and closed subset on which the intervening edges are prescribed. Restrict the map to this chart.

The image chart has the indicated past. This is a homeomorphism, also on corresponding finite windows containing both indices. Indeed the conjugation carries the stabilizers of all longer windows isomorphically to their new coordinates. The induced maps of ends of their hulls agree by restriction. Taking the intersection gives a bijection of $\bd K_T$ with the ends at the new position. If $h'e=he$ then $h'=hp$ for $p\in P$. The new path changes by translation by $p^{-1}$. On ends the extra conjugation by $p^{-1}$ also acts by left translation by $p^{-1}$, since right multiplication by $p$ moves all vertices a bounded distance. These chart maps and translations will be called changes of frame. We use positive Radon measures, regular Borel measures finite on compact sets. Invariance means $\nu(FB)=\nu(B)$ for each such change of frame $F$ and every Borel subset $B$ of its domain.

\topic{Passing to the boundary.} More explicitly, a ray based at a common vertex belongs to the intersection of the nested subtrees if and only if its end belongs to all their end sets. The same characterization with both endpoints holds for lines. This justifies passing between the subtree intersection and the boundary maps.

\topic{Branch vertices and full stabilizers.}
A branch vertex has degree at least three in the indicated subtree. The next argument extends the count of possible branching lifts in \cite[\S5 and Lemma 7.1]{Gersten26} to paths that may have nontrivial full stabilizer.

\begin{lemma}\label{branch}
There are finitely many $P$-orbits of pairs $(T,x)$ with $x$ a branch vertex of $K_T$. There are finitely many $P$-orbits of $T$ with $S_T\ne1$. For each such $T$, $S_T$ is finitely generated.
\end{lemma}
\begin{proof}
Translate $x$ to $1$. At every radius $m$ this gives a state of degree at least three in a window core. For a connected core $Q$ of rank $r\ge2$,
\[
          \sum_{v\in VQ}(\deg v-2)=2|EQ|-2|VQ|=2(r-1).
\]
There are no negative summands. Summing over the window types and applying (W2) bounds the number of branch states by $2\rr(P)$, independently of $m$. If we had more distinct paths branching at $1$, choose a finite list exceeding this bound. For each pair pick a radius at which they differ and take the largest of these radii. At that radius the state count above distinguishes every pair, a contradiction. Translating back proves the first assertion and also bounds the number of actual paths branching at any specified vertex.

For a path with branching, $S_T\backslash K_T$ has only finitely many branch vertices, of finite degree. Indeed two vertices of this same tree identified by a translation of pairs are identified by $S_T$, since the path coordinate must be preserved. The quotient has finite core. Indeed suppress intervals of degree two between branch vertices, leaving at most finitely many additional rays. Its fundamental group is $S_T$, by the free action on the tree. This also shows directly that there are only finitely many $S_T$-orbits of ends outside $\bd \Dtree(S_T)$, interpreting the latter as empty for $S_T=1$.

For the remaining assertion one must also consider a line with no branching. Here is a bounded-core argument that works in both cases. Form the disjoint union $\Gamma_m$ of all the core graphs in $P$ at radius $m$, one per orbit. Each is noncyclic. Call the maximal paths between branch vertices with all interior vertices of degree two \emph{natural edges}. After suppressing degree two the total number of edges is at most $3\rr(P)$, since each component has at most $2(r-1)$ vertices and $r-1$ more edges than vertices. Pass to a subsequence with fixed underlying graphs and with each natural edge either a fixed finite labelled path or of length tending to infinity. For $1\ne h\in S_T$ translate its axis through $1$ and read one period of $h$ in every $\Gamma_m$ at the state specified by $T$. Its projection is a cyclically reduced circuit. If it enters the interior of a natural edge, it has to traverse that entire edge, since it cannot turn at a vertex of degree two. Eventually each growing natural edge is longer than the circuit. Thus the circuit lies entirely in the fixed finite part. Take any finite list of distinct paths translated in this way. At a common sufficiently large selected radius, all the chosen circuits lie in the fixed part and the paths have pairwise distinct windows. A state of the core at $1$ specifies one actual window through $e$. Thus the list has size at most the fixed number of states of the finite part, independently of the list. A nontrivial group acting freely on a line is cyclic.
\end{proof}

Call $(T,\lambda)$ marked if $\lambda\subset \Dtree(S_T)$ with $S_T\ne1$. Thus a mark requires the entire line to lie in the full hull. The action of a frame change on ends carries $\bd\Dtree(S_T)$ onto the limit set of the new full stabilizer, so this condition is invariant. The marked subset is closed, since only finitely many of these hulls, with their actual paths, meet a fixed ball. Write $\U$ for its open complement.

\begin{lemma}\label{marks}
For some $N$ and every larger radius, the hulls of the full groups $S_T\ne1$ project to disjoint embedded marked core subgraphs in the corresponding window cores. Here and below we take one per orbit. The same statement holds for intervals containing $[-N,N]$. The two maps for deletion of an end induce bijections of the marks and isomorphisms of their groups at consecutive sufficiently large lengths.
\end{lemma}
\begin{proof}
By Lemma~\ref{branch} only finitely many orbits of $T$ have nontrivial full stabilizer, and the core of each full stabilizer is finite. As in the state count of Section~\ref{sec:space}, each such core gives only finitely many translates whose full hull contains $1$. The finite list of actual $T$ with $1\in \Dtree(S_T)$ is separated by some radius $N$. Translating proves that two full hulls through any point and with the same radius-$N$ window have the same actual path. For instance if two points of $\Dtree(S_T)$ project to the same vertex of the window core, some $u\in G_{T[-N,N]}$ takes the first to the second. The paths $uT,T$ agree on this window and their full hulls both contain the second point. Hence $uT=T$, or $u\in S_T$. Thus the two points already coincide in the full core. The identical argument for two different full hulls proves disjointness. For long windows the prefix and suffix operations are bijections of the sets of noncyclic orbits. Any mark at an endpoint extends along its own full path to a mark at the unique incident arrow orbit on that side. Changes of frame carry the full stabilizer isomorphically. At the level of orbits of pairs, forgetting an end retains the full path, which proves injectivity as well.
\end{proof}

We distinguish the marking of a finite projection from the marking of a point of $\X$. At a sufficiently large finite level a pair is marked when the complete line is in one of the projected marks, equivalently in an actual full hull with the indicated window. This equivalence follows by lifting the embedded subgraph. A pair on a larger interval is marked if and only if its restrictions to all overlapping subintervals of a fixed sufficiently large length are marked, working in the respective central frames. One direction follows by restriction. For the other take the fixed length large enough that adjacent intervals overlap in a window containing radius $N$ about some common index. Rebase at one common central edge. Both candidate full paths have hulls containing the line there, so are equal. Here each core graph is taken in coordinates at an interior edge with the required radius on both sides. If a chart uses an edge nearer the boundary of the interval, first transport the condition on the line to those interior coordinates. Conjugation need only identify the full subgroups and their ends. It need not preserve individual edges of the core graphs.

In particular, a finite mark records the \emph{possibility} of continuing along a full marked path with this line. A point of $\X$ has also specified all its continuations. If it is marked at arbitrarily large radii, the full paths witnessing these marks agree by the common line and Lemma~\ref{marks}. They agree with $T$ on arbitrarily long intervals and so equal $T$. This is the test we will use to recognize points of $\U$ at finite levels.

\subsection{Invariant measures off the full hulls}\label{sec:mass}
\begin{thm}\label{nomass}
There is no nonzero positive Radon measure on $\U$ invariant under changes of frame.
\end{thm}

The proof occupies this section and Section~\ref{sec:periodic}. We first treat the restriction of such a measure to lines that are not periodic in $\Dtree$. Periodicity of a line, and rationality of either end, are preserved and reflected by changes of frame, by finite generation of the domain and range groups. The distinction between an actual path $T$ and its finite window orbits is important even for a rational endpoint.

\topic{Endpoints outside the full group.}
Call an end $\xi$ of $K_T$ exterior if it does not belong to $\bd \Dtree(S_T)$. Suppose $K_T$ has branching. By Lemma~\ref{branch} there are only finitely many orbits of pairs $(T,\xi)$ of this kind, for all such $T$ together. In detail, in the quotient by $S_T$ the complementary trees of the finite core have only finitely many branch points and hence finitely many ends. When $S_T=1$ the same statement applies to the entire tree. A ray outside the limit set eventually runs out along one of these rays. Having at least three ends and being exterior are both invariant under change of frame. Consequently changing the central edge by one permutes this finite set of orbits.

Let $(T,\xi)$ be such a pair. Following this permutation for one period brings us back to the same orbit. If its period is $d>0$, shift by $d$ and choose the final translation in $P$ to return the actual pair to itself. The combined frame change is $\theta=\theta_h$ for an $h$ with $\eta(h)=d$, $he_i=e_{i+d}$ and with $\xi$ fixed by the induced map of ends. Write $r_0,r_1,\ldots$ for a ray to $\xi$ in $\Dtree$. There are elements $s_n$ in the domain of $\theta$ with $d(s_n,r_n)$ bounded and integers $f(n)$ tending to infinity such that
\[
       d(\theta(s_n),r_{f(n)})\le C,\qquad |f(n+1)-f(n)|\le C .
\]
Indeed the domain is the group fixing the segment from $e$ to $he$. Its hull contains the ray to $\xi$ after a finite initial segment. Its finite core gives a uniform distance from vertices of that hull to the orbit of $1$, giving the choices of $s_n$. The isomorphism is a quasi-isometry in the two ambient word metrics on the subgroups. The sequence of images therefore follows a quasigeodesic to the same end. By stability in a tree it stays within bounded distance of the ray. Choose $r_{f(n)}$ nearest to $\theta(s_n)$. Bounded steps for the images give bounded steps for $f$. In what follows constants may depend on the fixed return.

The difference $f(n)-n$ measures how far the image has advanced along the ray. The argument of \cite[Lemma 7.2]{Gersten26} applies to this difference because the end is exterior.

\begin{lemma}[Lag]\label{lag}
After possibly using the inverse return, $f(n)-n\to+\infty$.
\end{lemma}
\begin{proof}
Suppose $|f(n)-n|$ were bounded on an infinite subsequence. Then
\[
 d(s_n,\theta(s_n))\le d(s_n,r_n)+|n-f(n)|+d(r_{f(n)},\theta(s_n))
\]
is bounded there. A ball in $P$ is finite, so pass to a further subsequence with $s_n^{-1}\theta(s_n)=c$ independent of $n$. Fix one index $m$ on it. Then
\[
     \theta(s_ns_m^{-1})=(s_n c)(s_m c)^{-1}=s_ns_m^{-1}.
\]
Thus $s_ns_m^{-1}$ commutes with $h$. It belongs to $P$, so it fixes $e$ and consequently all $h^j e$, $j\in\Z$. These edges occur at regular intervals in $T$. Fixing them fixes the edges between them by Section~\ref{sec:space}. This puts $s_ns_m^{-1}$ in $S_T$. Right multiplication by the fixed $s_m^{-1}$ moves $s_n$ a bounded distance, so these elements converge to $\xi$. This puts $\xi$ in the full limit set, a contradiction.

We now know that $|f(n)-n|\to\infty$. Bounded successive differences preclude infinitely many changes of sign. If the eventual sign is negative, take the inverse return. For each large $k$ let $n$ be the first index with $f(n)\ge k$. Bounded steps give $f(n)=k+O(1)$, so $n-k\to\infty$. The points $\theta(s_n)$ at bounded distance from $r_k$ are sent back to $s_n$ at bounded distance from $r_n$. This is the required positive lag for the inverse.
\end{proof}

We adapt the nested cylinders of \cite[Lemma 7.3 and the end of \S7]{Gersten26}. A rational end needs an additional cylinder condition because uniqueness of a lift fails on periodic axes. Suppose $\nu$ is invariant, locally finite on $\U$, and gives zero measure to periodic lines. Let $\Omega$ be its support in $\U$, the closed set of points all of whose open neighborhoods have positive measure. As the chart domains are open, translations and changes of frame carry support points to support points. The restrictions to periodic and nonperiodic lines are Borel, since $P$ has only countably many periodic axes.

\begin{lemma}\label{exterior}
No point $(T,\lambda)\in\Omega$ with $\lambda$ nonperiodic and $K_T$ branching can have an exterior end $\xi$ of $\lambda$.
\end{lemma}
\begin{proof}
We will find a positive-measure family of lines with the same decorated end $(T,\xi)$. Infinitely many disjoint translates of that family will fit in a single compact subset of $\U$, which is impossible.

\emph{An irrational end.} We first construct nested compact open sets $U_n$ in $\X$. The construction depends on whether $\xi$ is irrational or rational. Orient the ray toward $\xi$, using interchange of the roles of the two ends if needed. One can first symmetrize the measure by the flip. Use the return from Lemma~\ref{lag}. The ray in $K_T$ eventually has no further branch vertices, since its projection leaves the finite core and follows one of the finitely many terminal rays of the quotient. In the irrational case take its tail starting at $r_s$ beyond the last branch, with $\lambda$ containing the tail. For $n>s$ let $U_n$ be the cylinder of pairs containing the oriented interval $[r_s,r_n]$. In this paragraph cylinders are taken in the full space $\X$. Every point of $\bigcap_n U_n$ has actual trajectory $T$ by uniqueness for an irrational endpoint. The line has end $\xi$, and conversely every line of $K_T$ with that positive end contains this tail if $s$ was taken sufficiently far out. In particular the intersection is compact, contained in $\U$, invariant under the return, and contains the chosen point.

\emph{A rational end.} For rational $\xi$, let $A$ be its periodic axis. It lies in $K_T$ by the finite-core observation applied at every radius. Neither end of $A$ lies in $\bd \Dtree(S_T)$ since membership of one would put a power of the root in $S_T$. In each direction along $A$ the projection therefore eventually follows a ray without branching. Hence there are only finitely many branch points of $K_T$ on $A$.

The given line leaves $A$ in the backwards direction at one of them. Take $r_s$ on $A$ beyond all of them toward $\xi$. Require in $U_n$ also that the backwards departure occurs at one of this finite list of points. In concrete terms prescribe an edge entering $A$ from outside, the segment of $A$ from that entry vertex to $r_s$, and the segment through $r_n$. There are finitely many choices of entry vertex and entering edge, so this is a finite union of cylinder conditions. It excludes the axis itself, for which the endpoint would not determine an actual path. Any trajectory surviving in the intersection has a branch at one of these very points, because it contains the whole periodic axis as well as the departing line. By the proof of Lemma~\ref{branch} there are only finitely many such actual trajectories. Impose a fixed additional window condition selecting $T$ among them. Now $\bigcap_n U_n$ consists of all the nonaxis lines in $K_T$ with this positive endpoint, decorated by $T$. This compact set is invariant under the return. Indeed the unique rational axis with this endpoint is preserved by the return since it is the image of the two endpoints of a power in the domain group.

\emph{Nesting under the return.} In either construction take $n$ sufficiently large that $U_n$ is contained in $\U$ and the return chart. This is possible by nested compactness. We claim for all sufficiently large $n$ that
\begin{equation}\label{nest}
                    \theta(U_n)\subset U_{n+1}.
\end{equation}
For any fixed $j$ the image is in $U_j$ eventually, by compactness, continuity and invariance of the intersection. It remains to check the far endpoint uniformly. The isomorphism between the two finitely generated subgroups extends to a quasi-isometry of their hulls by choosing nearest orbit points. A line in $U_n$ passes within a fixed distance of $s_i,s_n$ for a fixed $i>s$ and $n>i$. Its image line passes within a constant $B$ of $r_{f(i)}, r_{f(n)}$, in that order for $n$ large. The order follows by applying the quasigeodesic estimate to the ordered line, or by bounded backtracking in a tree. In a tree it contains the interval from $r_{f(i)+B+1}$ to $r_{f(n)-B-1}$, rounding $B$ up. Use the preceding fixed-$j$ assertion with $j>\max(s,f(i)+B+1)$ and apply Lemma~\ref{lag}. For large $n$, $f(n)-B-1\ge n+1$. The fixed condition through $r_j$ and the interval between the two estimates overlap, so together they give the entire required segment through $r_{n+1}$. The departure and window requirements in the rational case are already part of $U_j$. This proves \eqref{nest}.

\emph{Disjoint translates.} The cylinders have finite positive measure since the chosen point belongs to the support. Invariance and the two inclusions give, for all large $n$,
\[
     0<\nu(U_n)=\nu(\theta U_n)\le\nu(U_{n+1})\le\nu(U_n)<\infty .
\]
Thus the measures are eventually constant. By continuity from above the intersection $U_\infty=\bigcap_n U_n$ has that same positive measure.

\emph{Where to translate.} This contradicts local finiteness as follows. There is a fixed radius $m$ and infinitely many ray edges whose images in the radius-$m$ core for $T$ lie outside its marks. Otherwise at every sufficiently large radius the tail would lie entirely in a marked subgraph. Lifting gives an actual full hull containing that tail. For two such radii these actual paths are identical by comparing at a common tail vertex and using Lemma~\ref{marks}. The path would be $T$ and the end would belong to $\bd \Dtree(S_T)$. Choose the indicated edges arbitrarily far out and translate their initial vertices to $1$.

For every chosen edge starting at $r_i$ we obtain a translate $r_i^{-1}U_\infty$ of the same positive measure. They all lie in the compact set of pairs whose oriented line crosses an unmarked radius-$m$ edge starting at $1$. This compact set lies in $\U$, since a marked full line would project into a mark at radius $m$.

If the translates for $i\ne j$ met, the two original points would both have path $T$ and positive end $\xi$. Thus the nonidentity element $r_jr_i^{-1}$ would preserve $T$ and fix $\xi$. It would belong to $S_T$, putting the fixed end of its axis in the full limit set. This contradicts exteriority. The translates are therefore pairwise disjoint, contradicting local finiteness.
\end{proof}

\topic{Excluding concentration on the marked part.}
Let $\Omega_0$ consist of the nonperiodic points of the support of the nonperiodic restriction. Its complement has measure zero for that restriction. At any such point $K_T$ must be a line. Otherwise at least one endpoint is exterior, because both endpoints in the full limit set would put the point in the marked part. Also neither endpoint can be rational. Its whole periodic axis would lie in $K_T$, and a tree which is a line can contain only one line. The given line would itself be periodic. In particular every finite projection of this line at a sufficiently large radius is unmarked. Indeed if the line lies in a full hull in these coordinates, one irrational endpoint identifies its entire actual trajectory with that of the full hull.

Fix a marking radius $N$ as in Lemma~\ref{marks}. We claim there is a single bound, valid for all of $\Omega_0$, on the lengths of intervals of the line lying in a mark at this radius. No such interval can contain an infinite ray. Indeed its irrational end would identify the actual trajectory with the full path carrying the mark. Its nonempty full hull is then contained in $K_T$, which is a line, so the whole line would be marked.

Suppose now that arbitrarily long finite intervals occur. Extend them back to their first edge in the mark and translate this initial vertex to $1$. The preceding edge is outside the marks, since the marked subgraphs are disjoint even at vertices. All these pairs therefore lie in one compact subset of $\U$. Pass to a convergent subsequence, fixing the radius-$N$ window, the preceding edge and the marked lift through $1$. There are only finitely many choices by the finite core count. The limit belongs to $\Omega$ and follows a ray in that full hull, with the preceding edge outside it.

If the ray has irrational end, the actual limit trajectory agrees with the path of the full hull. Thus $K_T$ contains both the hull and the extra preceding edge. This gives branching and the irrational end makes the line nonperiodic. If the ray has rational end, both the actual $K_T$ and the full hull contain its periodic axis. The preceding outside edge prevents the limit line from being that axis. It is nonperiodic, and the union with the axis gives branching. In either case we have found a nonperiodic support point with branching in $\U$, contrary to Lemma~\ref{exterior}, since at least one of its ends must be exterior.

Now a rational endpoint on any limit of the underlying $P$-lines of $\Omega_0$ is impossible. Indeed this would give arbitrarily long intervals on a fixed periodic axis, up to translation. The approximating lines have irrational ends and hence eventually leave this axis in the backwards direction. Translate the departure vertices by powers of the axis generator into one fundamental interval. Pass to a subsequence with fixed departure vertex and fixed entering edge. The resulting limit follows the axis forever in one direction and leaves it in the other. The decorated limit cannot be marked by the uniform bound just proved. It is a nonperiodic support line with a rational end, already excluded. Consequently the closure of the underlying lines, in the space of oriented lines in $\Dtree$, has only irrational ends. Every such limit has a lift by compactness, and it is a nonperiodic support point by the bound on marked intervals.

Finally apply the predecessor argument of \cite[Lemma 7.1]{Gersten26}. If this closed translation-invariant set were nonempty, some occurring infinite ray would have two different preceding letters. Otherwise there is a common length $k$ for which each occurring word of length $k$ has just one preceding letter. For if there were no such $k$, translate two occurrences of each arbitrarily long ambiguous word to start at $1$. Pass to limits of the two lines, first holding their two distinct preceding letters fixed. The limits would share the entire forward ray but have different predecessors. The finite directed graph of these words with the occurring $(k+1)$-words as arrows has indegree one and outdegree at least one everywhere. The number of arrows equals the number of vertices by summing indegrees. Summing outdegrees therefore shows that every outdegree is also one. The graph is a union of cycles, forcing periodicity. For two different preceding letters, the common irrational end forces both lines into the same actual $K_T$, contradicting that it is a line. This proves that the nonperiodic restriction is zero.

\subsection{Periodic axes and their lifts}\label{sec:periodic}
It remains to treat an invariant measure carried by oriented periodic axes. The atom argument in \cite[Proposition 4.4]{Gersten26} uses the exclusion of Baumslag--Solitar subgroups. Here an axis can return to its root class. We keep the finite lifts of the axis as well as its root class.

 Fix a root $a$ (a generator of a maximal cyclic subgroup of $P$), its oriented axis $A$, and use $\gen a$ as the group of changes of origin on that axis. At radius $m$ record the orbit of the actual window carrying $A$ under $\gen a$. A \emph{profile} records all these orbits compatibly. We identify translated choices of the oriented axis, so the root is recorded up to conjugacy in $P$.

For clarity, two points $(T,A),(T',A)$ have the same profile exactly when, for every $m$, there exists an integer $j_m$ with
\[
                  T'[-m,m]=a^{j_m}T[-m,m].
\]
The integer $j_m$ is allowed to depend on $m$. We cannot assume in advance that a single power works at every radius. We use the generator $a$ translating in the positive direction of $A$.

\begin{lemma}\label{profile}
For each fixed oriented root class there are only finitely many profiles. Moving the central edge one step induces a bijection on the set of all profiles. With $A$ fixed, the set of points of a profile is compact and is either entirely marked or entirely unmarked.
\end{lemma}
\begin{proof}
In the radius-$m$ cores, each orbit in question is a periodic lift, with the starting phase of the word for $a$ retained, modulo moving by a whole period. The lifted circle can have degree greater than one. It visits a branch vertex since a circuit of vertices of degree two would be an entire cyclic component. At a visit to such a vertex record the position in the cyclic word of the root, called its phase. There are $\|a\|$ positions even if the lifted circle goes several times around that word. A choice of this vertex and phase determines the entire lift in both directions by immersion. There are at most $2\rr(P)\|a\|$ choices, where $\|a\|$ is cyclic length. If there were more profiles, a finite list exceeding the bound would already be distinguished at a common finite radius, which is impossible. Fibers for a fixed axis are closed subsets of the compact space of possible actual trajectories. Every compatible profile has a lift by nested compactness in the fiber over $A$. A full marked lift has a power of $a$ fixing its entire trajectory. Its $\gen a$-orbit is finite. If $a^k$ fixes $T$ for $k>0$, reduce every $j_m$ above modulo $k$. Some residue appears for arbitrarily large $m$, so a single translate gives $T'$ on the whole path. In particular every point of this profile is marked.

On an actual trajectory let $h e$ be the next edge. For the maximal root $b$ of the oriented image axis write
\[
                  h^{-1}a^r h=b^s,\qquad r,s>0 ,
\]
taking $r$ minimal in the two-edge domain. Such an exponent exists by the finite-core observation.

The domain $D_h=P\cap hPh^{-1}$ meets the axis translation group in $\gen{a^r}$. The frame map takes this intersection \emph{onto} the intersection of its range with $\gen b$. Indeed an element in the latter intersection pulls back to a translation along $A$, hence to a power of $a$. Thus the reverse map has minimal exponent $s$. Changing the choice of actual window by a power of $a$ and making consistent frame choices gives the same output up to frame translation. More explicitly, fix one actual next edge. Among the translates under $\gen a$, precisely its stabilizer $\gen{a^r}$ preserves that choice and it transfers onto $\gen{b^s}$. Thus agreement of finite profiles to one more edge implies agreement of the shifted profiles. The same argument backwards proves bijectivity.
\end{proof}

\topic{Mass under a change of frame.}
For an unmarked profile let $M$ be its mass for one fixed oriented axis. This is finite by compactness in $\U$ and independent of translating that axis. If the measure is nonzero then some $M>0$, by countability. Write $M'$ for the mass after the shift. The choices of next edge form the orbit of $he$ under $\gen a$. The element $a^j$ fixes $he$ precisely when $a^j\in D_h$, or $r\mid j$. There are therefore $r$ choices, cyclically permuted by $a$, and invariance gives each piece mass $M/r$. On the output side there are $s$ choices of the preceding edge. A single change of frame identifies exactly one such piece on each side, by the inverse description in Lemma~\ref{profile}. Consequently
\begin{equation}\label{ratio}
                        M/r=M'/s .
\end{equation}
Fix a profile of positive mass and follow its orbit. By \eqref{ratio} all masses on this orbit are positive. A return after $p>0$ steps thus forces the product of $s/r$ over the period to be one. This gives a nonzero power fixing the whole trajectory. To see this, denote the successive indices by $(r_i,s_i)$ for $0\le i<p$. Start with $k_0=\prod_{i=0}^{p-1}r_i$. The exponents transported along the first period are
\[
           k_{j+1}=k_j s_j/r_j,\qquad
           k_j=\left(\prod_{i<j}s_i\right)
               \left(\prod_{j\le i<p}r_i\right).
\]
Every required division is exact, and $k_p=k_0$ since $\prod_i s_i/r_i=1$. Repeating the sequence works for all future periods. The reversed sequence performs all inverse divisions on the past periods.

At each actual edge the chosen multiple fixes the specified next edge because $r$ is the index for that actual pair. Translating the pair by a power of the incoming root leaves both indices unchanged. Thus the calculation applies along the given trajectory even if the return of the profile is not a return of that actual trajectory. In the initial coordinates $a^{k_0}$ fixes every edge of $T$, so $A\subset\Dtree(S_T)$. This contradicts being unmarked.

\topic{An infinite orbit.}
Otherwise the orbit visits each root class only finitely often. Only finitely many root classes can have $r>1$ for some outgoing choice, or $s>1$ for some incoming choice. To see this, take the finitely many two-edge representatives. Inside $P$ the group of each such window has at most cyclic intersection with any distinct conjugate by an element outside it, by (W1). If a power lifts with minimal degree greater than one, two different phases of the lift of the root give a nontrivial cycle in an off-diagonal core self-product. Each such component is cyclic, so it gives only one unoriented primitive root class in $P$. The argument applies at both ends. Since there are only finitely many profiles over each exceptional root class, an orbit without repetition encounters only finitely many exceptional indices. Everywhere else $r=s=1$ and \eqref{ratio} gives equal masses. Thus the masses have a common positive lower bound $\delta$ on this infinite orbit.

Choose a marking radius $N$ so large that adjacent radius-$N$ intervals overlap on a marking interval. We need a lower bound on the mass contributed \emph{in a fixed compact set} by an unmarked projection. Take the compact set of pairs whose line crosses an edge starting at $1$ outside the radius-$N$ marks. Let $D_N$ be the total number of states in the radius-$N$ cores.

Translate the axis of one profile through $1$. The actual radius-$N$ windows in this profile form one cycle under $a$. Its length is at most $D_N$, since the state at $1$ determines the actual window. These pieces of the profile have equal mass. If the projection is unmarked, the lifted periodic circuit traverses an edge outside the marks. Fix a piece displaying such a traversal and translate its starting vertex to $1$. This moves the entire piece into the chosen compact set and contributes at least $\delta/D_N$. Translation preserves the profile, so different profiles contribute disjoint subsets. Local finiteness allows only finitely many such profiles on the orbit.

Thus for all sufficiently large positive and negative offsets the radius-$N$ projection is marked. On either tail the witnessing full paths of consecutive marks coincide after changing frames, by the overlap argument following Lemma~\ref{marks}. At the beginning of a tail the marked hull contains the periodic axis. Some nonzero power of its root therefore lies in the full stabilizer of that witnessing path and fixes the whole tail of the given trajectory.

Finally move each of these two powers to the central edge across the finite intervening segment. At each crossing one can first take a multiple of the exponent divisible by the required index. Taking a power preserves all the edges already fixed. We obtain two nonzero powers of the central root fixing the two respective half paths. A common multiple fixes the entire path, again making the line marked. This contradiction proves Theorem~\ref{nomass}.\hfill$\square$

\subsection{Separation by finite subword counts}\label{sec:finite}
We now prove Proposition~\ref{certificate}. The space outside the marks can have infinite measure. Normalizing by ordinary word length could put all limiting mass on the marks. We normalize using a fixed shorter window instead.

\topic{Local counts.}
When reading a circuit on a stack of rings, count every possible starting position on its distinguished side. This is the induced count of \cite[Lemma 3.8]{Gersten26}, retaining the actual window. For a window orbit use the core of its group in the distinguished $P$. A conjugacy class in the window group gives a cyclic word in this core. For an actual representative $W$, a nonidentity element $z\in G_W$ and its oriented axis $A_z$, the associated counting measure on $\X_I$ is
\[
              \sum_{p\in P/\gen z}\delta_{(pW,pA_z)} .
\]
Here $\delta$ is point mass and $p$ runs over representatives of left cosets of $\gen z$. Changing $p$ to $pz^k$ changes neither coordinate because $z$ fixes $W$ and preserves its oriented axis. If $z=a^d$ for a root $a$ and $d>0$, a traversal winds $d$ times. For example if $z=a^3$, the cosets represented by $p,pa,pa^2$ give the same translated axis, possibly with different window decorations. Forgetting the window still counts three occurrences. Using only one term for $\gen a$ would lose that multiplicity and might not even specify the window. The measure is invariant under translation and locally finite. Its value on a cylinder prescribing an actual window and an oriented segment is the corresponding path count in the core, or zero if the data are incompatible. Indeed the translates with a given window differ by its stabilizer, and traversing a fundamental interval for $z$ counts exactly those translates. Restriction of windows gives the counting measure of the same element in the shortened group. If one rebases first, the corresponding assertion holds chart by chart.

Here is the change of frame explicitly. Write $ge$ for the edge of $W$ at the new index and restrict the sum to the chart in which the translated edge is $he$. Thus $pge=he$. With $z'=g^{-1}zg\in P$, the correspondence on cosets is
\[
       p\gen z\ \longmapsto\ q\gen{z'},\qquad q=h^{-1}pg\in P .
\]
The target chart is specified by $qg^{-1}e=h^{-1}e$. Conversely any $q$ in this chart gives $p=hqg^{-1}\in P$ with $pge=he$. Replacing $p$ by $pz^k$ replaces $q$ by $q(z')^k$, so these formulas are inverse on cosets. The path becomes $h^{-1}pW=q(g^{-1}W)$ with indices shifted, and $h^{-1}pzp^{-1}h=qz'q^{-1}$ identifies the oriented axes by the boundary map. This proves equality of the two counting measures on corresponding chart subsets, including the multiplicities of proper powers.

For a prescribed interval and central index, evaluate a compact open test using the counting measure in that frame. With a fixed center, restriction is proper, so a compact open test on the smaller space pulls back to a finite union of cylinders on the larger one.

When the center changes, first use the isomorphism to the coordinates at the new central edge and then restrict the interval. The calculation is a local function on the original circuits by Lemma~\ref{lem:counts}(a). The chart identity above compares the two evaluations on corresponding chart subsets. In particular this procedure does not sum counts over independently chosen translations of the new frame. Tests disjoint from the finite marked part vanish on all compatible full marks.

\topic{Separation.}
Use vertices of radius $m$, with index set $[-m,m]$, and arrows on $[-m,m+1]$. Mark both by the actual full paths of Lemma~\ref{marks}. For an arrow $b\colon v\to w$, an \emph{arrow circuit} is a cyclically reduced circuit in the core of $E_b$, representing a conjugacy class $[z]$. The maps $i_b,j_b$ read this circuit in the prefix and suffix vertex groups. Fix a finite list of local functions $F=(F_v)_v$ vanishing on vertex marks. For every choice of arrow and circuit record
\[
 \left( \big(F_w([j_b z])-F_v([i_b z])\big)_{F},\
                q_v([i_b z])+q_w([j_b z])+q_b([z])\right).
\]
Thus there is one difference coordinate for each test $F$ and a final coordinate counting all three sorts of outside traversals. A function supported on one vertex is extended by zero. The cone generated by these vectors is rational polyhedral by Lemma~\ref{lem:counts}(a),(b). Either a rational linear combination of the first coordinates dominates the last on the whole cone, or the cone contains $(0,1)$.

In the first alternative, if the coefficients are $\ell_F$, put $L_v=\sum_F\ell_F F_v$. The dominating inequality on each vector is exactly \eqref{ineq}, and $L_v$ still vanishes on marks. To see why the second must hold if the first fails, apply Farkas' lemma \cite[Ch.~7]{Schrijver} to a finite generating set. For generators $(u_j,t_j)$ of the cone, infeasibility of $\langle L,u_j\rangle\ge t_j$ gives nonnegative multipliers with $\sum_j\lambda_j u_j=0$ and $\sum_j\lambda_j t_j>0$. Scale the last sum to one.

\topic{Normalization outside the marks.}
Suppose the first case never occurs for large $m$. For each $m$ use the second case, obtaining a finite positive combination of arrow counting measures. A \emph{marginal} here means the measure obtained by retaining only the prefix or only the suffix vertex, in its own central frame. The vanishing difference coordinates say that these two measures agree on the requested tests. The final coordinate says that the weighted sum of outside counts of arrows and both endpoints equals one. It does not yet control the mass seen on any particular shorter window. We specify the tests in detail.
\begin{enumerate}
\item Fix a length $2N+1$ large enough for the overlap observation, increasing $N$ if necessary. Include the outside count in every length-$(2N+1)$ subwindow of a vertex, summed over its possible orbit types at that position. These are local counts in the respective central frames.
\item Enumerate the countable collection of compact open cylinder tests disjoint from the finite marks at all radii at least $N$, including differences and finite unions. Include the first $m$ that fit, at every location where they fit in a vertex. Equivalently use a diagonal finite exhaustion ensuring that each fixed test and each fixed offset are included eventually.
\end{enumerate}
Write $Q_N(j)$ for the total outside count on the length-$(2N+1)$ window centered at offset $j$ in the arrow. The prefix vertex of the arrow runs from $-m$ to $m$, with center $0$. Its suffix runs from $-m+1$ to $m+1$, with center $1$. Thus the test at offset $j$ in a vertex evaluates to $Q_N(j)$ on the prefix and $Q_N(j+1)$ on the suffix. Marginal equality therefore gives
\[
           Q_N(-m+N)=\cdots=Q_N(m-N+1).
\]
This number is positive. If it vanished, every contributing arrow circuit would have all its short restrictions marked, making the entire arrow and both ends marked by the overlap observation. That contradicts the positive last coordinate. Divide every weight at stage $m$ by this common number. All difference coordinates remain zero, and now $Q_N(0)=1$ at every stage. The earlier normalization of the last coordinate will no longer be used.

At any fixed radius $k\ge N$ restrict the combinations to $[-k,k]$ and take their measures off its finite marks. They are bounded on each compact subset there, uniformly as $m\to\infty$. A point off the finite marks has some length-$(2N+1)$ subwindow whose line crosses an outside edge. Choose the frame there, the actual intervening path and a translate carrying that edge to $1$. This is an open condition and it bounds the measure on that chart by the normalized outside count (allow a factor two for either orientation). Indeed restriction and chart change respect counting measures as proved above. For a given compact set the locations and translating words may depend on the point. Choose a finite subcover of these neighborhoods. The sum of their bounds is independent of the stage $m$ once all the chosen positions fit. This bound uses no control of the number of letters spent inside a mark.

\topic{Passage to the limit.}
List the compact open tests on the finite levels off the marks. For the first test choose a subsequence on which its bounded evaluations converge. Continue within that subsequence for the second test and so on. A diagonal subsequence gives convergence for every fixed test. Compatibility is asserted on pullbacks of compact open tests avoiding the marks at the \emph{smaller} level. Indeed a marked larger window restricts to a marked smaller one. Thus such pullbacks avoid the marks, are compact by properness and give the same evaluations at every later stage. A larger unmarked point may project to a smaller marked one, so no assertion about pushing all the mass forward is needed.

In the inverse limit the preimages of compact open sets avoiding finite marks form a basis on $\U$ by the overlap observation. A finite union or comparison can be made at a common larger level. A compact cylinder with empty inverse image is empty at some further level. Otherwise choose extensions at arbitrarily large levels. Properness puts their restrictions to each fixed level in a compact set. A diagonal limit would be a compatible point in that cylinder. In particular two descriptions of the same compact open test give identical values eventually, by applying this argument to their symmetric difference. Thus the limits define a positive finitely additive functional on compact open sets, locally bounded as above. It extends to a Radon measure, for instance by uniform approximation of continuous functions on compact open sets by locally constant functions.

To check that the limit has not vanished, look at the radius-$N$ window centered at zero. For each actual window whose hull meets $1$, sum the cylinder evaluations over oriented edges leaving $1$ whose projections are outside the marks. This is a finite sum, since there are finitely many states and finitely many edges at each state. By the counting formula it equals $Q_N(0)=1$ before passage to the limit. Each cylinder avoids the marks, so its limit is included in the measure just constructed. Their sum is still one.

In particular no mass is inferred solely from neighborhoods of a marked line. For an unmarked pair, if every sufficiently large central restriction were marked, the full paths witnessing those restrictions would agree by Lemma~\ref{marks}, forcing the original pair to be marked.

This measure is invariant under $P$ by construction. To check one step of frame change, take a compact open test in a single chart and restrict far enough to see both specified edges and to avoid marks in both coordinate systems. In every arrow combination the chart identity compares its measure in the initial coordinates to that of the rebased test at offset one. Write $\mu_m^{(j)}$ for the sum of the counting measures at offset $j$ of the arrow combination at stage $m$, restricted to an interval large enough for the test. If $C$ is the input test and $C'$ its image in this one-step chart, the two equalities are
\[
             \mu_m^{(0)}(C)=\mu_m^{(1)}(C')
                            =\mu_m^{(0)}(C').
\]
The first is the chart identity with the indicated two edges retained. The second is equality of the vertex marginals applied to $C'$, once that cylinder test has entered the finite exhaustion. One can enlarge the interval to account for the different center at either end. This applies also to a clopen part of a chart, by the finite cylinder description. Passing to the limit gives invariance on these compact open tests. They form a countable basis in each chart, so the two Radon measures agree there on Borel sets. The inverse of a one-step map gives the reverse step. Iterating and translating gives all changes of frame. This contradicts Theorem~\ref{nomass}.

\topic{The search.}
An algorithm need not recognize the true infinite trajectories. Enumerate lengths, disjoint marked core subgraphs, their matchings and rational local functions in parallel. At a fixed length (W3) gives the finite graphs and the maps. Discard lengths whose graph is not a disjoint union of cycles. The isomorphisms onto conjugate factors are verified by folding and the indicated conjugating paths, which can be enumerated. Vanishing and the inequalities are finite tests by Lemma~\ref{lem:counts}(a),(b). For each candidate function, testing the inequalities on the finitely many generators of the corresponding cone suffices. A successful candidate supplies exactly the conclusions of the proposition regardless of how its marks were found. The existence proof ensures that some candidate succeeds. Empty noncyclic graphs need no inequality. This proves Proposition~\ref{certificate}.\hfill$\square$

\section*{Acknowledgments}
The author thanks Tim Riley for his advice and comments. NSF Grant DGE--2139899 supported this work.

\smallskip
\noindent\emph{Manuscript history.}
This paper grew out of \emph{Conjugacy at Magnus depth one and in primitive extension groups}. The author used AI assistance in developing the argument and writing the paper.

\smallskip
\noindent\emph{Citations.} When an arXiv version is linked, theorem and section numbers refer to that version.

\end{document}